%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{690a178f49b576cb081150dc373443e4252bb1d1a83357c2f336a28f90b1820e}
\newcommand{\revb}{1540c0ad50aaa2f111587f2a90920d22c37fe2207df2b83f39ba49413798ac2b}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Rbar}{\overline{\mathbb R}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\Hb}{\mathrm H}
\newcommand{\Log}{\log_*}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\cyl}[2]{[#1]_{#2}}
\newcommand{\restr}[2]{#1|_{#2}}
\newcommand{\name}[1]{\Pi^{#1}}
\newcommand{\nameon}[2]{\Pi_{#1}^{#2}}
\DeclareMathOperator{\freq}{freq}
\DeclareMathOperator{\Mic}{Mic}
\DeclareMathOperator{\Map}{Map}
\newcommand{\forb}[2]{\mathrm F_{#1}^{#2}}

\newcommand{\htop}{h_{\mathrm{top}}}
\newcommand{\hK}{h^{\mathrm K}}
\newcommand{\alongG}{\mathcal V}
\newcommand{\alongGH}{\mathcal V_H}
\newcommand{\alongH}{\mathcal D}

\newcommand{\pcode}[2]{\operatorname{code}^{#1}_{#2}}
\DeclareMathOperator{\PHom}{Hom}
\newcommand{\pname}[1]{\pi_{#1}}
\newcommand{\lift}[1]{\widetilde{#1}}
\DeclareMathOperator{\cpart}{part}
\newcommand{\scode}[2]{\operatorname{read}_{#1,#2}}

\DeclareMathOperator{\out}{out}
\DeclareMathOperator{\off}{off}
\newcommand{\cosetidx}[1]{\overline{#1}}
\newcommand{\cps}[3]{P_{#3}(#1,#2)}
\DeclareMathOperator{\Cons}{Cons}
\DeclareMathOperator{\bp}{bp}
\DeclareMathOperator{\CoInd}{CoInd}
\DeclareMathOperator{\CoSp}{CoSp}

\newcommand{\Orb}[1]{\mathcal O_{#1}}
\DeclareMathOperator{\pt}{pt}
\DeclareMathOperator{\cur}{cur}
\DeclareMathOperator{\uncur}{uncur}
\newcommand{\Aut}[2]{\operatorname{Aut}_{#1}(#2)}

\DeclareMathOperator{\Good}{Good}

\newcommand{\Ccond}{\mathrm C(H,c)}
\newcommand{\Pcond}{\mathrm P(H,c)}
\newcommand{\unif}[1]{u_{#1}}
\newcommand{\Jc}{J}
\newtheorem*{proposition*}{Proposition}

\title{Sofic entropy of coinduced actions along finite quotients}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Sofic entropy of coinduced actions along finite quotients}

\hypersetup{
  pdftitle={Sofic entropy of coinduced actions along finite quotients},
  pdfauthor={Yifeng Li},
  pdfsubject={Let H <= G be a subgroup of a countable residually finite group, and let (G\_j) be a residual chain. We compare the sofic measure entropy in Kerr's partition formulation of a probability-preserving H-action along the restricted finite quotients G/G\_j with that of its coinduced G-action. We prove equality for every action when H has infinite index and the intersection of the subgroups HG\_j is H. If H is infinite and the quotients H/(H cap G\_j) expand uniformly, we prove the converse for proper subgroups. When, under these hypotheses, the criterion fails, a finite transitive action has entropy zero and coinduced entropy -infinity. Products with Bernoulli shifts give essentially free ergodic witnesses of positive entropy. Two congruence constructions exhibit the failure at infinite index, a negative answer, for this entropy along finite quotients, to the measure version of Bowen's question. The positive result also holds for projected symbolic microstate counts. Its proof uses random equivariant permutations of the restricted quotients, while the converse uses quantitative repair of finite-factor labellings. The results are formalised in Lean 4.},
  pdfkeywords={sofic entropy, coinduced actions, Kerr partition entropy, topological sofic entropy, residually finite groups, uniform expansion, property (T), congruence subgroups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $H\le G$ be a subgroup of a countable residually finite group, and let $(G_j)$ be a residual
chain. We compare the sofic measure entropy in Kerr's partition formulation of a
probability-preserving $H$-action along the restricted finite quotients $G/G_j$ with that of its
coinduced $G$-action. We prove equality for every action when $H$ has infinite index and
$\bigcap_jHG_j=H$. If $H$ is infinite and the quotients $H/(H\cap G_j)$ expand uniformly, we prove
the converse for proper subgroups. When, under these hypotheses, the criterion fails, a finite
transitive action has entropy zero and coinduced entropy $-\infty$. Products with Bernoulli shifts
give essentially free ergodic witnesses of positive entropy. Two congruence constructions exhibit the
failure at infinite index, a negative answer, for this entropy along finite quotients, to the measure
version of Bowen's question. The positive result also holds for projected symbolic microstate counts.
Its proof uses random equivariant permutations of the restricted quotients, while the converse uses
quantitative repair of finite-factor labellings. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Entropy, projected microstates and coinduction}\label{sec:entropy}

\subsection{Notation and definitions}\label{sec:defs}

\input{sections/defs}

\subsection{Counting microstates}\label{sec:counting}

\input{sections/counting}

\section{Orbit decomposition and randomisation}\label{sec:randomisation}

\subsection{A finite quotient of \texorpdfstring{$G$}{G} as an \texorpdfstring{$H$}{H}-set}\label{sec:orbits}

\input{sections/orbits}

\subsection{Cosets of \texorpdfstring{$H$}{H} and the coinduced measure}\label{sec:cosets}

\input{sections/cosets}

\subsection{The comparison of the restricted sets}\label{sec:upper}

\input{sections/upper}

\subsection{The second moment and the lower bound}\label{sec:lower}

\input{sections/lower}

\subsection{The topological equalities}\label{sec:topological}

\input{sections/topological}

\section{The partition comparison and ergodic repetition}\label{sec:repetition}

\subsection{The ergodic upper bound}\label{sec:ergodic}

\input{sections/ergodic}

\subsection{Partition entropy}\label{sec:kerr}

\input{sections/kerr}

\section{Expansion and finite-factor rigidity}\label{sec:rigidity}\label{sec:obstructions}

\input{sections/obstructions}

\section{The universal criterion and witnesses}\label{sec:universal}

\subsection{The criterion}\label{sec:criterion}

\input{sections/criterion}

\subsection{Products with Bernoulli shifts}\label{sec:witnesses}

\input{sections/witnesses}

\section{Arithmetic examples and further questions}\label{sec:examples}

\subsection{Two congruence chains}\label{sec:arithmetic}

\input{sections/arithmetic}

\subsection{A chain without finite witnesses}\label{sec:cycles}

\input{sections/cycles}

\subsection{Open question}\label{sec:open}

Let $\Sigma=(\sigma_j)_{j\in\N}$ be a sofic approximation of $G$ and let $\Sigma|_H$ be the maps
$\sigma_j$ restricted to $H$. For which sofic approximations $\Sigma$ and which subgroups $H\le G$ is
the sofic measure entropy of the coinduced action along $\Sigma$ equal to the sofic measure entropy of
the $H$-action along $\Sigma|_H$ for every probability-measure-preserving action of $H$ on a standard
probability space? For a countable group $G$, an infinite subgroup $H$ and a residual chain $c$ of $G$
that satisfies \textup{(E)} for $H$, \cref{thm:criterion} answers the corresponding question for the
partition entropies along $\alongG$ and $\alongGH$ and all measurable spaces: the equality holds for
all actions if and only if $\Ccond$ holds. By \cref{cor:test-families}(a) the answer is the same for
standard Borel spaces.

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

The Lean statements use the following conventions of Lean and Mathlib. \texttt{Nat.card} and
\texttt{Set.ncard} give the number of elements of a finite type or set and $0$ for an infinite one,
and $[G:H]=\infty$ is written \texttt{H.index = 0}. Division by $0$ gives $0$, in $\R$ and in
\texttt{EReal}, and in \texttt{EReal} one has $(-\infty)+(+\infty)=-\infty$. In real-valued formulas
$\log0=0$ (\texttt{Real.log}). A measure is evaluated on an arbitrary set through its outer measure,
and \texttt{toReal} reads the value $\infty$ as $0$; for the finite measures to which it is applied
this case does not arise. The spaces $Z$, the alphabets $A$, $A'$ and the label sets of finite
partitions are types of the universe \texttt{Type}.

Each row lists the declarations corresponding to a numbered result, and the last entry those of
the statement on the integer chain in \cref{sec:cycles}, including definitions and auxiliary
declarations where the printed statement combines several facts, and the files that contain them.
Files \texttt{P0046/\dots} belong to the Lake project \texttt{papers/P0046/lean} of \cite{li2026math}, which requires batch \texttt{B0135} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}; files \texttt{B0135/\dots} belong to
batch \texttt{B0135}.

A path such as \texttt{B0135/Statements/Main.lean} denotes the file
\path{batches/B0135/B0135/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0135}, and the names in it are relative to the namespace \texttt{B0135}; the names of the
statement \texttt{Statements.CoinductionEntropy} and of its proof \texttt{R0331} are given with
these prefixes as well. A path such as \texttt{P0046/Theorems.lean} denotes the file
\path{papers/P0046/lean/P0046/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0046}. Names without one of these paths, such as \texttt{Real.binEntropy}
and \texttt{MeasureTheory.Measure.infinitePi}, are declarations of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{batches/B0135/lake-manifest.json}.

Files \texttt{P0046Expansion/\dots} belong to the Lake project \texttt{papers/P0046/lean-expansion} of
\cite{li2026math}, which requires batch \texttt{B0195} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revb}{8}} and no other batch. A path such as \texttt{B0195/Statements/Main.lean}
denotes the file \path{batches/B0195/B0195/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}, the commit of the tag
\texttt{B0195}, with names relative to the namespace \texttt{B0195}; paths
\texttt{GroupApproximation/\dots} and \texttt{B0174/\dots} denote the files
\path{batches/B0195/GroupApproximation/...} and \path{batches/B0195/B0174/...} at that commit,
unchanged copies described in \path{batches/B0195/NOTICE}, with names relative to the namespaces
\texttt{GroupApproximation} and \texttt{B0174}; the files of \texttt{B0135} that the second project
uses are the unchanged copies in \path{batches/B0195/B0135}. A path such as
\texttt{P0046Expansion/Witnesses.lean} denotes \path{papers/P0046/lean-expansion/P0046Expansion/Witnesses.lean},
with names relative to the namespace \texttt{P0046Expansion}. \texttt{ErgodicSMul} is the Mathlib
class at the same commit \texttt{fc4f59e5}, recorded in \path{batches/B0195/lake-manifest.json} as
well.

\input{leanmap}

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[Integer chain] \path{IntegerChainWithoutWitness}, \path{integer_chain_without_witness}, \path{evenIntegers}, \path{powersOfThreeChain}, \path{powersOfThreeChain_residual}, \path{evenIntegers_index}, \path{coinducedSpace_evenIntegers_injective}, in \path{B0195/Examples/IntegerChain.lean}; \path{thm_integer_chain}, in \path{P0046Expansion/Theorems.lean}
\end{itemize}
\end{small}

\end{document}

%% file: sections/intro.tex
\subsection{Sofic entropy, coinduction and earlier work}

For a subgroup $H$ of a group $G$ and an action of $H$ on a set $Z$, the coinduced action of $G$ is
the action by $(g\cdot y)(x)=y(g^{-1}x)$ on the space $\CoSp(Z)$ of maps $y\colon G\to Z$ with
$y(gh)=h^{-1}y(g)$ (\cref{def:coinduced-space}); for countable $G$, compact metrisable $Z$ and an
action by homeomorphisms, the subspace topology from $Z^G$ gives the coinduced topological action of
Hayes \cite[Definition~6.21, p.~52]{Hayes2016FK}. For the shift action of $H$ on $A^H$ we write
$\CoInd(X)\subseteq A^G$ and $\CoInd(\mu)$ for the coinduced subshift of $X\subseteq A^H$ and the
coinduced measure of a probability measure $\mu$ on $A^H$ (\cref{def:coinduced-shift}).

For countable amenable groups, Dooley, Golodets, Rudolph and Sinel'shchikov prove that an action
coinduced from an action of a subgroup has the same entropy as that action \cite[Abstract,
p.~87]{DGRS2008}, and Dooley and Zhang prove this for topological entropy when the subgroup is
infinite \cite[Abstract]{DooleyZhang2012}. For sofic groups, Hayes proves that for countable sofic
groups $\Lambda\subseteq\Gamma$, every sofic approximation $\Sigma$ of $\Gamma$ and every action of
$\Lambda$ by homeomorphisms of a compact metrisable space $X$, the topological sofic entropy of Kerr and Li \cite[Definition~4.6, p.~28]{KerrLi2011Variational}
of the coinduced action along $\Sigma$ equals that of the action of $\Lambda$ along the restriction
$\Sigma_\Lambda$ of $\Sigma$ to $\Lambda$ \cite[Proposition~6.22, p.~52]{Hayes2016FK}. Bowen restates
this result and asks whether there is a measure entropy version of it \cite[Theorem~4.6 and
Question~12, p.~63]{Bowen2020Examples}, and Leonard records that it is unknown whether
measure-theoretic sofic entropy is preserved by coinduction \cite[Introduction, p.~3]{Leonard2025}.

Burton states, for a sofic group with a copy of $\mathbb Z$ in its centre, that the action coinduced
from a $\mathbb Z$-action of entropy $s$ has entropy $s$ with respect to every sofic approximation
\cite[Theorem~1.4, p.~3]{Burton2015Withdrawn}. Austin studies coinduction from a group $\Gamma$ to a
direct product $\Gamma\times\Lambda$, with $\Gamma$ acting diagonally and $\Lambda$ by the shift on
$(X^\Lambda,\mu^{\times\Lambda})$, along product sofic approximations: for infinite $\Lambda$ he
proves that the sofic entropy of the coinduced system equals its two model-measure entropies
\cite[Theorem~E, p.~12]{Austin2016Additivity}; he computes the model-measure entropy of the coinduced
system along product approximations whose second factors $W_n$ satisfy $\card{W_n}\to\infty$
\cite[Theorem~C, p.~6]{Austin2019AEP} and that of $\mu$ along the approximations
$\sigma_n\times\mathrm{Id}_{W_n}$ formed by growing numbers of copies of $\sigma_n$
\cite[Corollary~C2, p.~7]{Austin2019AEP}, and proves for weakly mixing $\mu$ that the model-measure
entropy of the coinduced system equals that of $\mu$ \cite[Corollary~C3, p.~8]{Austin2019AEP}.

\subsection{Main results}

Let $G$ be a group, $H\le G$ a subgroup and $c=(c_j)_{j\in\N}$ a residual chain of $G$
(\cref{def:residual}). Let $\Jc=\bigcap_{j\in\N}(H\vee c_j)$; we call $c$ a \emph{separating chain}
for $H$ if $\Jc=H$. The entropies are defined along sequences of sets with an action of a group
(\cref{def:topentropy,def:measentropy,def:kerr}). Write $V_j=G/c_j$, $\alongG=(V_j)_{j\in\N}$ and
$\alongGH=(V_j|_H)_{j\in\N}$ (\cref{def:along}), where $V_j|_H$ is $V_j$ with the action restricted
to $H$, and $N_j=H\cap c_j$, $D_j=H/N_j$ and $\alongH=(D_j)_{j\in\N}$. The entropies, with values in $\Rbar=[-\infty,+\infty]$, are the partition
entropy $\hK$ of \cref{def:kerr}, which transcribes Kerr's definition through finite partitions, the
projected entropy $h(m;q;\mathcal U)$ of \cref{def:measentropy}, which for a map $q$ on the alphabet
counts the projected microstates $q\circ\varphi$ with $\varphi$ a microstate of $m$, and the
topological entropy $\htop$ of \cref{def:topentropy}.

We say that $c$ satisfies \textup{(E)} for $H$ if there are a finite set $S\subseteq H$ and
a real number $\kappa>0$ such that for all sufficiently large $j$ and every subset $A\subseteq D_j$
\[
\kappa\,\card A\,\card{D_j\setminus A}\le\card{D_j}\sum_{s\in S}\card{sA\mathbin{\triangle}A}.
\]
An action of $H$ on a measurable space $Z$ is
measurable if $z\mapsto hz$ is measurable for every $h\in H$, and a probability measure $\mu$ on $Z$
is invariant if its image under $z\mapsto hz$ is $\mu$ for every $h\in H$. $\Ccond$ is the condition:
$H=G$, or $[G:H]=\infty$ and $\Jc=H$. $\Pcond$ is the assertion: for every measurable space $Z$ with a
measurable action of $H$ and every invariant probability measure $\mu$ on $Z$,
$\hK(\CoSp(\mu);\alongG)=\hK(\mu;\alongGH)$. For a finite nonempty set $L$ with the $\sigma$-algebra of
all subsets, $\unif L$ is the uniform probability. An action of $H$ on a measurable space $Z$
with an invariant probability $\mu$ is essentially free if $\mu\{z: hz=z\}=0$ for every $h\ne1$; it is
ergodic if every measurable $E\subseteq Z$ with $\mu(h^{-1}E\mathbin{\triangle}E)=0$ for every
$h\in H$ has $\mu(E)\in\{0,1\}$.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:criterion}
Let $G$ be a countable group, $H\le G$ an infinite subgroup and $c$ a residual chain of $G$ that
satisfies \textup{(E)} for $H$. Then $\Pcond$ holds if and only if $\Ccond$ holds.
\end{theorem}

For $H=G$ the condition $\Ccond$ holds, and, without \textup{(E)}, $\Pcond$ holds along every
residual chain of a countable group (\cref{prop:criterion-forward}); for $1<[G:H]<\infty$ the condition fails,
so that under the hypotheses of \cref{thm:criterion} the assertion $\Pcond$ fails.
\Cref{rem:expansion-tests} gives two sufficient conditions for \textup{(E)}, a uniform spectral gap
and a uniform Cheeger bound on the Cayley graphs of the $D_j$, and states the criterion under the
first and, for $[G:H]=\infty$, under the second.

For subgroups of finite index, Bowen gives a sofic group with a subgroup of index two, a sofic
approximation and an action of entropy $-\infty$ whose restriction to the subgroup has entropy $0$
\cite[Theorem~4.5, p.~62]{Bowen2020Examples}, and an action of entropy $0$ whose Cartesian square has
entropy $-\infty$ along a doubled approximation \cite[Theorem~6.4, p.~83]{Bowen2020Examples}. For a
residually finite group and a descending chain of normal subgroups of finite index with trivial
intersection, Austin constructs quenched models for the profinite translation action. Under property
(T), that action admits no doubly quenched approximating sequence, and its Cartesian square has sofic
entropy $-\infty$ \cite[Examples~5.9 and~6.3, pp.~49--50 and~61]{Austin2016Additivity}.

\needspace{10\baselineskip}
\begin{theorem}\label{thm:partition}
Let $G$ be a group, $H\le G$ a subgroup with $[G:H]=\infty$ and $c$ a separating chain for $H$. Let
$Z$ be a measurable space with a measurable action of $H$ and $\mu$ an invariant probability measure
on $Z$. Then
\[
\hK\bigl(\CoSp(\mu);\alongG\bigr)=\hK\bigl(\mu;\alongGH\bigr),
\]
where on the left $G$ acts on $\CoSp(Z)$ as in \cref{def:coinduced-space} and on the right $H$ acts
on $Z$.
\end{theorem}

\Cref{cor:kerr-restricted} compares the partition entropies along $\alongGH$ and along the single
quotients $\alongH$.

\needspace{12\baselineskip}
\begin{theorem}\label{thm:symbolic}
Let $G$ be a countable group, $H\le G$ a subgroup with $[G:H]=\infty$ and $c$ a separating chain for
$H$. Let
\begin{enumerate}[label=(\roman*)]
\item $A$ be a finite nonempty set with a $\sigma$-algebra in which every singleton is measurable,
$A'$ a set and $q\colon A\to A'$ a map,
\item $X\subseteq A^H$ be a set with $s_h(X)\subseteq X$ for every $h\in H$, and
\item $\mu$ be a shift-invariant probability measure on $A^H$.
\end{enumerate}
Then:
\begin{enumerate}[label=(\arabic*)]
\item $\htop\bigl(\CoInd(X);\alongG\bigr)=\htop\bigl(X;\alongGH\bigr)$;
\item $\htop\bigl(X;\alongGH\bigr)=\htop\bigl(X;\alongH\bigr)$;
\item $h\bigl(\CoInd(\mu);q;\alongG\bigr)=h\bigl(\mu;q;\alongGH\bigr)$;
\item $h\bigl(\mu;q;\alongH\bigr)\le h\bigl(\mu;q;\alongGH\bigr)$;
\item if $\mu$ is shift-ergodic, then $h\bigl(\mu;q;\alongGH\bigr)=h\bigl(\mu;q;\alongH\bigr)$.
\end{enumerate}
\end{theorem}

For $q$ the identity of $A$, items (3) to (5) compare the normalised logarithmic growth rates of the
numbers of microstates. For items (1) and (2) we give a direct forbidden-pattern proof of the equality
along $G/c_j$ and $G/c_j|_H$ (\cref{prop:top-coinduced}) and compare $G/c_j|_H$ with the single
quotients $D_j$ (\cref{prop:measure-restricted}(e)). For every group $G$, infinite subgroup $H$ and
residual chain $c$ satisfying \textup{(E)} for $H$, if $H\ne G$, then $\Ccond$ holds if and only if
item (3) holds for all finite alphabets $A$, shift-invariant probability measures $\mu$ on $A^H$ and
maps $q$ on $A$, and if $\Ccond$ fails, a shift-invariant and shift-ergodic $m_0$ over a finite
alphabet $A$ has $h(m_0;\mathrm{id}_A;\alongGH)=0$ and $h(\CoInd(m_0);q;\alongG)=-\infty$ for every
map $q$ on $A$ (\cref{cor:symbolic-witness}).

In his survey Bowen defines, for a sofic approximation $\Sigma=(\sigma_n)_n$ and positive integers
$p_n\to\infty$, the sofic approximation $\Sigma'$ formed by $p_n$ copies of $\sigma_n$, and states as
an exercise that the entropy of a measure-preserving action along $\Sigma'$ is the integral over the
ergodic decomposition of the entropies of the ergodic components along $\Sigma'$, and that this
integral equals the integral of their entropies along $\Sigma$ \cite[Definition~16 and Exercise~11,
p.~80]{Bowen2020Examples}. We prove, for ergodic actions, the equality of the entropies along $D_j$
and along $G/c_j|_H$, a union of copies of $D_j$ (\cref{cor:kerr-restricted}(c) and
\cref{thm:symbolic}(5)).

\needspace{12\baselineskip}
\begin{theorem}\label{thm:obstructions}
Let $G$ be a group, $H\le G$ a subgroup and $c$ a residual chain of $G$ that satisfies \textup{(E)}
for $H$. Let
\begin{enumerate}[label=(\roman*)]
\item $Z$ be a measurable space with a measurable action of $H$,
\item $\mu$ be an invariant probability measure on $Z$, and
\item $L$ be a finite $H$-set and $p\colon Z\to L$ a map with $p^{-1}(\{\ell\})$ measurable for every
$\ell\in L$ and $p(hz)=hp(z)$ for all $h\in H$ and $z\in Z$.
\end{enumerate}
\begin{enumerate}[label=(\alph*)]
\item If $\Jc\ne H$, some $N_k$ fixes every point of $L$ and $\mu(p^{-1}(\{\ell\}))\ne1$ for every
$\ell\in L$, then $\hK(\CoSp(\mu);\alongG)=-\infty$.
\item If $k\in\N$ satisfies $c_k\le H$, $c_k$ fixes every point of $L$, $[G:c_k]<\card L^{[G:H]}$ and
$\mu(p^{-1}(\{\ell\}))=1/\card L$ for every $\ell\in L$, then $\hK(\CoSp(\mu);\alongG)=-\infty$.
\end{enumerate}
\end{theorem}

Bowen shows that along a sofic approximation by expanders a trivial action on a
probability space in which every point has mass less than one has entropy $-\infty$
\cite[Proposition~3.1, p.~41]{Bowen2020Examples}, and Carderi shows, for a residually finite group and
a chain of subgroups of finite index with property $(\tau)$, that every action which is not strongly
ergodic has entropy $-\infty$ along that chain \cite[Corollary~3.8, p.~18]{Carderi2015}. Carderi proves, for a chain of subgroups of finite index of a residually finite
group with free profinite action, that an action has entropy above $-\infty$ along the chain if and
only if it is weakly contained in that profinite action, for entropy defined along an ultrafilter
and, as he notes after the statement, with the limsup \cite[Corollary~3.7, p.~18]{Carderi2015}.
Abért and Elek prove that a finite action weakly contained in a strongly ergodic action is a factor
of it, that for a strongly ergodic boundary action of a chain it is then a factor of the action on a
single quotient $\Gamma/\Gamma_n$, and, for finitely generated groups, that the boundary action of a
normal chain is strongly ergodic if and only if it has spectral gap \cite[Theorems~1 and~4,
pp.~2--3, and Lemma~5.2, p.~17]{AbertElek2012}; \cref{lem:repair} gives a quantitative repair on
each of the restricted orbits. Ioana and Tucker-Drob prove the factor statement for measure distal
actions \cite[Theorem~1.1, p.~1]{IoanaTuckerDrob2016}.

\needspace{12\baselineskip}
\begin{theorem}\label{thm:witnesses}
Let $G$ be a countable group, $H\le G$ an infinite subgroup and $c$ a residual chain of $G$ that
satisfies \textup{(E)} for $H$, and suppose that $\Ccond$ fails. There are a finite set $L$ with
$\card L\ge2$, with the $\sigma$-algebra of all subsets, and a transitive action of $H$ on $L$ such
that $N_k$ fixes every point of $L$ for some $k\in\N$ and
\[
\hK(\unif L;\alongGH)=0,\qquad \hK\bigl(\CoSp(\unif L);\alongG\bigr)=-\infty.
\]
For this $L$ and every finite set $B$ with $\card B\ge2$ and the $\sigma$-algebra of all subsets, let
$H$ act on $L\times B^H$ by $h(\ell,b)=(h\ell,s_hb)$ with $(s_hb)(x)=b(h^{-1}x)$, and let
$\mu_B=\unif L\otimes\unif B^{\otimes H}$ on the product $\sigma$-algebra. This action is essentially
free and ergodic for $\mu_B$, and
\[
\hK(\mu_B;\alongGH)=\log\card B,\qquad \hK\bigl(\CoSp(\mu_B);\alongG\bigr)=-\infty.
\]
\end{theorem}

For a countable free group or $\mathrm{PSL}_k(\mathbb Z)$ with $k\ge2$ and every $r\ge0$, Carderi
obtains an action, the product of a profinite action with a Bernoulli shift, with entropies $r$ and
$-\infty$ along two sofic approximations \cite[Theorem~3.12, pp.~19--20]{Carderi2015}.

Let $G$ be an arbitrary group, $H$ an infinite subgroup, and $c$ a residual chain satisfying
\textup{(E)} for $H$, and suppose that $\Ccond$ fails. Then for all sufficiently large $k$ the set
$D_k$ has at least two elements and, with the action of $H$ by left multiplication and the
$\sigma$-algebra of all subsets, $\hK(\unif{D_k};\alongGH)=0$ and
$\hK(\CoSp(\unif{D_k});\alongG)=-\infty$; moreover $\hK(\CoSp(\mu);\alongG)=-\infty$ for every
measurable action of $H$ on a measurable space $Z$, every invariant probability measure $\mu$ and
every map $p\colon Z\to D_k$ that has measurable fibres of measure $1/\card{D_k}$ and satisfies $p(hz)=hp(z)$
(\cref{lem:level}(b)).

Two congruence chains realise the failure at infinite index: in $G=T\times T$ for
$T=\mathrm{SL}_3(\mathbb Z)$, with $H=\Gamma(2)\times\{1\}$ and $c_j=\Gamma(3^{j+1})\times\Gamma(3^{j+1})$
for the principal congruence subgroups $\Gamma(m)$ (\cref{thm:congruence}), and in $G=K\times\mathbb Z$
for a subgroup $K$ of $\mathrm{SL}_3(\mathbb Z[1/3])$ containing $T$, with $H=T\times\{0\}$ and a
chain of levels $2^{j+1}$ (\cref{thm:away}). In both, $c$ is a residual chain of $G$ that satisfies
\textup{(E)} for $H$, $[G:H]=\infty$ and $\Jc\ne H$, and the uniform probability on the finite transitive $H$-set $\mathrm{SL}_3(\mathbb F_3)$,
respectively $\mathrm{SL}_3(\mathbb F_2)$, has $\hK$ equal to $0$ along $\alongGH$ while its
coinduced measure has $\hK$ equal to $-\infty$ along $\alongG$. So for the partition entropy along
the finite quotients of a residual chain the measure version of Bowen's question has a negative
answer, also at infinite index, and \cref{thm:criterion} is the exact criterion for universal preservation under the
expansion hypothesis \textup{(E)}. In \cref{thm:away} the number of $H$-orbits in $G/c_j$ is
$2^{j+1}$, and $c$ does not satisfy \textup{(E)} for the subgroup $G$ in place of $H$
(\cref{cor:away-ambient}). For the chain $(3^j\mathbb Z)_{j\in\N}$ of $\mathbb Z$ and
$H=2\mathbb Z$, \textup{(E)} fails and every invariant probability on a finite $H$-set with measurable
singletons has $\hK$ equal to $0$ along $\alongGH$, and so has its coinduced measure along $\alongG$
(\cref{sec:cycles}).

\subsection{Outline of the proof}

The proof of \cref{thm:partition,thm:symbolic} rests on two ideas, randomisation and concentration.
For a normal subgroup $N$ of finite index, $G/N$ is, as an $H$-set, a union of copies of $H/(H\cap N)$
indexed by $\Orb N$ (\cref{lem:orbit-decomposition}), and its $H$-equivariant permutations act
transitively on tuples with entries in distinct orbits (\cref{prop:transitivity}); the value of
$\CoInd(\mu)$ on a cylinder is a product over the cosets met by the window
(\cref{lem:coinduced-cylinders}). Along a separating chain the distinct cosets met by a fixed window
eventually give distinct subgroup orbits. If in addition $[G:H]=\infty$, the number of subgroup orbits
tends to infinity (\cref{lem:collisions}(a), (d), (e)). Randomisation: a microstate of $\mu$ on $G/c_j|_H$
precomposed with a uniformly random $H$-equivariant permutation is, by a second moment bound, a
microstate of $\CoInd(\mu)$ for most permutations (\cref{lem:most-perms}), which gives the lower bound
(\cref{prop:measure-lower}). Burton introduces independent uniform cyclic translations for unpaired
blocks and linked pairs, using a common translation within each linked pair \cite[\S3.6,
p.~18]{Burton2015Withdrawn}, and applies this construction in the proof of Theorem~1.4
\cite[pp.~22--23]{Burton2015Withdrawn}. Our argument averages over the centraliser of the restricted
quotient action, which also permutes the subgroup orbits. For an ergodic action with a finite-valued
observable and finite-index normal subgroups $\Gamma_i$ tending to the identity, Bowen proves the
equality of two entropies by taking the uniform measure on the configurations on
$\Gamma_i\backslash\Gamma$ whose window statistics approximate those of the process, read as periodic
points \cite[Theorem~4.1 and Lemma~4.2, pp.~9--11]{Bowen2011Expansive}, and Austin compares this proof
with that of his Theorem~E \cite[pp.~80--81]{Austin2016Additivity}. Concentration: for ergodic $\mu$,
a mean ergodic theorem in $L^2(\mu)$ makes a microstate close to $\mu$ on all but few orbits
(\cref{prop:mean-ergodic,prop:ergodic-upper}). \Cref{sec:kerr} turns Kerr's count into the projected
count of an image measure (\cref{prop:kerr-bowen}(c)) and proves the two inequalities of
\cref{thm:partition} (\cref{prop:kerr-le,prop:kerr-ge}).

The converse of \cref{thm:criterion} rests on rigidity on subgroup orbits. Suppose that $N_k$ fixes every
point of a finite factor $L$. For $j\ge k$, the action on $L$ factors through $D_j$. Under
\textup{(E)}, a labelling with small equivariance defects can then be repaired on each $D_j$-orbit,
with an error at most $2/\kappa$ times the sum of those defects (\cref{lem:repair}), while in the
coinduced measure the coordinates over distinct cosets of $H$ are independent
(\cref{lem:lifted-test}). An element $g$ of $\Jc\setminus H$ acts on all of $G/c_j$ as an element of
$H$ representing it modulo $c_j$, which may depend on $j$; a repaired labelling must respect this
element, and independent coset coordinates violate it with positive probability. In the finite-index
case with $c_k\le H$, the representative patterns of a repaired labelling factor through $G/c_k$. For
the quotient witnesses chosen below, their number is strictly smaller than $\card L^{[G:H]}$
(\cref{thm:obstructions,lem:level}). Exact finite models give the value zero for the base action
(\cref{prop:finite-actions}), and independent Bernoulli labels give the positive values for the
product actions (\cref{prop:product-entropy}); the two congruence chains obtain \textup{(E)} from
property (T) (\cref{lem:kazhdan-transfer,prop:integral-group}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0135}{\texttt{B0135}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where the result \texttt{R0331} is the case of
countable groups and standard Borel spaces of \cref{thm:partition} together with the case of
\cref{thm:symbolic} in which $X$ is closed in the product of the discrete topologies on $A$; in batch
\href{https://github.com/clareLab/math/tree/\revb/batches/B0195}{\texttt{B0195}} (commit
\href{https://github.com/clareLab/math/tree/\revb}{\texttt{\StrLeft{\revb}{8}}}) of the same
repository, where the results \texttt{R0531}, \texttt{R0532}, \texttt{R0533}, \texttt{R0534} and
\texttt{R0535} are \cref{thm:criterion}, \cref{thm:witnesses}, \cref{thm:obstructions},
\cref{thm:congruence} and \cref{thm:away} and the statement on the integer chain in \cref{sec:cycles}
is \texttt{integer\_chain\_without\_witness}; and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0046/lean}{\texttt{papers/P0046/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0046/lean-expansion}{\texttt{papers/P0046/lean-expansion}}
of \cite{li2026math}, which restate \texttt{R0331} and the five results of \texttt{B0195}, prove
\cref{thm:partition,thm:symbolic} as stated from declarations of \texttt{B0135}, and prove the
sharpness of \cref{lem:repair}(b) and the other statements whose rows in \cref{app:lean} name their
files. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex
\subsubsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. Groups are arbitrary unless they are said to be countable,
and actions are left actions. Throughout, $G$ is a group and $H\le G$ a subgroup.
For subgroups $K,L\le G$, $K\vee L$ is the subgroup generated by $K\cup L$; if $L$ is normal,
$K\vee L=KL$. For a subgroup
$N\le G$, $G/N$ is the set of left cosets $gN$, on which $G$ acts by $k\cdot gN=(kg)N$ and $H$ by
restriction, and $H/(H\cap N)$ is the set of left cosets in $H$ of $H\cap N$, with the action of $H$
by left multiplication. For every subgroup $K$ of a group $\Gamma$ we fix a representative
$\out(C)\in\Gamma$ of every left coset $C\in\Gamma/K$, so that $\out(C)K=C$; when an $H$-set $V$ is
given, we fix likewise a point $\out(O)\in O$ of every $H$-orbit $O$ of $V$. For $N\le G$, $\Orb N$
is the set of $H$-orbits of $G/N$.

A set $V$ with an action of a group $\Gamma$ is a $\Gamma$-set. For a set $A$, $A^\Gamma$ is the set
of maps $\Gamma\to A$; when $A$ carries a $\sigma$-algebra, $A^\Gamma$ carries the product
$\sigma$-algebra, generated by the coordinate maps $x\mapsto x(g)$. A finite alphabet is a finite
nonempty set with the discrete topology in which all singletons are measurable. For finite sets $V$
and $S$, $\card V$ and $\#S$ are their numbers of elements. For
finite nonempty $\Gamma$-sets the definitions below are the usual counting expressions; for other
$\Gamma$-sets and infinite alphabets they denote the indicated counting expressions with the
conventions on cardinalities, division, logarithms and values of measures stated in
\cref{app:lean}.

Entropies take values in the extended real line $\Rbar=[-\infty,+\infty]$; infima, suprema and upper
limits are taken in the complete lattice $\Rbar$, and $x/d=x\cdot d^{-1}$ for $x\in\Rbar$ and
$d\in\N$, $d\ge1$. The logarithm is natural; in entropy counts $\Log0=-\infty$
(\cref{def:logcard}), so that for $N,n\in\N$ with $n\ne0$ the quotient $\Log N/n$ is
the real number $(\log N)/n$ if $N\ne0$ and $-\infty$ if $N=0$. We take $0^0=1$. The binary entropy
is $\Hb(\kappa)=-\kappa\log\kappa-(1-\kappa)\log(1-\kappa)$ for $0<\kappa<1$ and $\Hb(0)=0$; it is
continuous on $[0,1)$. The function $\Log$ is monotone, and a real constant added to an entropy of
\cref{def:measentropy} moves inside its two infima.

Entropies along sequences $\mathcal U=(U_j)_{j\in\N}$ of $\Gamma$-sets and
$\mathcal U'=(U'_j)_{j\in\N}$ of $\Gamma'$-sets are compared by the \emph{comparison
principle}: let $X\subseteq A^\Gamma$ and $X'\subseteq A'^{\Gamma'}$. If for every finite
$W'\subseteq\Gamma'$ and all real $\delta'>0$ and $\eta>0$ there are a finite $W\subseteq\Gamma$ and
a real $\delta>0$ such that for all large $j$
\[
\frac{\Log\#\Map_{U_j}(X,W,\delta)}{\card{U_j}}\le\eta+\frac{\Log\#\Map_{U'_j}(X',W',\delta')}{\card{U'_j}},
\]
then $\htop(X;\mathcal U)\le\htop(X';\mathcal U')$; the same holds for projected entropies
$h(\mu;q;\mathcal U)\le h(\mu';q';\mathcal U')$, with $q\colon A\to A''$, $q'\colon B\to A''$,
tolerances $\varepsilon,\varepsilon'$ and the numbers of projected microstates in place of those of
topological microstates (\cref{def:microstates,def:topentropy,def:measentropy}). A hypothesis
without the term $\eta$ is a special case.

\subsubsection{Chains, microstates and entropy along a sequence of sets}\label{sec:defs-entropy}

\begin{definition}\label{def:residual}
A sequence $c=(c_j)_{j\in\N}$ of subgroups of $G$ is a \emph{residual chain} if every $c_j$ is
normal in $G$ and of finite index in $G$, $c_{j'}\le c_j$ whenever $j\le j'$, and
$\bigcap_{j\in\N}c_j=\{1\}$.
\end{definition}

\begin{definition}\label{def:logcard}
For $n\in\N$ let $\Log n=-\infty$ if $n=0$ and $\Log n=\log n\in\R\subseteq\Rbar$ if $n\ge1$.
\end{definition}

\begin{definition}\label{def:shift}
Let $\Gamma$ be a group and $A$ a set.
\begin{enumerate}[label=(\alph*)]
\item For $g\in\Gamma$ the \emph{shift} $s_g\colon A^\Gamma\to A^\Gamma$ is $(s_gx)(h)=x(g^{-1}h)$.
\item For a finite set $W\subseteq\Gamma$ and a map $a\colon W\to A$, the \emph{cylinder} of $a$ is
$\cyl aW=\{x\in A^\Gamma : x(w)=a(w)\text{ for all }w\in W\}$, with indicator
$\ind{\cyl aW}\colon A^\Gamma\to\R$. The maps
$W\to A$ are the \emph{patterns} on $W$, and the \emph{restriction} of $x\in A^\Gamma$ to $W$ is the
pattern $\restr xW\colon W\to A$, $\restr xW(w)=x(w)$.
\item For a $\Gamma$-set $V$, a map $\varphi\colon V\to A$ and $v\in V$, the \emph{name} of $v$ is
$\name\varphi(v)\in A^\Gamma$, $\name\varphi(v)(g)=\varphi(g^{-1}v)$. When $V$ is a $G$-set we write
$\nameon G\varphi(v)\in A^G$ and $\nameon H\varphi(v)\in A^H$ for the names under the action of $G$
and under the restricted action of $H$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:microstates}
Let $\Gamma$ be a group, $A$ a set and $V$ a $\Gamma$-set, and let $\varphi\colon V\to A$, a finite
set $W\subseteq\Gamma$ and $a\colon W\to A$ be given.
\begin{enumerate}[label=(\alph*)]
\item The \emph{frequency} of $a$ in $\varphi$ is the real number
\[
\freq_\varphi(W,a)=\frac{\#\{v\in V : \name\varphi(v)\in\cyl aW\}}{\card V}.
\]
\item Let $A$ carry a $\sigma$-algebra, $m$ be a measure on $A^\Gamma$ and $\varepsilon\in\R$. The set of
\emph{measure microstates} is
\[
\Mic_V(m,W,\varepsilon)=\bigl\{\varphi\colon V\to A : \abs{\freq_\varphi(W,b)-m(\cyl bW)}<\varepsilon
\text{ for every }b\colon W\to A\bigr\}.
\]
\item Let $X\subseteq A^\Gamma$. The set of \emph{forbidden points} of $\varphi$ is
\[
\forb WX(\varphi)=\{v\in V : \text{there is no }x\in X\text{ with }x(w)=\name\varphi(v)(w)\text{ for all }w\in W\},
\]
and for $\delta\in\R$ the set of \emph{topological microstates} is
\[
\Map_V(X,W,\delta)=\{\varphi\colon V\to A : \#\forb WX(\varphi)\le\delta\card V\}.
\]
\end{enumerate}
\end{definition}

For a finite partition Bowen counts the ordered partitions that approximate it and takes their
normalised logarithmic growth rate; he extends the definition to countable partitions, and the
value does not depend on the generating partition of finite Shannon entropy
\cite[Definitions~8, 10 and~14--16 and Theorem~2.1, pp.~9\,ff.]{Bowen2010JAMS}.

\begin{definition}\label{def:topentropy}
Let $\Gamma$ be a group, $A$ a set, $X\subseteq A^\Gamma$ and $\mathcal U=(U_j)_{j\in\N}$ a sequence of
$\Gamma$-sets. The \emph{topological entropy} of $X$ along $\mathcal U$ is
\[
\htop(X;\mathcal U)=\inf_{W\subseteq\Gamma\text{ finite}}\ \inf_{\delta\in\R,\,\delta>0}\ \limsup_{j\to\infty}
\frac{\Log\#\Map_{U_j}(X,W,\delta)}{\card{U_j}}\in\Rbar.
\]
\end{definition}

\begin{definition}\label{def:measentropy}
Let $\Gamma$ be a group, $A$ a set with a $\sigma$-algebra, $A'$ a set, $q\colon A\to A'$, $m$ a
measure on $A^\Gamma$ and $\mathcal U=(U_j)_{j\in\N}$ a sequence of $\Gamma$-sets. The maps
$q\circ\varphi\colon U_j\to A'$ with $\varphi\in\Mic_{U_j}(m,W,\varepsilon)$ are the \emph{projected
microstates}, and the \emph{projected entropy} of $m$ along $\mathcal U$ is
\[
h(m;q;\mathcal U)=\inf_{W\subseteq\Gamma\text{ finite}}\ \inf_{\varepsilon\in\R,\,\varepsilon>0}\ \limsup_{j\to\infty}
\frac{\Log\#\{q\circ\varphi : \varphi\in\Mic_{U_j}(m,W,\varepsilon)\}}{\card{U_j}}\in\Rbar.
\]
\end{definition}

The count of the maps $q\circ\varphi$ is of the kind of Kerr's count of restrictions of
homomorphisms to a coarser partition \cite[Definition~2.2, p.~3]{Kerr2013Partitions} and of Hayes's
entropy of a factor in the presence of the system, which counts the images of microstates under the
factor map \cite[Definition~2.4]{Hayes2015Pinsker}.

\begin{definition}\label{def:along}
Let $c=(c_j)_{j\in\N}$ be a sequence of subgroups of $G$. We write $\alongG$ for the sequence of
$G$-sets $G/c_j$, $\alongGH$ for the same sets with the restricted action of $H$, and $\alongH$ for
the sequence of $H$-sets $H/(H\cap c_j)$. Entropies along these sequences are taken
\emph{along $G/c_j$}, \emph{along $G/c_j|_H$} and
\emph{along $H/(H\cap c_j)$}.
\end{definition}

\begin{definition}\label{def:invariant}
Let $\Gamma$ be a group, $A$ a set with a $\sigma$-algebra and $\mu$ a measure on $A^\Gamma$. Then
$\mu$ is \emph{shift-invariant} if $(s_h)_*\mu=\mu$ for every $h\in\Gamma$, and \emph{shift-ergodic}
if $\mu(E)\in\{0,1\}$ for every measurable $E\subseteq A^\Gamma$ with $s_h^{-1}(E)=E$ for all
$h\in\Gamma$.
\end{definition}

\begin{definition}\label{def:equivariant}
Let a group $\Gamma$ act on a set $V$.
\begin{enumerate}[label=(\alph*)]
\item $\Aut\Gamma V\le\Sym(V)$ is the subgroup of the permutations $\sigma$ of $V$ with
$\sigma(gv)=g\sigma(v)$ for all $g\in\Gamma$ and $v\in V$.
\item For a set $I$, a tuple $t\colon I\to V$ has \emph{distinct orbits} if
$g\cdot t(i)\ne t(i')$ for all $i\ne i'$ in $I$ and all $g\in\Gamma$.
\end{enumerate}
\end{definition}

%% file: sections/counting.tex
The entropy inequalities below are reduced by the comparison principle of \cref{sec:conventions} to
inequalities between counts. This subsection bounds the number of maps that differ from a given
family in few coordinates, before and after composition with a map, and the product counts.

\begin{lemma}\label{lem:hamming}
Let $O$, $Y$, $V$ and $C$ be finite sets, $Y'$ a set and $Q\colon Y\to Y'$ a map, and for
$T\subseteq Y^O$ write $Q_*T=\{Q\circ\Psi : \Psi\in T\}$. In (a) and (b), $\kappa\in\R$ and
$0<\kappa\le1/2$.
\begin{enumerate}[label=(\alph*)]
\item Let $S,T\subseteq C^V$, and suppose that for every $s\in S$ there is $t\in T$ with
$\#\{v\in V : s(v)\ne t(v)\}\le\kappa\card V$. Then
\[
\#S\le\#T\cdot\exp\bigl(\card V\,\Hb(\kappa)\bigr)\cdot\card C^{\kappa\card V}.
\]
If moreover $V$ is nonempty and $\eta\in\R$ satisfies $\Hb(\kappa)+\kappa\log\card C\le\eta$, then
$\Log\#S/\card V\le\eta+\Log\#T/\card V$.
\item Let $\Good\subseteq Y$ and $T\subseteq Y^O$ be such that
$\#\{o\in O : \Psi(o)\notin\Good\}\le\kappa\card O$ for every $\Psi\in T$. Then
\[
\#Q_*T\le\exp\bigl(\card O\,\Hb(\kappa)\bigr)\cdot\#Q(\Good)^{\card O}\cdot\card Y^{\kappa\card O},
\]
the last factor being a real power.
\item Let $S_0\subseteq Y$ and $T\subseteq Y^O$, and suppose that $T$ contains every
$\Psi\colon O\to Y$ with $\Psi(o)\in S_0$ for all $o\in O$. Then $\#Q(S_0)^{\card O}\le\#Q_*T$. For
$N_0,N_V,m,n\in\N$ with $m>0$, $n>0$ and $N_0^m\le N_V$, one has $\Log N_0/n\le\Log N_V/(mn)$.
\item Let $S$, $T$ and $\kappa$ be as in (a). If $\card C\ge2$, then
\[
\#S\le\#T\cdot\exp\bigl(\card V\,\Hb(\kappa)\bigr)\cdot(\card C-1)^{\kappa\card V},
\]
and if moreover $V$ is nonempty and $\eta\in\R$ satisfies $\Hb(\kappa)+\kappa\log(\card C-1)\le\eta$,
then $\Log\#S/\card V\le\eta+\Log\#T/\card V$. If $\card C=1$, then every $S,T\subseteq C^V$
such that $T$ is nonempty whenever $S$ is satisfy $\#S\le\#T$ and $\Log\#S/\card V\le\Log\#T/\card V$.
\item Let $\kappa\in\R$, and let $\Good\subseteq Y$ and $T\subseteq Y^O$ be such that
$\#\{o\in O : \Psi(o)\notin\Good\}\le\kappa\card O$ for every $\Psi\in T$. With $m=\card O$,
$b=\#Q(\Good)$ and $a'=\#Q(Y)$,
\[
\#Q_*T\le\sum_{i=0}^{\max(0,\lfloor\kappa m\rfloor)}\binom mi(a'-b)^i\,b^{m-i}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
A logarithmic inequality holds when the count on its left is $0$, since $\Log0/n=-\infty$ for
$n\ne0$; otherwise all quotients are real. For a finite set $s$ of $n$ elements, the numbers
$p(t)=\kappa^{\card t}(1-\kappa)^{n-\card t}$, $t\subseteq s$, sum to $1$, and since $\kappa\le1-\kappa$,
$\log p(t)+n\Hb(\kappa)=(\kappa n-\card t)(\log(1-\kappa)-\log\kappa)\ge0$ when $\card t\le\kappa n$;
hence at most $\exp(n\Hb(\kappa))$ subsets $t\subseteq s$ have $\card t\le\kappa n$.

(a) For $s\in S$ choose $t\in T$ as in the hypothesis and put $B=\{v : s(v)\ne t(v)\}$. Then $s$ is
determined by $t$, $B$ and $\restr sB\in C^B$, where $\card B\le\kappa\card V$; so $\#S$ is at most
$\#T$ times $\exp(\card V\Hb(\kappa))$ times $\card C^{\card B}\le\card C^{\kappa\card V}$ (if
$\card V>0$, then $\card C\ge1$ or $S=T=\emptyset$; if $\card V=0$, then $\card B=0$). If
$S\ne\emptyset$, then $\#T\ge1$ and $\card C\ge1$, and taking logarithms and dividing by $\card V$
gives the second assertion.

(b) Write $m=\card O$, and for $B\subseteq O$ let $P(B)\subseteq Y'^O$ be the product of the sets
$Q(Y)$ for $o\in B$ and $Q(\Good)$ for $o\notin B$. For $\Psi\in T$ the set
$B=\{o : \Psi(o)\notin\Good\}$ has $\card B\le\kappa m$ and $Q\circ\Psi\in P(B)$, and there are at
most $\exp(m\Hb(\kappa))$ such $B$. If $\#Q(\Good)=0$, then either $m=0$ and both sides are $1$, or
$\card B\le m/2<m$ and $P(B)=\emptyset$; otherwise $\card Y\ge1$ and
$\#P(B)\le\card Y^{\card B}\#Q(\Good)^m\le\card Y^{\kappa m}\#Q(\Good)^m$.

(c) Every $\zeta\colon O\to Q(S_0)$ is $Q\circ\Psi$ for some $\Psi\in T$, with $\Psi(o)\in S_0$ and
$Q(\Psi(o))=\zeta(o)$, so $Q(S_0)^O\subseteq Q_*T$. If $N_0\ne0$, then $N_V\ge1$ and
$m\log N_0\le\log N_V$; divide by $mn$.

(d) If $\card C\ge2$, argue as in (a), choosing for $s\in S$ the set $B$ and then the values
$s(v)\ne t(v)$ on $B$: there are at most $(\card C-1)^{\card B}\le(\card C-1)^{\kappa\card V}$ of them,
as $\card C-1\ge1$; the logarithmic form follows as in (a). If $\card C=1$, then $C^V$ has one
element, so $\#S\le1\le\#T$ when $S\ne\emptyset$.

(e) For $\Psi\in T$ the set $B'=\{o : Q(\Psi(o))\notin Q(\Good)\}$ is contained in
$\{o : \Psi(o)\notin\Good\}$, so $\card{B'}\le\max(0,\lfloor\kappa m\rfloor)$, and $Q\circ\Psi$ takes values
in $Q(Y)\setminus Q(\Good)$ on $B'$ and in $Q(\Good)$ off $B'$. Counting these maps for each of the
$\binom mi$ sets $B'$ with $i$ elements gives the bound.
\end{proof}

%% file: sections/orbits.tex
\subsubsection{The coinduced subshift and the coinduced measure}\label{sec:orbits-coinduced}

\begin{definition}\label{def:coinduced-shift}
Let $A$ be a set.
\begin{enumerate}[label=(\alph*)]
\item For every $g\in G$ we choose $h_g\in H$ with $\out(gH)=gh_g$. The \emph{coset offset} of $g$ is
$\off(g)=h_g^{-1}\in H$. By
\cref{lem:coinduced-cylinders}(a), $\off(g)=\out(gH)^{-1}g$.
\item For $X\subseteq A^H$, the \emph{coinduced subshift} is
\[
\CoInd(X)=\bigl\{y\in A^G : \text{the map }H\to A,\ h\mapsto y(gh),\text{ lies in }X\text{ for every }g\in G\bigr\}.
\]
\item Let $A$ carry a $\sigma$-algebra and $m$ be a probability measure on $A^H$. Let
$\bigotimes_{C\in G/H}m$ be the product probability measure on $(A^H)^{G/H}$, and let
$\Psi\colon(A^H)^{G/H}\to A^G$ be $\Psi(x)(g)=x(gH)(\off(g))$; it is measurable, each coordinate
$x\mapsto x(gH)(\off(g))$ being a composition of coordinate maps. The \emph{coinduced measure} is
the image measure $\CoInd(m)=\Psi_*\bigl(\bigotimes_{C\in G/H}m\bigr)$ on $A^G$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:coset-data}
Let $W\subseteq G$ be finite and $A$ a set.
\begin{enumerate}[label=(\alph*)]
\item $\cosetidx W=\{wH : w\in W\}\subseteq G/H$, and $\off(W)=\{\off(w) : w\in W\}\subseteq H$ is the
\emph{offset window} of $W$.
\item For $b\colon W\to A$ and $C\in G/H$,
\[
\cps WbC=\bigl\{z\in A^H : z(\off(w))=b(w)\text{ for every }w\in W\text{ with }wH=C\bigr\}.
\]
If $A$ is finite, $\Cons(W,b,C)$ is the set of patterns $a\colon\off(W)\to A$ with
$a(\off(w))=b(w)$ for every $w\in W$ with $wH=C$.
\item For a $G$-set $V$, $C\in G/H$ and $v\in V$, the \emph{base point} is $\bp(C,v)=\out(C)^{-1}v$.
\end{enumerate}
\end{definition}

\subsubsection{The orbit decomposition}\label{sec:orbits-decomposition}

From now on $N$ is a normal subgroup of $G$, and names, frequencies, forbidden points and
microstates of maps on $G/N$ refer to the restricted action of $H$. Since $N$ is normal, $H\cap N$ is normal in $H$, $H/(H\cap N)$ is a group,
and $h\in H$ fixes a point $aN$ of $G/N$ if and only if $a^{-1}h^{-1}a\in N$, that is,
$h\in H\cap N$. For $O\in\Orb N$ and $k\in H$ we put $\pt(O,k(H\cap N))=k\out(O)$; by (a) of the next
lemma this defines a bijection $\pt\colon\Orb N\times H/(H\cap N)\to G/N$, with inverse $\pt^{-1}$.
For $\varphi\colon G/N\to A$ and $O\in\Orb N$ let $\varphi_O\colon H/(H\cap N)\to A$,
$\varphi_O(y)=\varphi(\pt(O,y))$, and $\cur\varphi\colon\Orb N\to A^{H/(H\cap N)}$,
$\cur\varphi(O)=\varphi_O$; for $\Phi\colon\Orb N\to A^{H/(H\cap N)}$ let $\uncur\Phi(v)=\Phi(O)(x)$,
where $(O,x)=\pt^{-1}(v)$. As $\pt$ is a bijection (\cref{lem:orbit-decomposition}(a)),
$\cur(\uncur\Phi)=\Phi$ and $\cur$ is a bijection from $A^{G/N}$ onto $(A^{H/(H\cap N)})^{\Orb N}$ with inverse $\uncur$. For $h\in H$,
$\nameon H\varphi(\pt(O,x))(h)=\varphi(\pt(O,h^{-1}x))$, so that
$\nameon H\varphi(\pt(O,x))=\name{\varphi_O}(x)$.

\begin{lemma}\label{lem:orbit-decomposition}
Let $A$ be a set.
\begin{enumerate}[label=(\alph*)]
\item For $O\in\Orb N$ and $k,k'\in H$ with $k(H\cap N)=k'(H\cap N)$ one has
$k\out(O)=k'\out(O)$. The map $\pt$ satisfies $\pt(O,hx)=h\pt(O,x)$ for $h\in H$, and it is a
bijection.
\item For every subgroup $N'$ of $G$ of finite index, the set of $H$-orbits of $G/N'$ is finite.
If $N$ has finite index, $H/(H\cap N)$ is finite and
$\card{G/N}=\card{\Orb N}\cdot\card{H/(H\cap N)}$.
\item Let $N$ have finite index, $X\subseteq A^H$, $W\subseteq H$ finite, $\varphi\colon G/N\to A$
and $\delta\in\R$. Then $\#\forb WX(\varphi)=\sum_{O\in\Orb N}\#\forb WX(\varphi_O)$,
\[
\cur\bigl(\Map_{G/N}(X,W,\delta)\bigr)=\Bigl\{\Phi\colon\Orb N\to A^{H/(H\cap N)} : \sum_{O\in\Orb N}\#\forb WX(\Phi(O))\le\delta\card{G/N}\Bigr\},
\]
and $\#\Map_{G/N}(X,W,\delta)$ is the number of elements of the set on the right.
\item Let $N$ have finite index, $A$ be finite, $X\subseteq A^H$, $W\subseteq H$ finite and
$\delta\in\R$. Then
\[
\#\Map_{H/(H\cap N)}(X,W,\delta)^{\card{\Orb N}}\le\#\Map_{G/N}(X,W,\delta).
\]
\item Let $N$ have finite index and $\varphi\colon G/N\to A$. For every finite $W\subseteq H$ and
$a\colon W\to A$,
\[
\freq_\varphi(W,a)=\frac1{\card{\Orb N}}\sum_{O\in\Orb N}\freq_{\varphi_O}(W,a),
\]
where the frequency on the left is taken in the $H$-set $G/N$ and those on the right in the
$H$-set $H/(H\cap N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $k^{-1}k'\in H\cap N$, then $k^{-1}k'$ fixes $\out(O)$, so $k\out(O)=k'\out(O)$; and
$\pt(O,hk(H\cap N))=hk\out(O)=h\pt(O,k(H\cap N))$. If $k\out(O)=k'\out(O')$, then $O=O'$, and
$k^{-1}k'\in H\cap N$ as it fixes $\out(O)$. A point $v$ of the orbit $O$ is $g^{-1}\out(O)$ for
some $g\in H$, that is, $v=\pt(O,g^{-1}(H\cap N))$.

(b) The set of $H$-orbits of the finite set $G/N'$ is a quotient of it. If $N$ has finite index,
$x\mapsto\pt(O,x)$ embeds $H/(H\cap N)$ into $G/N$, and the bijection $\pt$ gives the product formula.

(c) By the identity of names, $v=\pt(O,x)$ is a forbidden point of $\varphi$ if and only if $x$ is
a forbidden point of $\varphi_O$; counting along the bijection $\pt$ gives the sum. Applied to
$\varphi$ and to $\uncur\Phi$, for which $(\uncur\Phi)_O=\Phi(O)$, this shows that the bijection
$\cur$ maps $\Map_{G/N}(X,W,\delta)$ onto the set on the right; so both have the same number of
elements.

(d) If $\Psi(O)\in\Map_{H/(H\cap N)}(X,W,\delta)$ for every $O$, summing the bounds on forbidden
points over $O$ and using (b) puts $\Psi$ in the set on the right of (c); apply \cref{lem:hamming}(c)
to the finite set $Y=A^{H/(H\cap N)}$ with $Q$ the identity.

(e) By the identity of names and the bijection $\pt$, the number of $v\in G/N$ whose name lies in
$\cyl aW$ is $\sum_O\#\{x : \name{\varphi_O}(x)\in\cyl aW\}$; divide by
$\card{G/N}=\card{\Orb N}\cdot\card{H/(H\cap N)}$.
\end{proof}

\subsubsection{Equivariant permutations}\label{sec:orbits-perms}

We write $R_N=\Aut H{G/N}$ for the group of $H$-equivariant permutations of $G/N$.

\begin{proposition}\label{prop:transitivity}
\begin{enumerate}[label=(\alph*)]
\item Let a group $\Gamma$ act on a set $V$, $\sigma\in\Aut\Gamma V$, $I$ a set and $t\colon I\to V$.
Then $\sigma\circ t$ has distinct orbits if and only if $t$ has distinct orbits.
\item Let $R$ be a finite group acting on a set $T$, and $D\subseteq T$ a finite set with
$\sigma t\in D$ for all $\sigma\in R$ and $t\in D$, such that for all $t,t'\in D$ there is
$\sigma\in R$ with $\sigma t=t'$. Then for every $g\colon T\to\R$ and every $t_0\in D$,
\[
\Bigl(\sum_{\sigma\in R}g(\sigma t_0)\Bigr)\cdot\card D=\card R\cdot\sum_{s\in D}g(s).
\]
\item Let $N$ have finite index and $I$ be a finite set. For any two tuples
$t,t'\colon I\to G/N$ with distinct $H$-orbits there is $\sigma\in R_N$ with
$\sigma(t(i))=t'(i)$ for every $i\in I$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $g\sigma(t(i))=\sigma(t(i'))$ if and only if $gt(i)=t(i')$, as $\sigma$ is injective and
equivariant.

(b) For $t=\tau t_0\in D$, the bijection $\sigma\mapsto\sigma\tau$ of $R$ gives
$\sum_\sigma g(\sigma t)=\sum_\sigma g(\sigma t_0)$; summing over $t\in D$ and exchanging the sums,
each $t\mapsto\sigma t$ being a bijection of $D$, gives the identity.

(c) Write $(O_i,x_i)=\pt^{-1}(t(i))$ and $(O'_i,x'_i)=\pt^{-1}(t'(i))$. Two points $\pt(O,x)$ and
$\pt(O,x')$ of one orbit are $H$-translates of each other, so distinct $H$-orbits make $i\mapsto O_i$
and $i\mapsto O'_i$ injective, and $O_i\mapsto O'_i$ extends to a permutation $\pi$ of the finite set
$\Orb N$. Put $\theta(O_i)=x_i^{-1}x'_i$ and $\theta(O)=1$ for the other orbits, and let $\sigma$ be
the permutation of $G/N$ with $\sigma(\pt(O,y))=\pt(\pi(O),y\,\theta(O))$: it permutes the orbits
and acts on each by a right translation of the group $H/(H\cap N)$. Since $h(y\,\theta(O))=(hy)\theta(O)$
and $\pt(O,hy)=h\pt(O,y)$ (\cref{lem:orbit-decomposition}(a)), $\sigma$ is $H$-equivariant, and
$\sigma(t(i))=\pt(O'_i,x_ix_i^{-1}x'_i)=t'(i)$.
\end{proof}

%% file: sections/cosets.tex
We write $\iota\colon H\to G$ for the inclusion; for a finite set $W\subseteq H$, $\iota(W)\subseteq G$
is its image, and for $a'\colon\iota(W)\to B$, $a'\circ\iota\colon W\to B$ is $w\mapsto a'(w)$. For a
$G$-set $V$ and $\varphi\colon V\to A$, $\freq_\varphi(W,b)$ is computed with the action of $G$ for
a finite $W\subseteq G$ and with the restricted action of $H$ for a finite $W\subseteq H$; the name
$\nameon H\varphi(v)$ is the restriction of $\nameon G\varphi(v)$ to $H$.

\subsubsection{Offsets and the coinduced measure on cylinders}\label{sec:cosets-measure}

\begin{lemma}\label{lem:coinduced-cylinders}
Let $A$ be a set.
\begin{enumerate}[label=(\alph*)]
\item For $g\in G$, $h\in H$ and $C\in G/H$ one has $\off(g)=\out(gH)^{-1}g$ in $G$,
$\off(gh)=\off(g)\,h$ and $\off(\out(C))=1$.
\item Let $A$ carry a $\sigma$-algebra in which all singletons are measurable, and let $\mu$ be a
probability measure on $A^H$. For every finite $W\subseteq G$ and every $b\colon W\to A$,
\[
\CoInd(\mu)\bigl(\cyl bW\bigr)=\prod_{C\in\cosetidx W}\mu\bigl(\cps WbC\bigr)\in[0,\infty].
\]
If moreover $\mu$ is shift-invariant, then for every finite $W\subseteq H$ and every
$a'\colon\iota(W)\to A$, $\CoInd(\mu)(\cyl{a'}{\iota(W)})=\mu(\cyl{a'\circ\iota}W)$.
\item Let $V$ be a $G$-set, $\sigma\in\Aut HV$, $\psi\colon V\to A$, $W\subseteq G$ finite,
$b\colon W\to A$ and $v\in V$. Then $\nameon G{\psi\circ\sigma}(v)\in\cyl bW$ if and only if
$\nameon H\psi\bigl(\sigma(\bp(C,v))\bigr)\in\cps WbC$ for every $C\in\cosetidx W$. Consequently, if
$V=G/N$ for a subgroup $N\le G$ such that $G/N$ is finite,
\[
\freq_{\psi\circ\sigma}(W,b)=\frac{\#\bigl\{v\in G/N : \sigma(\bp(C,v))\in Y_C\text{ for every }C\in\cosetidx W\bigr\}}{\card{G/N}},
\]
the frequency being computed with the action of $G$, where
$Y_C=\{s\in G/N : \nameon H\psi(s)\in\cps WbC\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With $\out(gH)=gh_g$ (\cref{def:coinduced-shift}), $\out(gH)^{-1}g=h_g^{-1}=\off(g)$. Since
$(gh)H=gH$, $\off(gh)=\out(gH)^{-1}gh=\off(g)h$, and $\out(C)H=C$ gives $\off(\out(C))=1$.

(b) Cylinders and the sets $\cps WbC$ are finite intersections of preimages of singletons under
coordinate maps, hence measurable, and $\Psi$ is measurable (\cref{def:coinduced-shift}). A point
$x$ lies in $\Psi^{-1}(\cyl bW)$ if and only if $x(wH)(\off(w))=b(w)$ for every $w\in W$, that is,
$x(C)\in\cps WbC$ for every $C\in\cosetidx W$. So $\Psi^{-1}(\cyl bW)$ is a product set over the
finite set $\cosetidx W$, and its measure is the product. For $W\subseteq H$ every $w\in W$ has
$wH=H$; with $k=\out(H)\in H$, (a) gives $\off(w)=k^{-1}w$, so $\Psi(x)\in\cyl{a'}{\iota(W)}$ if and
only if $s_k(x(H))\in\cyl{a'\circ\iota}W$. The coordinate $x\mapsto x(H)$ maps
$\bigotimes_{C\in G/H}\mu$ to $\mu$, the shift $s_k$ is measurable, and
$\mu(s_k^{-1}(\cyl{a'\circ\iota}W))=\mu(\cyl{a'\circ\iota}W)$ by shift-invariance.

(c) Let $w\in W$ and $C=wH$. By (a), $\out(C)\off(w)=w$, and since $\sigma$ commutes with the action
of $H$,
\begin{equation}\label{eq:cosets-name}
\nameon H\psi\bigl(\sigma(\bp(C,v))\bigr)(\off(w))=\psi\bigl(\sigma(\off(w)^{-1}\out(C)^{-1}v)\bigr)
=\nameon G{\psi\circ\sigma}(v)(w).
\end{equation}
The condition on the left of the equivalence is $\nameon G{\psi\circ\sigma}(v)(w)=b(w)$ for every
$w\in W$, and the condition on the right is the same by \eqref{eq:cosets-name}, since $wH\in\cosetidx W$
for every $w\in W$. The frequency counts the $v$ with $\nameon G{\psi\circ\sigma}(v)\in\cyl bW$.
\end{proof}

\begin{proposition}\label{prop:measure-upper}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item $A$ is a finite set with a $\sigma$-algebra in which all singletons are measurable, $A'$ is a
set and $q\colon A\to A'$.
\item $c=(c_j)_{j\in\N}$ is a sequence of subgroups of $G$ each of finite index in $G$.
\item $\mu$ is a shift-invariant probability measure on $A^H$.
\end{enumerate}
Then
\[
h\bigl(\CoInd(\mu);q;\alongG\bigr)\le h\bigl(\mu;q;\alongGH\bigr).
\]
\end{proposition}

\begin{proof}
Write $\nu=\CoInd(\mu)$, and let $W\subseteq H$ be finite and $\varepsilon>0$. Every
$a\colon W\to A$ is $a'\circ\iota$ for some $a'\colon\iota(W)\to A$, the names for $G$ and for $H$
agree on $H$, so $\freq_\varphi(W,a)=\freq_\varphi(\iota(W),a')$, and
$\nu(\cyl{a'}{\iota(W)})=\mu(\cyl aW)$ by \cref{lem:coinduced-cylinders}(b). Hence
$\Mic_{G/c_j}(\nu,\iota(W),\varepsilon)\subseteq\Mic_{G/c_j}(\mu,W,\varepsilon)$ for every $j$, the
left side for the action of $G$ and the right side for that of $H$, and the same inclusion holds for
the finite sets of projected microstates. As $\Log$ is monotone and division by $\card{G/c_j}$
preserves order, the comparison principle without slack gives the claim.
\end{proof}

\subsubsection{Collisions of \texorpdfstring{$H$}{H}-orbits in \texorpdfstring{$G/N$}{G/N}}\label{sec:cosets-collisions}

The base points $\bp(C,v)$ of the cosets met by a window have distinct $H$-orbits as soon as the
representatives of these cosets are separated modulo $H\vee N$, and tuples without distinct
$H$-orbits are rare when $G/N$ has many $H$-orbits.

\begin{lemma}\label{lem:collisions}
Let $N$ be a normal subgroup of $G$.
\begin{enumerate}[label=(\alph*)]
\item Let $W\subseteq G$ be finite, and suppose that $\out(C)^{-1}\out(C')\notin H\vee N$ for all
$C,C'\in\cosetidx W$ with $C\ne C'$. Then for every $v\in G/N$ the tuple
$(\bp(C,v))_{C\in\cosetidx W}$ has distinct $H$-orbits.
\end{enumerate}
Suppose in (b) and (c) that $N$ has finite index in $G$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $J$ be a finite set. Then
\[
\#\bigl\{t\colon J\to G/N : t\text{ does not have distinct $H$-orbits}\bigr\}\le\min\Bigl(1,\frac{\binom{\card J}2}{\card{\Orb N}}\Bigr)\card{G/N}^{\card J}.
\]
\item Let $I$ be a finite set and $y\colon I\to G$ a map such that the tuple
$(y_i^{-1}v)_{i\in I}$ has distinct $H$-orbits for every $v\in G/N$. For
$p=(p_1,p_2)\in(G/N)^2$ let $t_p\colon I\sqcup I\to G/N$ be the tuple equal to
$(y_i^{-1}p_1)_{i\in I}$ on the first copy of $I$ and to $(y_i^{-1}p_2)_{i\in I}$ on
the second. Then
\[
\#\bigl\{p\in(G/N)^2 : t_p\text{ does not have distinct $H$-orbits}\bigr\}\le\frac{\card I^2}{\card{\Orb N}}\,\card{G/N}^2.
\]
\end{enumerate}
Let $c=(c_j)_{j\in\N}$ be a sequence of subgroups of $G$.
\begin{enumerate}[label=(\alph*),resume]
\item Suppose that $c_{j'}\le c_j$ whenever $j\le j'$ and that $\bigcap_{j\in\N}(H\vee c_j)=H$. If
$g\in G\setminus H$, then there is $j_0$ with $g\notin H\vee c_j$ for every $j\ge j_0$.
\item Suppose that $c$ is a residual chain, $\bigcap_{j\in\N}(H\vee c_j)=H$ and $[G:H]=\infty$. Then
$\card{\Orb{c_j}}\to\infty$ as $j\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C\ne C'$ in $\cosetidx W$, $a=\out(C)$, $a'=\out(C')$, $v=gN$ and $k\in H$ with
$k\cdot(a^{-1}v)=a'^{-1}v$, that is, $g^{-1}ak^{-1}a'^{-1}g\in N$. As $N$ is normal,
$n=ak^{-1}a'^{-1}\in N$ and $a'^{-1}na'=a'^{-1}ak^{-1}\in N$, so $a^{-1}a'\in H\vee N$, contrary to
the hypothesis.

For (b) and (c): by \cref{lem:orbit-decomposition}(a), the $H$-orbit $O$ of every point of $G/N$ is the image
of $\{O\}\times H/(H\cap N)$ under $\pt$ and has $\card{H/(H\cap N)}=\card{G/N}/\card{\Orb N}$
elements (\cref{lem:orbit-decomposition}(b)), and so has its preimage under the bijection
$x\mapsto y\cdot x$ for any $y\in G$. A set of pairs is counted by summing the sizes of its fibres.

(b) For $i\ne i'$ in $J$, the tuples $t$ with $k\cdot t(i)=t(i')$ for some $k\in H$ are, under
$t\mapsto(\restr t{J\setminus\{i'\}},t(i'))$, the pairs $(r,x)$ with $x$ in the orbit of $r(i)$; there
are $\card{G/N}^{\card J}/\card{\Orb N}$ of them. Sum over the $\binom{\card J}2$ unordered pairs
$\{i,i'\}$ (a collision of $t(i)$ with $t(i')$ is one of $t(i')$ with $t(i)$), and note that the set
has at most $\card{G/N}^{\card J}$ elements.

(c) By the hypothesis for $v=p_1$ and $v=p_2$, a collision $k\cdot t_p(\lambda)=t_p(\lambda')$ with
$\lambda\ne\lambda'$ joins the two copies of $I$; after interchanging the roles of $i$ and $i'$
(and replacing $k$ by $k^{-1}$) if necessary, $p$ lies in
$S_{(i,i')}=\{(p_1,p_2) : k\cdot(y_i^{-1}p_1)=y_{i'}^{-1}p_2\text{ for some }k\in H\}$ for some
$(i,i')\in I\times I$. For fixed $p_1$ there are $\card{G/N}/\card{\Orb N}$ such $p_2$, so
$\#S_{(i,i')}=\card{G/N}^2/\card{\Orb N}$; sum over the $\card I^2$ pairs.

(d) As $g\notin\bigcap_j(H\vee c_j)$, there is $j_0$ with $g\notin H\vee c_{j_0}$, and
$H\vee c_j\le H\vee c_{j_0}$ for $j\ge j_0$.

(e) Let $M\in\N$. Choose distinct $C_1,\dots,C_M\in G/H$ and put $a_k=\out(C_k)$; then
$a_k^{-1}a_l\notin H$ for $k\ne l$. A residual chain is decreasing, so (d) gives $j_0$ with
$a_k^{-1}a_l\notin H\vee c_j$ for all $j\ge j_0$ and $k\ne l$, and (a), for $N=c_j$, $W=\{a_1,\dots,a_M\}$
and $v=1c_j$, shows that $a_1^{-1}v,\dots,a_M^{-1}v$ lie in $M$ distinct $H$-orbits. Hence
$\card{\Orb{c_j}}\ge M$, the set $\Orb{c_j}$ being finite (\cref{lem:orbit-decomposition}(b)).
\end{proof}

%% file: sections/upper.tex
This subsection compares the entropies of $\mu$ and of $X\subseteq A^H$ along $G/c_j|_H$ and along
$H/(H\cap c_j)$ through the decomposition of $G/c_j$ into $H$-orbits of \cref{sec:orbits}; the
microstate counts are compared for every $j$. For a normal subgroup $N$ of finite index in $G$, a
family $\Psi=(\Psi_O)_{O\in\Orb N}$ of maps $\Psi_O\colon H/(H\cap N)\to A$ defines the map
$\uncur\Psi\colon G/N\to A$ of \cref{sec:orbits-decomposition}.

\begin{proposition}\label{prop:measure-restricted}
Let $A$ be a set, $c=(c_j)_{j\in\N}$ a sequence of normal subgroups of finite index of $G$ and
$X\subseteq A^H$; in (a) and (b) let $A$ carry a $\sigma$-algebra and $\mu$ be a measure on $A^H$.
\begin{enumerate}[label=(\alph*)]
\item Let $N$ be a normal subgroup of finite index in $G$, $W\subseteq H$ finite, $\varepsilon\in\R$,
and $\Psi=(\Psi_O)_{O\in\Orb N}$ a family of maps $\Psi_O\colon H/(H\cap N)\to A$ with
$\Psi_O\in\Mic_{H/(H\cap N)}(\mu,W,\varepsilon)$ for every $O\in\Orb N$. Then
$\uncur\Psi\in\Mic_{G/N}(\mu,W,\varepsilon)$, for the restricted action of $H$ on $G/N$.
\item If $A$ is finite, then $h(\mu;q;\alongH)\le h(\mu;q;\alongGH)$ for every set $A'$ and every
$q\colon A\to A'$.
\item If $A$ is finite, then $\htop(X;\alongH)\le\htop(X;\alongGH)$.
\item If $A$ is finite and nonempty, then $\htop(X;\alongGH)\le\htop(X;\alongH)$.
\item If $A$ is finite and nonempty, then $\htop(X;\alongGH)=\htop(X;\alongH)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $a\colon W\to A$ and $t=\mu(\cyl aW)$. Since $\cur(\uncur\Psi)=\Psi$,
\cref{lem:orbit-decomposition}(e) writes $\freq_{\uncur\Psi}(W,a)$ as the average of the
$\card{\Orb N}\ge1$ numbers $\freq_{\Psi_O}(W,a)\in(t-\varepsilon,t+\varepsilon)$, and the average lies
in the same interval.

For (b)--(d) fix $j$ and write $N=c_j$, $m=\card{\Orb N}$ and $n=\card{H/(H\cap N)}$; then
$\card{G/N}=mn$ (\cref{lem:orbit-decomposition}(b)), and $m,n\ge1$, the orbit of the trivial coset
lying in $\Orb N$.

(b), (c) We use the comparison principle without slack, with the same window $W\subseteq H$ and the
same tolerance on both sides, and show $\Log N_0/n\le\Log N_V/(mn)$, where in (c)
$N_0=\#\Map_{H/(H\cap N)}(X,W,\delta)$ and $N_V=\#\Map_{G/N}(X,W,\delta)$, and in (b)
$N_0=\#\{q\circ f : f\in\Mic_{H/(H\cap N)}(\mu,W,\varepsilon)\}$ and
$N_V=\#\{q\circ\varphi : \varphi\in\Mic_{G/N}(\mu,W,\varepsilon)\}$. By \cref{lem:hamming}(c) it
suffices that $N_0^m\le N_V$. In (c) this is \cref{lem:orbit-decomposition}(d). In (b) let $T$ be
the image of $\Mic_{G/N}(\mu,W,\varepsilon)$ under $\cur$; every family $\Psi$ with
$\Psi_O\in\Mic_{H/(H\cap N)}(\mu,W,\varepsilon)$ for all $O$ lies in $T$, since $\Psi=\cur(\uncur\Psi)$
and (a) applies. \Cref{lem:hamming}(c), with $Y=A^{H/(H\cap N)}$ and $Q(f)=q\circ f$, gives
$N_0^m\le\#\{(q\circ\Psi_O)_O : \Psi\in T\}$, and this number is $N_V$, as composition with $q$
commutes with $\cur$ and $\cur$ is injective.

(d) We use the comparison principle with slack. Let $W\subseteq H$ be finite and $\delta,\eta>0$.
Since $\Hb(\kappa)+\kappa\log\card A\to0$ as $\kappa\to0$, there is $\kappa$ with $0<\kappa\le1/2$
and $\Hb(\kappa)+\kappa\log\card A\le\eta$. We take the window $W$ and the tolerance $\kappa\delta$ on
$G/N$, and show
\begin{equation}\label{eq:topological-slack}
\frac{\Log N_V}{mn}\le\eta+\frac{\Log N_0}{n},\qquad N_V=\#\Map_{G/N}(X,W,\kappa\delta),\quad N_0=\#\Map_{H/(H\cap N)}(X,W,\delta).
\end{equation}
By \cref{lem:orbit-decomposition}(c), $N_V=\#T$ for the set $T$ of families $\Phi$ with
$\sum_O\#\forb WX(\Phi_O)\le\kappa\delta mn$. For $\Psi\in T$, the number of orbits $O$ with
$\#\forb WX(\Psi_O)>\delta n$, that is, with $\Psi_O\notin\Good=\Map_{H/(H\cap N)}(X,W,\delta)$, times
$\delta n$ is at most $\kappa\delta mn$, so there are at most $\kappa m$ of them. So
\cref{lem:hamming}(b), with $Q$ the identity and $\card A^n$ maps $H/(H\cap N)\to A$, gives
$N_V\le\exp(m\Hb(\kappa))\,N_0^m\,\card A^{\kappa mn}$. If $N_V=0$, the left side of
\eqref{eq:topological-slack} is $-\infty$; otherwise $N_0>0$, and taking logarithms, with
$0\le\Hb(\kappa)$ and $m\le mn$, $\log N_V\le mn\eta+m\log N_0$; dividing by $mn$ gives
\eqref{eq:topological-slack}.

(e) follows from (c) and (d).
\end{proof}

%% file: sections/lower.tex
This subsection proves the inequality $\ge$ in statement (3) of \cref{thm:symbolic}: the projected
entropy of $\CoInd(\mu)$ along $G/c_j$ is at least that of $\mu$ along $G/c_j|_H$
(\cref{prop:measure-lower}). A microstate $\psi$
of $\mu$ on $G/c_j$ for the action of $H$ is composed with an $H$-equivariant permutation $\sigma$ of
$G/c_j$, and $\psi\circ\sigma$ is read with the action of $G$. For each sufficiently accurate
restricted microstate, at least half the equivariant permutations produce a coinduced microstate. The
good set of permutations may depend on the restricted microstate. This is \cref{lem:most-perms}, by a
second moment computation over $\Aut H{G/c_j}$, and a double count turns it into a comparison of the
numbers of projected microstates.

\subsubsection{Most equivariant permutations give microstates of the coinduced measure}\label{sec:lower-most}

For finite sets $I$ and $V$ we write $V^I$ for the set of maps $I\to V$; an element $\sigma$ of
$\Sym(V)$ acts on $V^I$ by $(\sigma t)(i)=\sigma(t(i))$. For $t,t'\in V^I$, $t\sqcup t'\in V^{I\sqcup I}$
is the tuple on the disjoint union of two copies of $I$ that is $t$ on the first copy and $t'$ on
the second.

\begin{lemma}\label{lem:most-perms}
Let $N$ be a normal subgroup of $G$ of finite index, and let $W\subseteq G$ be finite with
$\out(C)^{-1}\out(C')\notin H\vee N$ for all $C\ne C'$ in $\cosetidx W$. Let $A$ be a set with a
$\sigma$-algebra and $\mu$ a probability measure on $A^H$, and put $r=\card{\cosetidx W}$,
$o=\card{\Orb N}$ and $\beta_0=\min\bigl(1,(2r^2-r)/o\bigr)$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $A$ is finite and that every singleton of $A$ is measurable. Let $\varepsilon>0$
and $\beta,\tau\in\R$, put $K=\card{A^W}$, and let $\psi\colon G/N\to A$ be such that for every set
$S$ of maps $\off(W)\to A$
\[
\Bigl\lvert\frac{\#\{v\in G/N : \restr{\nameon H\psi(v)}{\off(W)}\in S\}}{\card{G/N}}
-\mu\bigl(\{z\in A^H : \restr z{\off(W)}\in S\}\bigr)\Bigr\rvert\le\tau .
\]
If $K\bigl((r\tau)^2+\beta_0\bigr)\le\beta\varepsilon^2$, then
\[
\#\bigl\{\sigma\in R_N : \psi\circ\sigma\notin\Mic_{G/N}(\CoInd(\mu),W,\varepsilon)\bigr\}\le\beta\card{R_N},
\]
the microstates of $\CoInd(\mu)$ being taken for the action of $G$ on $G/N$.
\item Let $\psi\colon G/N\to A$ and $b\colon W\to A$, and for $C\in G/H$ put
$Y_C=\{s\in G/N : \nameon H\psi(s)\in\cps WbC\}$. Then
\[
\sum_{\sigma\in R_N}\Bigl(\freq_{\psi\circ\sigma}(W,b)-\prod_{C\in\cosetidx W}\mu(\cps WbC)\Bigr)^2
\le\card{R_N}\cdot\Bigl(\Bigl(\prod_{C\in\cosetidx W}\frac{\#Y_C}{\card{G/N}}-\prod_{C\in\cosetidx W}\mu(\cps WbC)\Bigr)^2
+\beta_0\Bigr),
\]
where $\freq_{\psi\circ\sigma}(W,b)$ is taken for the action of $G$ on $G/N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $R=R_N$, $I=\cosetidx W$, $n=\card{G/N}>0$ and $P_C=\cps WbC$. Since $\mu$ is a probability
measure, $0\le\mu(S)\le1$ for every $S\subseteq A^H$.

(b) Put $\nu=\prod_{C\in I}\mu(P_C)\in[0,1]$, $u(v)=(\bp(C,v))_{C\in I}\in(G/N)^I$ and
$g(t)=\prod_{C\in I}\ind{Y_C}(t(C))$ for $t\in(G/N)^I$; then $0\le g\le1$, and by
\cref{lem:coinduced-cylinders}(c), $\freq_{\psi\circ\sigma}(W,b)=S_\sigma/n$ with
$S_\sigma=\sum_{v\in G/N}g(\sigma u(v))$. If $\beta_0=1$, (b) holds, since $S_\sigma/n$ and $\nu$
lie in $[0,1]$ and every term on the left is at most $1$; so let $\beta_0=(2r^2-r)/o$. By
\cref{lem:collisions}(a), $u(v)$ has distinct $H$-orbits for every $v$. Let
$D_2\subseteq(G/N)^{I\sqcup I}$ be the set of tuples with distinct $H$-orbits. By
\cref{prop:transitivity}(a) the group $R$ maps $D_2$ to itself, and by \cref{prop:transitivity}(c)
any two elements of $D_2$ are related by an element of $R$, so \cref{prop:transitivity}(b) gives,
for every function $f$ on $(G/N)^{I\sqcup I}$ and every $t_0\in D_2$,
\begin{equation}\label{eq:lower-orbit}
\sum_{\sigma\in R}f(\sigma t_0)=\card R\cdot e(f),\qquad e(f)=\frac{\sum_{s\in D_2}f(s)}{\card{D_2}}.
\end{equation}

Let $f(t\sqcup t')=(g(t)-\nu)(g(t')-\nu)$ and $\vartheta=\nu^2-\nu\le0$. As $g$ and $\nu$ take values in
$[0,1]$, $\vartheta\le f\le \vartheta+1$, and so $\vartheta\le e_0\le \vartheta+1$ for $e_0=e(f)$, with $e_0=0$ if
$D_2=\emptyset$. Expanding the square,
\[
\sum_{\sigma\in R}\Bigl(\frac{S_\sigma}n-\nu\Bigr)^2=\frac1{n^2}\sum_{v,v'\in G/N}\ \sum_{\sigma\in R}f\bigl(\sigma(u(v)\sqcup u(v'))\bigr).
\]
The inner sum is $\card R\,e_0$ when $u(v)\sqcup u(v')\in D_2$, by \eqref{eq:lower-orbit}, and at
most $\card R(\vartheta+1)$ otherwise. Let $x$ be the proportion of pairs $(v,v')$ with
$u(v)\sqcup u(v')\notin D_2$; by \cref{lem:collisions}(c) for $y_C=\out(C)$, $x\le r^2/o$, and the
left side is at most $\card R\,(e_0+(\vartheta+1-e_0)x)$.

Put $p=\prod_{C\in I}(\#Y_C/n)$. By distributivity, $\sum_{t\in(G/N)^I}g(t)=\prod_C\#Y_C$, so the
average of $g-\nu$ over $(G/N)^I$ is $p-\nu$, and the average of $f$ over $(G/N)^{I\sqcup I}$ is
$(p-\nu)^2$. Let $y$ be the proportion of tuples in $(G/N)^{I\sqcup I}$ outside $D_2$; by
\cref{lem:collisions}(b) for the set $I\sqcup I$ of $2r$ elements, $y\le\binom{2r}2/o=\beta_0$. As
$f\ge \vartheta$, $(p-\nu)^2\ge(1-y)e_0+\vartheta y$. If $x\le y$, then
$e_0+(\vartheta+1-e_0)x\le(1-y)e_0+\vartheta y+y$, as $\vartheta+1-e_0\ge0$; if $y\le x$, then
$e_0+(\vartheta+1-e_0)x=(1-y)e_0+\vartheta y+x+(y-x)(e_0-\vartheta)\le(1-y)e_0+\vartheta y+x$. In both cases the left side
of (b) is at most $\card R\,((p-\nu)^2+\max(x,y))$, and $\max(x,y)\le\beta_0$ since $r^2\le2r^2-r$.

(a) Fix $b\colon W\to A$. Since $P_C$ is the set of $z$ with $\restr z{\off(W)}\in\Cons(W,b,C)$,
$Y_C$ is the set of $s$ whose name restricted to $\off(W)$ lies in $\Cons(W,b,C)$, and the
hypothesis for $S=\Cons(W,b,C)$ gives $\abs{\#Y_C/n-\mu(P_C)}\le\tau$. Both numbers lie in $[0,1]$,
and for numbers $x_C,y_C\in[0,1]$ one has $\abs{\prod_Cx_C-\prod_Cy_C}\le\sum_C\abs{x_C-y_C}$ (by
induction on the number of factors, from $xP-yQ=(x-y)P+y(P-Q)$). So the first term on the right of
(b) is at most $(r\tau)^2$. Let $B_b$ be the set of $\sigma\in R$ with
$\abs{\freq_{\psi\circ\sigma}(W,b)-\CoInd(\mu)(\cyl bW)}\ge\varepsilon$. As
$\CoInd(\mu)(\cyl bW)=\prod_{C\in I}\mu(P_C)$ (\cref{lem:coinduced-cylinders}(b)), every $\sigma\in B_b$
contributes at least $\varepsilon^2$ to the left side of (b), so
$\#B_b\,\varepsilon^2\le\card R\,((r\tau)^2+\beta_0)$. If
$\psi\circ\sigma\notin\Mic_{G/N}(\CoInd(\mu),W,\varepsilon)$, then $\sigma\in B_b$ for some of the $K$
patterns $b$; summing over $b$, the number of such $\sigma$ times $\varepsilon^2$ is at most
$\card R\,\beta\varepsilon^2$, and dividing by $\varepsilon^2>0$ gives (a).
\end{proof}

\subsubsection{The lower bound}\label{sec:lower-bound}

\begin{proposition}\label{prop:measure-lower}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item $A$ is a finite nonempty set with a $\sigma$-algebra in which every singleton is measurable,
$\mu$ is a probability measure on $A^H$, $A'$ is a set and $q\colon A\to A'$.
\item $c=(c_j)_{j\in\N}$ is a residual chain with $\bigcap_{j\in\N}(H\vee c_j)=H$.
\item $[G:H]=\infty$.
\end{enumerate}
Then
\[
h(\mu;q;\alongGH)\le h(\CoInd(\mu);q;\alongG).
\]
\end{proposition}

\begin{proof}
We use the comparison principle with an additive slack for the projected entropies, with the sets
$G/c_j$ on both sides, the action of $H$ and the measure $\mu$ on the left, and the action of $G$ and
the measure $\CoInd(\mu)$ on the right. Let $W\subseteq G$ be finite and $\varepsilon,\eta>0$. Put
$K=\card{A^W}$, $r=\card{\cosetidx W}$, $M=\card{A^{\off(W)}}$ and
$B=2K(2r^2-r)/\varepsilon^2+(\log2)/\eta+1$. Then $K(2r^2-r)/B<\varepsilon^2/2$, and we fix a real
$\varepsilon'>0$ with $K\bigl((rM\varepsilon')^2+(2r^2-r)/B\bigr)\le\varepsilon^2/2$. The window on the
left is $\off(W)\subseteq H$ and the tolerance is $\varepsilon'$; we show that for all large $j$
\begin{equation}\label{eq:lower-slack}
\frac{\Log\#\{q\circ\varphi : \varphi\in\Mic_{G/c_j}(\mu,\off(W),\varepsilon')\}}{\card{G/c_j}}
\le\eta+\frac{\Log\#\{q\circ\varphi : \varphi\in\Mic_{G/c_j}(\CoInd(\mu),W,\varepsilon)\}}{\card{G/c_j}} .
\end{equation}

By \cref{lem:collisions}(e), $\card{\Orb{c_j}}\ge B$ for all large $j$. For distinct
$C,C'\in\cosetidx W$, $\out(C)^{-1}\out(C')\notin H$, and by \cref{lem:collisions}(d) and the
finiteness of $\cosetidx W$, $\out(C)^{-1}\out(C')\notin H\vee c_j$ for all such pairs and all large
$j$. Fix $j$ large enough for both, and write $V=G/c_j$, $R=R_{c_j}$ and $o=\card{\Orb{c_j}}$. As
$o\ge B$, $K\bigl((rM\varepsilon')^2+\min(1,(2r^2-r)/o)\bigr)\le\varepsilon^2/2$. Every
$\psi\in\Mic_V(\mu,\off(W),\varepsilon')$ satisfies the hypothesis of \cref{lem:most-perms}(a) with
$\tau=M\varepsilon'$, by the observation at the end of \cref{sec:kerr-names} for the at most $M$
patterns of a set $S$; so \cref{lem:most-perms}(a) with $\beta=1/2$ applies to $\psi$.

Let $Q=\{q\circ\varphi : \varphi\in\Mic_V(\mu,\off(W),\varepsilon')\}$ and
$\mathcal G=\{q\circ\varphi : \varphi\in\Mic_V(\CoInd(\mu),W,\varepsilon)\}$, finite sets of maps
$V\to A'$. For each $\zeta\in Q$ we choose one microstate $\psi$ with $\zeta=q\circ\psi$; by
\cref{lem:most-perms}(a), at least $\card R/2$ elements $\sigma\in R$ have
$\psi\circ\sigma\in\Mic_V(\CoInd(\mu),W,\varepsilon)$, hence $\zeta\circ\sigma\in\mathcal G$, the set of
these $\sigma$ depending on $\zeta$. Summing over $\zeta\in Q$ and exchanging the sums,
\[
\card R\cdot\#Q\le2\sum_{\sigma\in R}\#\{\zeta\in Q : \zeta\circ\sigma\in\mathcal G\}\le2\card R\cdot\#\mathcal G,
\]
since $\zeta\mapsto\zeta\circ\sigma$ is injective for each $\sigma$; so $\#Q\le2\,\#\mathcal G$. Finally
$\card V=o\cdot\card{H/(H\cap c_j)}\ge o\ge B>(\log2)/\eta$ by \cref{lem:orbit-decomposition}(b), so
$(\log2)/\card V\le\eta$, and $\Log\#Q/\card V\le\eta+\Log\#\mathcal G/\card V$, as
$\log\#Q\le\log2+\log\#\mathcal G$ when $\#Q\ne0$. This is \eqref{eq:lower-slack}.
\end{proof}

%% file: sections/topological.tex
This subsection compares the coinduced subshift $\CoInd(X)$ along $G/c_j$ with $X$ along $G/c_j|_H$
through the forbidden points of a single map $\varphi\colon G/c_j\to A$; the microstate sets are
compared for every $j$. As in \cref{sec:cosets}, $\iota\colon H\to G$ is the inclusion.

\begin{proposition}\label{prop:top-coinduced}
Let $A$ be a set and $X\subseteq A^H$. In (a)--(c), $A$ is finite and $c=(c_j)_{j\in\N}$ is a
sequence of subgroups of $G$ each of finite index in $G$.
\begin{enumerate}[label=(\alph*)]
\item $\htop(\CoInd(X);\alongG)\le\htop(X;\alongGH)$.
\item If $s_h(X)\subseteq X$ for every $h\in H$, then $\htop(X;\alongGH)\le\htop(\CoInd(X);\alongG)$.
\item If $s_h(X)\subseteq X$ for every $h\in H$, then $\htop(\CoInd(X);\alongG)=\htop(X;\alongGH)$.
\item Let $V$ be a $G$-set and $\varphi\colon V\to A$. For every finite $W\subseteq H$,
$\forb WX(\varphi)\subseteq\forb{\iota(W)}{\CoInd(X)}(\varphi)$, where the left side is computed with
the restricted action of $H$ on $V$ and the right side with the action of $G$.
\item Let $V$ be a $G$-set and $\varphi\colon V\to A$, and suppose that $s_h(X)\subseteq X$ for
every $h\in H$. For every finite $W\subseteq G$,
\[
\forb W{\CoInd(X)}(\varphi)\subseteq\forb{\off(W)}X(\varphi)\cup\bigcup_{w\in W}\bigl\{v\in V : \out(wH)^{-1}v\in\forb{\off(W)}X(\varphi)\bigr\},
\]
where $\forb W{\CoInd(X)}(\varphi)$ is computed with the action of $G$ and $\forb{\off(W)}X(\varphi)$
with the restricted action of $H$.
\item Let $V$ be a finite $G$-set and $\varphi\colon V\to A$, and suppose that $s_h(X)\subseteq X$
for every $h\in H$. For every finite $W\subseteq G$,
$\#\forb W{\CoInd(X)}(\varphi)\le\max\bigl(1,\card{\cosetidx W}\bigr)\cdot\#\forb{\off(W)}X(\varphi)$,
with the actions as in (e).
\end{enumerate}
\end{proposition}

\begin{proof}
(d) If $y\in\CoInd(X)$ agrees with $\nameon G\varphi(v)$ on $\iota(W)$, then $h\mapsto y(h)$ lies in
$X$ (the condition defining $\CoInd(X)$ for $g=1$) and agrees with $\nameon H\varphi(v)$ on $W$, so
$v\notin\forb WX(\varphi)$.

(e) Write $W'=\off(W)$, and let $v$ lie in none of the sets on the right. Then $X$ has a point $x_0$.
For $d\in G/H$ let $z(d)\in X$ agree with $\nameon H\varphi(\out(d)^{-1}v)$ on $W'$ if such a point
exists, and $z(d)=x_0$ otherwise. For $g\in G$ and $h\in H$, $y(g)=z(gH)(\off(g))$ satisfies
$y(gh)=(s_{\off(g)^{-1}}z(gH))(h)$ by \cref{lem:coinduced-cylinders}(a), so $h\mapsto y(gh)$ lies in
the invariant set $X$, and $y\in\CoInd(X)$. For $w\in W$ the first case occurs for $d=wH$, since
$\out(wH)^{-1}v\notin\forb{W'}X(\varphi)$, and $\off(w)\in W'$; as $\out(wH)\off(w)=w$,
$y(w)=\nameon H\varphi(\out(wH)^{-1}v)(\off(w))=\varphi(w^{-1}v)$. So $y$ agrees with
$\nameon G\varphi(v)$ on $W$.

(f) If $W\ne\emptyset$, the point $x_0$ in the proof of (e) can be taken from the set for $d=w_0H$
with $w_0\in W$, so $\forb W{\CoInd(X)}(\varphi)$ lies in the union over $d\in\cosetidx W$ of the
sets $\{v : \out(d)^{-1}v\in\forb{\off(W)}X(\varphi)\}$, each with $\#\forb{\off(W)}X(\varphi)$
elements, as $v\mapsto\out(d)^{-1}v$ is a bijection of $V$. If $W=\emptyset$, (e) gives
$\forb W{\CoInd(X)}(\varphi)\subseteq\forb{\off(W)}X(\varphi)$.

In (a) and (b) all sets of microstates are finite, and by the comparison principle without slack it
suffices to find, for every window and tolerance on the right, a window and a tolerance on the left
for which the set of microstates on the left is contained in that on the right for every $j$. (a) For
$W\subseteq H$ and $\delta>0$ take $\iota(W)$ and $\delta$, and use (d). (b) For $W\subseteq G$ and
$\delta>0$ take $\off(W)$ and $\delta/\max(1,\card{\cosetidx W})$, and use (f). (c) follows from (a)
and (b).
\end{proof}

\Cref{prop:top-coinduced}(c) and \cref{prop:measure-restricted}(e) give the statements (1) and (2)
of \cref{thm:symbolic}.

%% file: sections/ergodic.tex
This subsection proves the inequality that turns \cref{prop:measure-restricted}(b) into an equality
for shift-ergodic measures (\cref{prop:ergodic-upper}) and completes the proof of
\cref{thm:symbolic}. Each indicator $\ind{\cyl aW}$ is replaced by a convex combination of its
translates close to $\mu(\cyl aW)$ in $L^2(\mu)$ (\cref{prop:mean-ergodic}); it has the same orbit
sums, so a microstate of $\mu$ on $G/c_j$ for a large window restricts to microstates on all but few
$H$-orbits, and \cref{lem:hamming}(b) counts them.

\subsubsection{Convex averages}\label{sec:ergodic-averages}

For a measure $\mu$ on $A^\Gamma$ we write $L^2(\mu)$ for the real Hilbert space of classes of
square-integrable functions modulo $\mu$-null functions, with inner product
$\langle w,w'\rangle=\int ww'\,d\mu$ and norm $\nrm w$.

\begin{proposition}\label{prop:mean-ergodic}
Let $\Gamma$ be a countable group, $A$ carry a $\sigma$-algebra, and $\mu$ be a shift-invariant and
shift-ergodic probability measure on $A^\Gamma$. Let $F\colon A^\Gamma\to\R$ be measurable with
$\abs{F(x)}\le1$ for every $x$, and let $\delta>0$. Then there are a finite set $I$, reals
$t_i\ge0$ for $i\in I$ with $\sum_{i\in I}t_i=1$, and elements $k_i\in\Gamma$ for $i\in I$, such
that
\[
\int\Bigl(\sum_{i\in I}t_iF(s_{k_i}x)-\int F\,d\mu\Bigr)^2d\mu(x)<\delta .
\]
\end{proposition}

\begin{proof}
Composition with $s_h$ is a linear isometry $U_h$ of $L^2(\mu)$, as $s_h$ is measurable and preserves
$\mu$, and the classes $v_k$ of $F\circ s_k-\int F\,d\mu$, $k\in\Gamma$, satisfy $U_hv_k=v_{kh}$ and
are orthogonal to $\mathbf1$. The element $m$ of minimal norm of the closed convex hull of $\{v_k\}$
is unique, so $U_hm=m$ for every $h$; as $\Gamma$ is countable, the sets
$\bigcap_{h\in\Gamma}s_h^{-1}\{m\le t\}$ are strictly invariant and agree with $\{m\le t\}$ up to
null sets, so shift-ergodicity makes $m$ almost everywhere constant, and $m\perp\mathbf1$ gives
$m=0$. Hence some convex combination $\sum_it_iv_{k_i}$ has norm less than $\sqrt\delta$, which is
the assertion.
\end{proof}

\subsubsection{The ergodic upper bound}\label{sec:ergodic-upper}

\begin{proposition}\label{prop:ergodic-upper}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item $G$ is a countable group and $H\le G$ a subgroup.
\item $A$ is a finite nonempty set with a $\sigma$-algebra in which every singleton is measurable,
$A'$ is a set and $q\colon A\to A'$.
\item $c=(c_j)_{j\in\N}$ is a sequence of normal subgroups of finite index of $G$.
\item $\mu$ is a shift-invariant and shift-ergodic probability measure on $A^H$.
\end{enumerate}
Then
\[
h(\mu;q;\alongGH)\le h(\mu;q;\alongH).
\]
\end{proposition}

\begin{proof}
By the comparison principle with an additive slack it suffices to find,
for every finite $W\subseteq H$ and all real $\varepsilon,\eta>0$, a finite $W''\subseteq H$ and a
real $\varepsilon''>0$ such that for every $j$
\begin{equation}\label{eq:ergodic-step}
\frac{\Log\#\{q\circ\varphi : \varphi\in\Mic_{G/c_j}(\mu,W'',\varepsilon'')\}}{\card{G/c_j}}
\le\eta+\frac{\Log\#\{q\circ\varphi : \varphi\in\Mic_{H/(H\cap c_j)}(\mu,W,\varepsilon)\}}{\card{H/(H\cap c_j)}},
\end{equation}
the microstates on $G/c_j$ being taken for the action of $H$. Fix $W$, $\varepsilon$ and $\eta$.

Step 1 (parameters and averages). Since $\Hb(\kappa)+\kappa\log\card A\to0$ as $\kappa\to0$, there
is $\kappa$ with $0<\kappa\le1/2$ and $\Hb(\kappa)+\kappa\log\card A\le\eta$. Put $K=\card{A^W}$ and
$\delta_0=\kappa\varepsilon^2/(2(K+1))>0$. The group $H$ is countable, and for every
$a\colon W\to A$ the indicator $\ind{\cyl aW}$ is measurable, bounded by $1$, with integral
$\mu(\cyl aW)$; so \cref{prop:mean-ergodic} gives a finite set $I_a$, reals
$t_{a,i}\ge0$ with $\sum_{i\in I_a}t_{a,i}=1$ and elements $k_{a,i}\in H$ such that
$g_a(x)=\sum_{i\in I_a}t_{a,i}\ind{\cyl aW}(s_{k_{a,i}}x)$ satisfies
$\int(g_a-\mu(\cyl aW))^2d\mu<\delta_0$. Put
$W''=W\cup\bigcup_{a\colon W\to A}\bigcup_{i\in I_a}k_{a,i}^{-1}W$, $M=\card{A^{W''}}$ and
$\varepsilon''=\kappa\varepsilon^2/(2(K+1)(M+1))>0$.

Step 2 (properties of $g_a$). Since $s_kx\in\cyl aW$ means $x(k^{-1}w)=a(w)$ for every $w\in W$,
each $g_a$ depends only on $\restr x{W''}$, and $0\le g_a\le\sum_it_{a,i}=1$. Its orbit sums are
those of the indicator: for a finite $H$-set $V$, $\varphi\colon V\to A$ and $k\in H$ one has
$\name\varphi(kv)=s_k\name\varphi(v)$, and $v\mapsto kv$ is a bijection of $V$, so
$\sum_v\ind{\cyl aW}(s_k\name\varphi(v))=\sum_v\ind{\cyl aW}(\name\varphi(v))$; summing with the
weights $t_{a,i}$,
\[
\sum_{v\in V}g_a(\name\varphi(v))=\sum_{v\in V}\ind{\cyl aW}(\name\varphi(v))=\card V\,\freq_\varphi(W,a).
\]

Step 3 (bad orbits). Fix $j$; then $c_j$ is normal of finite index, and with $o=\card{\Orb{c_j}}$
and $n=\card{H/(H\cap c_j)}$ one has $o,n\ge1$ and $\card{G/c_j}=on$
(\cref{lem:orbit-decomposition}(b)). Let $\psi\in\Mic_{G/c_j}(\mu,W'',\varepsilon'')$, let
$a\colon W\to A$, put $m_a=\mu(\cyl aW)$, $\Theta_a=(g_a-m_a)^2$ and
$y(a,O)=\freq_{\psi_O}(W,a)-m_a$ for $O\in\Orb{c_j}$. By Step 2 for $V=H/(H\cap c_j)$ and by the
Cauchy--Schwarz inequality $(\sum_xf_x)^2\le n\sum_xf_x^2$,
\[
y(a,O)=\frac1n\sum_x\bigl(g_a(\name{\psi_O}(x))-m_a\bigr),\qquad
y(a,O)^2\le\frac1n\sum_x\Theta_a(\name{\psi_O}(x)),
\]
the sums running over $x\in H/(H\cap c_j)$. The function $\Theta_a$ depends only on the restriction to
$W''$ and $0\le \Theta_a\le1$. For such a function, both the average over the names of $\psi$ and the
integral are sums over the patterns $b\colon W''\to A$, weighted by $\freq_\psi(W'',b)$ and by
$\mu(\cyl b{W''})$ respectively, of the value of $\Theta_a$ at a point with restriction $b$; as each
weight differs from the other by less than $\varepsilon''$,
\[
\frac1{\card{G/c_j}}\sum_{v\in G/c_j}\Theta_a(\nameon H\psi(v))\le\int \Theta_a\,d\mu+M\varepsilon''
\le\delta_0+M\varepsilon''.
\]
Reindexed along the bijection $\pt$, with $\nameon H\psi(\pt(O,x))=\name{\psi_O}(x)$, the sum on the
left is $\sum_{O\in\Orb{c_j}}\sum_x\Theta_a(\name{\psi_O}(x))$, hence
$\sum_{O}y(a,O)^2\le o(\delta_0+M\varepsilon'')$. By the definition of measure microstates,
$\psi_O\notin\Mic_{H/(H\cap c_j)}(\mu,W,\varepsilon)$ if and only if $\abs{y(a,O)}\ge\varepsilon$
for some $a$; taking the union over the $K$ patterns $a$,
\[
\#\bigl\{O\in\Orb{c_j} : \psi_O\notin\Mic_{H/(H\cap c_j)}(\mu,W,\varepsilon)\bigr\}\cdot\varepsilon^2
\le Ko\bigl(\delta_0+M\varepsilon''\bigr)\le\kappa o\varepsilon^2,
\]
the last step because $M\varepsilon''\le\kappa\varepsilon^2/(2(K+1))$, so
$\delta_0+M\varepsilon''\le\kappa\varepsilon^2/(K+1)$. Thus at most $\kappa o$ orbits are bad.

Step 4 (counting). By Step 3 every $\Psi$ in the image $T$ of $\Mic_{G/c_j}(\mu,W'',\varepsilon'')$
under $\cur$ has at most $\kappa o$ orbits $O$ with $\Psi(O)\notin\Good=\Mic_{H/(H\cap c_j)}(\mu,W,\varepsilon)$,
so \cref{lem:hamming}(b), applied to $\Orb{c_j}$, the set $A^{H/(H\cap c_j)}$ of $\card A^n$ elements
and $Q(f)=q\circ f$, gives
\[
N_V\le\exp\bigl(o\Hb(\kappa)\bigr)\cdot N_0^{\,o}\cdot(\card A^n)^{\kappa o},\qquad
N_0=\#\{q\circ f : f\in\Good\},
\]
where $N_V=\#\{q\circ\varphi : \varphi\in\Mic_{G/c_j}(\mu,W'',\varepsilon'')\}$; indeed composing
with $q$ commutes with $\cur$, and $\cur$ is injective. If
$N_V=0$, the left side of \eqref{eq:ergodic-step} is $-\infty$. Otherwise $N_0>0$, since $N_0^o=0$ for $N_0=0$ as $o\ge1$, and
taking logarithms and dividing by $on$, with $n\ge1$ and $\Hb(\kappa)\ge0$,
\[
\frac{\log N_V}{on}\le\frac{\Hb(\kappa)}n+\frac{\log N_0}n+\kappa\log\card A
\le\eta+\frac{\log N_0}n ,
\]
which is \eqref{eq:ergodic-step}.
\end{proof}

\begin{proof}[Proof of \cref{thm:symbolic}]
Statements (1) and (2) are \cref{prop:top-coinduced}(c) and \cref{prop:measure-restricted}(e),
statement (3) is \cref{prop:measure-upper} together with \cref{prop:measure-lower}, and statement (4) is
\cref{prop:measure-restricted}(b). If $\mu$ is shift-ergodic, \cref{prop:ergodic-upper} gives
$h(\mu;q;\alongGH)\le h(\mu;q;\alongH)$, and with statement (4) this is statement (5).
\end{proof}

%% file: sections/kerr.tex
This subsection proves \cref{thm:partition} and \cref{cor:kerr-restricted} through projected
entropies of images of $\mu$ under name maps (\cref{prop:kerr-bowen}) and a coding lemma
(\cref{lem:coding}).

Throughout this subsection a group $\Gamma$ acts \emph{measurably} on a measurable space $X$ if every
map $x\mapsto gx$ is measurable, and the action \emph{preserves} a measure $\mu$ if $\mu$ is its image
under every map $x\mapsto gx$.

\needspace{12\baselineskip}
\begin{definition}\label{def:kerr}
Let a group $\Gamma$ act on a measurable space $X$, let $\mu$ be a measure on $X$ and
$\mathcal U=(U_j)_{j\in\N}$ a sequence of $\Gamma$-sets.
\begin{enumerate}[label=(\alph*)]
\item A \emph{finite partition} $\alpha$ of $X$ consists of a finite set $I_\alpha$ of labels and a
map $\alpha\colon X\to I_\alpha$ such that the \emph{cell} $\alpha^{-1}(i)$ is measurable for every
$i\in I_\alpha$; cells may be empty. For a map $\alpha\colon X\to I$ to a set $I$ and a finite
$W\subseteq\Gamma$, the \emph{$W$-code} of $x\in X$ is $\pcode\alpha W(x)\colon W\to I$,
$\pcode\alpha W(x)(s)=\alpha(s^{-1}x)$.
\item For a finite partition $\alpha$ of $X$, a finite $F\subseteq\Gamma$, $\delta\in\R$ and a
$\Gamma$-set $V$, put $W=\{1\}\cup F$ and let $R=\{\pcode\alpha W(x) : x\in X\}$ be the finite set
of $W$-codes that occur. Then $\PHom_V(\mu,\alpha,F,\delta)$ is the set of maps $\theta\colon V\to R$
such that
\begin{enumerate}[label=(H\arabic*)]
\item for every $s\in F$,
\[
\sum_{a\in I_\alpha}\#\bigl\{w\in V : \text{exactly one of }\theta(s^{-1}w)(1)=a\text{ and }\theta(w)(s)=a\text{ holds}\bigr\}<\delta\card V,
\]
\item and
\[
\sum_{\omega\in R}\Bigl\lvert\frac{\#\{v\in V : \theta(v)=\omega\}}{\card V}-\mu\bigl(\{x\in X : \pcode\alpha W(x)=\omega\}\bigr)\Bigr\rvert<\delta.
\]
\end{enumerate}
\item For finite partitions $\xi$ and $\alpha$ of $X$ and a map $f\colon I_\alpha\to I_\xi$,
\[
h(\mu;\xi,\alpha,f;\mathcal U)=\inf_{F\subseteq\Gamma\text{ finite}}\ \inf_{\delta\in\R,\,\delta>0}\ \limsup_{j\to\infty}
\frac{\Log\#\bigl\{(v\mapsto f(\theta(v)(1))) : \theta\in\PHom_{U_j}(\mu,\alpha,F,\delta)\bigr\}}{\card{U_j}}\in\Rbar,
\]
the set counted being a set of maps $U_j\to I_\xi$.
\item The \emph{partition entropy} of $\mu$ along $\mathcal U$ is
\[
\hK(\mu;\mathcal U)=\sup_{\xi}\ \inf_{(\alpha,f)\,:\,\xi=f\circ\alpha}\ h(\mu;\xi,\alpha,f;\mathcal U)\in\Rbar,
\]
the supremum being over all finite partitions $\xi$ of $X$ and the infimum over all finite partitions
$\alpha$ of $X$ and all maps $f\colon I_\alpha\to I_\xi$ with $\xi(x)=f(\alpha(x))$ for every $x\in X$.
\end{enumerate}
\end{definition}

\Cref{def:kerr} transcribes Kerr's Definitions~2.1--2.3 \cite[pp.~2--3]{Kerr2013Partitions}, which count
the restrictions to $\xi$ of the homomorphisms from the algebra generated by the translates of $\alpha$
over $F$ to the subsets of $\{1,\dots,d\}$ that are approximately equivariant and approximately
measure-preserving: here a homomorphism is recorded by the realised $(F\cup\{1\})$-code $\theta(v)$
it assigns to each point $v$, its restriction to $\xi=f\circ\alpha$ is $v\mapsto f(\theta(v)(1))$,
and the windows contain the identity.

\subsubsection{Names of partitions}\label{sec:kerr-names}

Let $\Gamma$ act measurably on $X$ and let $\alpha$ be a finite partition of $X$, with the
$\sigma$-algebra of all subsets on $I_\alpha$ and the product $\sigma$-algebra on $I_\alpha^\Gamma$.
The \emph{name map} $\pname\alpha\colon X\to I_\alpha^\Gamma$, $\pname\alpha(x)(s)=\alpha(s^{-1}x)$, is
measurable, $\pcode\alpha W(x)=\restr{\pname\alpha(x)}W$ and $\pname\alpha(hx)=s_h\pname\alpha(x)$. For
a probability measure $\mu$ on $X$, so that $X\ne\emptyset$, the image $\mu_\alpha$ of $\mu$ under
$\pname\alpha$ is a probability measure with
$\mu_\alpha(\{y:\restr yW\in S\})=\mu(\{x:\pcode\alpha W(x)\in S\})$ for finite $W\subseteq\Gamma$ and
$S\subseteq I_\alpha^W$, shift-invariant if the action preserves $\mu$.

For a set $A$ with a $\sigma$-algebra in which every singleton is measurable, a finite measure $m$ on
$A^\Gamma$, a finite $\Gamma$-set $V$, a finite $W\subseteq\Gamma$, a finite set $S$ of patterns on
$W$, $\varepsilon\in\R$ and $\varphi\in\Mic_V(m,W,\varepsilon)$, summing over $b\in S$ shows that the
proportion of $v\in V$ with $\restr{\name\varphi(v)}W\in S$ differs from $m(\{x:\restr xW\in S\})$ by
at most $\#S\cdot\varepsilon$. We use this observation throughout the subsection.

\begin{proposition}\label{prop:kerr-bowen}
Let a group $\Gamma$ act measurably on a measurable space $X$, let $\mu$ be a probability measure on
$X$ and $\alpha$ a finite partition of $X$.
\begin{enumerate}[label=(\alph*)]
\item Let $F\subseteq\Gamma$ be finite, $W=\{1\}\cup F$, $V$ a finite nonempty $\Gamma$-set and
$\delta>0$. If $\theta\in\PHom_V(\mu,\alpha,F,\delta)$, then the map $\psi\colon V\to I_\alpha$,
$\psi(v)=\theta(v)(1)$, lies in $\Mic_V(\mu_\alpha,W,(\card F+1)\delta/2)$.
\item Let $F$, $W$ and $V$ be as in (a) and $\delta,\kappa,\varepsilon\in\R$ with
$2\kappa\le\delta$, $\varepsilon>0$ and $\card{I_\alpha}^{\card W}\varepsilon\le\kappa$. If
$\psi\in\Mic_V(\mu_\alpha,W,\varepsilon)$, then there is $\theta\in\PHom_V(\mu,\alpha,F,\delta)$ with
$\#\{v\in V:\theta(v)(1)\ne\psi(v)\}\le\kappa\card V$.
\item For every sequence $\mathcal U=(U_j)_{j\in\N}$ of finite nonempty $\Gamma$-sets, every finite
partition $\xi$ of $X$ and every map $f\colon I_\alpha\to I_\xi$,
$h(\mu;\xi,\alpha,f;\mathcal U)=h(\mu_\alpha;f;\mathcal U)$, the right side being the projected
entropy of \cref{def:measentropy} of the measure $\mu_\alpha$ on $I_\alpha^\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b) are direct checks from (H1), (H2) and the observation at the end of
\cref{sec:kerr-names}, with two facts that give the factors $1/2$: for maps $x,y\colon V\to I_\alpha$
the sum over $a\in I_\alpha$ of the numbers of $w$ at which exactly one of $x(w)=a$ and $y(w)=a$ holds
is at least $2\#\{w:x(w)\ne y(w)\}$, and for real families $(x_i)$, $(y_i)$ over a finite set with
equal sums, $2\abs{x_i-y_i}\le\sum_k\abs{x_k-y_k}$ for every $i$.

(c) Let $K_j(F,\delta)$ be the set counted in \cref{def:kerr}(c) and
$M_j(W,\varepsilon)=\{f\circ\psi:\psi\in\Mic_{U_j}(\mu_\alpha,W,\varepsilon)\}$. Given a finite $W$ and
$\varepsilon>0$, let $N=\card{I_\alpha}^{\card{\{1\}\cup W}}$ and $\delta=\varepsilon/(2(N+1)(\card W+1))$;
by (a) and the observation at the end of \cref{sec:kerr-names} for the at most $N$ extensions to
$\{1\}\cup W$ of a pattern on $W$, $K_j(W,\delta)\subseteq M_j(W,\varepsilon)$, which gives
$h(\mu;\xi,\alpha,f;\mathcal U)\le h(\mu_\alpha;f;\mathcal U)$. Given a finite $F$, $\delta>0$ and a
real $\eta>0$, choose $\kappa$ with $0<\kappa\le\min(\delta/2,1/2)$ and
$\Hb(\kappa)+\kappa\log\card{I_\xi}\le\eta$, which exists as the left side tends to $0$ with $\kappa$,
and let $\varepsilon=\kappa/(N+1)$ with $N=\card{I_\alpha}^{\card{\{1\}\cup F}}$. By (b) and
\cref{lem:hamming}(a) with the alphabet $I_\xi$,
\[
\frac{\Log\#M_j(\{1\}\cup F,\varepsilon)}{\card{U_j}}\le\eta+\frac{\Log\#K_j(F,\delta)}{\card{U_j}}.
\]
Taking upper limits in the displayed inequality gives
\[
h(\mu_\alpha;f;\mathcal U)\le\eta+\limsup_j\frac{\Log\#K_j(F,\delta)}{\card{U_j}}.
\]
Since $\eta>0$ is arbitrary, the required inequality follows.
\end{proof}

\subsubsection{The coinduced space}\label{sec:kerr-space}

\begin{definition}\label{def:coinduced-space}
Let $H$ act on a set $Z$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{coinduced space} is
\[
\CoSp(Z)=\bigl\{y\colon G\to Z : y(gh)=h^{-1}y(g)\text{ for all }g\in G\text{ and }h\in H\bigr\},
\]
with the action of $G$ given by $(g\cdot y)(x)=y(g^{-1}x)$.
\item If $Z$ is a measurable space, $\CoSp(Z)$ carries the $\sigma$-algebra induced by the product
$\sigma$-algebra of $Z^G$. For a probability measure $\mu$ on $Z$, let $\rho\colon\CoSp(Z)\to Z^{G/H}$
be $\rho(y)(C)=y(\out(C))$. The \emph{coinduced measure} $\CoSp(\mu)$ on $\CoSp(Z)$ is the pull-back
of the product probability measure $\bigotimes_{C\in G/H}\mu$ along $\rho$: if $\rho$ is injective
and maps every measurable set to a $\bigotimes_{C\in G/H}\mu$-null-measurable set, then
$\CoSp(\mu)(E)=\bigl(\bigotimes_{C\in G/H}\mu\bigr)(\rho(E))$ for every measurable
$E\subseteq\CoSp(Z)$, and otherwise $\CoSp(\mu)=0$.
\end{enumerate}
\end{definition}

In the rest of this subsection $H$ acts on a measurable space $Z$, names of points of $Z$ are taken
under $H$ and those of points of $\CoSp(Z)$ under $G$, and $\CoSp(\mu)_\beta$ is the image of
$\CoSp(\mu)$ under $\pname\beta$. As $\out(gH)\off(g)=g$ (\cref{lem:coinduced-cylinders}(a)),
every $y\in\CoSp(Z)$ satisfies $y(g)=\off(g)^{-1}y(\out(gH))$, and for $z\colon G/H\to Z$ the map
$\lambda(z)(g)=\off(g)^{-1}z(gH)$ lies in $\CoSp(Z)$, as $\off(gh)=\off(g)h$.

\begin{lemma}\label{lem:coinduced-space}
Let $H$ act on a measurable space $Z$ and let $\mu$ be a probability measure on $Z$.
\begin{enumerate}[label=(\alph*)]
\item For every $x\in G$ the map $y\mapsto y(x)$ from $\CoSp(Z)$ to $Z$, and for every $g\in G$ the
map $y\mapsto gy$ from $\CoSp(Z)$ to itself, are measurable.
\item If $H$ acts measurably on $Z$, then $\rho$ is a bijection with inverse $\lambda$, both are
measurable, $\CoSp(\mu)$ is the image of $\bigotimes_{C\in G/H}\mu$ under $\lambda$, and $\CoSp(\mu)$
is a probability measure.
\item For finite partitions $\alpha,\beta$ of a measurable space $X$, the map
$x\mapsto(\alpha(x),\beta(x))$ with labels $I_\alpha\times I_\beta$ is a finite partition of $X$, the
\emph{join} $\alpha\vee\beta$. For a finite partition $\zeta$ of $Z$, the map
$\lift\zeta(y)=\zeta(y(1))$ with labels $I_\zeta$ is a finite partition of $\CoSp(Z)$, the
\emph{lift} of $\zeta$, and $\pname{\lift\zeta}(y)(g)=\zeta(y(g))$ for $y\in\CoSp(Z)$ and $g\in G$.
If $H$ acts measurably on $Z$ and $\mu_\zeta$ is a probability measure, then
$\CoSp(\mu)_{\lift\zeta}=\CoInd(\mu_\zeta)$.
\item If $H$ acts measurably on $Z$ and preserves $\mu$, then the action of $G$ on $\CoSp(Z)$
preserves $\CoSp(\mu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) and the assertions of (c) on partitions and names are coordinate checks from the identity
before the lemma and $\off(\out(C))=1$;
a pull-back along a measurable isomorphism is the image under its inverse. For
(c), $\pname{\lift\zeta}\circ\lambda=\Psi\circ\Pi$ with $\Pi(z)(C)=\pname\zeta(z(C))$ and the map
$\Psi(x)(g)=x(gH)(\off(g))$ of \cref{def:coinduced-shift}; by (b), $\CoSp(\mu)_{\lift\zeta}$ is the
image under $\Psi$ of the image $\bigotimes_C\mu_\zeta$ of $\bigotimes_C\mu$ under $\Pi$. For (d),
$\rho\circ(y\mapsto gy)\circ\lambda$ is $z\mapsto(\off(g^{-1}\out(C))^{-1}z(g^{-1}C))_C$, a permutation
of the coordinates followed by maps preserving $\mu$, so it preserves $\bigotimes_C\mu$, and (b) gives
the claim.
\end{proof}

\subsubsection{Lifted partitions and the two inequalities}\label{sec:kerr-lifted}

\begin{lemma}\label{lem:coding}
Let a group $\Gamma$ act measurably on a measurable space $X$, let $\mu$ be a probability measure on
$X$, $\mathcal U=(U_j)_{j\in\N}$ a sequence of finite nonempty $\Gamma$-sets, and $\kappa,\eta$ real
numbers with $0<\kappa\le1/2$.
\begin{enumerate}[label=(\alph*)]
\item Let $\xi,\alpha,\beta,\gamma$ be finite partitions of $X$ and $f_\xi\colon I_\alpha\to I_\xi$,
$g\colon I_\beta\to I_\alpha$, $f_\gamma\colon I_\beta\to I_\gamma$ maps with $\alpha=g\circ\beta$,
$\gamma=f_\gamma\circ\beta$ and $\xi=f_\xi\circ\alpha$; let $K_0\subseteq\Gamma$ be finite and
$\sigma\colon I_\xi^{K_0}\to I_\gamma$ a map. If $\Hb(\kappa)+\kappa\log\card{I_\gamma}\le\eta$ and
$\mu(\{x:\gamma(x)\ne\sigma(\pcode\xi{K_0}(x))\})\le\kappa/2$, then
\[
h(\mu_\beta;f_\gamma;\mathcal U)\le\eta+h(\mu_\alpha;f_\xi;\mathcal U).
\]
\item Let the action preserve $\mu$. Let $\xi,\alpha,\beta$ be finite partitions of $X$ and
$f_\alpha\colon I_\alpha\to I_\xi$, $f_\beta\colon I_\beta\to I_\xi$ maps with
$\xi=f_\alpha\circ\alpha=f_\beta\circ\beta$; let $E,W'\subseteq\Gamma$ be finite,
$\tau\colon I_\beta^E\to I_\alpha$ a map and $\varepsilon',\varrho$ real numbers with $\varepsilon'>0$,
$\varrho\le\kappa/2$ and $\card{W'}\varrho\le\varepsilon'/2$. If
$\Hb(\kappa)+\kappa\log\card{I_\xi}\le\eta$ and
$\mu(\{x:\alpha(x)\ne\tau(\pcode\beta E(x))\})\le\varrho$, then
\[
h(\mu_\beta;f_\beta;\mathcal U)\le\eta+\limsup_{j\to\infty}\frac{\Log\#\{f_\alpha\circ\varphi:\varphi\in\Mic_{U_j}(\mu_\alpha,W',\varepsilon')\}}{\card{U_j}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
In both parts let $W$ be the window named below, $N=\card{I_\beta}^{\card W}$,
$\varepsilon=\min(\varepsilon',\kappa)/(2(N+1))$ and $\psi\in\Mic_{U_j}(\mu_\beta,W,\varepsilon)$,
frequencies being compared with measures by the observation at the end of \cref{sec:kerr-names}. We
show that the map counted on the left is within $\kappa\card{U_j}$ points of a set no larger than the
set counted on the right, and conclude by \cref{lem:hamming}(a) and the upper limit; in (a), $W'$ and
$\varepsilon'>0$ are arbitrary, a real number moving inside infima.

(a) Let $W=\{1\}\cup W'\cup K_0$. As $\mu_\alpha$ is the image of $\mu_\beta$ under $x\mapsto g\circ x$,
$g\circ\psi\in\Mic_{U_j}(\mu_\alpha,W',\varepsilon')$, and $f_\gamma\circ\psi$ agrees with the map
$v\mapsto\sigma((f_\xi(g(\psi(k^{-1}v))))_{k\in K_0})$, a function of $f_\xi\circ g\circ\psi$, except where
$\restr{\name\psi(v)}W$ lies in a set of patterns of $\mu_\beta$-measure
$\mu(\{x:\gamma(x)\ne\sigma(\pcode\xi{K_0}(x))\})\le\kappa/2$, so at no more than
$(\kappa/2+N\varepsilon)\card{U_j}\le\kappa\card{U_j}$ points.

(b) Let $W=\{1\}\cup E\cup W'E$ with $W'E=\{se:s\in W',e\in E\}$,
$B_0=\{x:\alpha(x)\ne\tau(\pcode\beta E(x))\}$ and $\psi'(v)=\tau((\psi(e^{-1}v))_{e\in E})$. Off
$\bigcup_{s\in W'}sB_0$, of measure at most $\card{W'}\varrho$ by invariance,
$\alpha(s^{-1}x)=\tau((\pname\beta(x)(se))_{e\in E})$ for $s\in W'$, so
$\psi'\in\Mic_{U_j}(\mu_\alpha,W',\varepsilon')$ as $N\varepsilon+\card{W'}\varrho<\varepsilon'$; and
$f_\alpha\circ\psi'$ agrees with $f_\beta\circ\psi$ except where $\restr{\name\psi(v)}W$ lies in a set of
patterns of $\mu_\beta$-measure at most $\mu(B_0)\le\varrho$, so at no more than
$(\varrho+N\varepsilon)\card{U_j}\le\kappa\card{U_j}$ points.
\end{proof}

For a statement $P$, $[P]$ is $1$ if $P$ holds and $0$ otherwise, and $\{0,1\}$ carries the
$\sigma$-algebra of all its subsets. For a finite set $E\subseteq G$ and a finite set $T$ of
measurable subsets of $Z$, let $\scode ET\colon\CoSp(Z)\to\{0,1\}^{E\times T}$ be
$\scode ET(y)(e,t)=[y(e)\in t]$, and let $\cpart(T)$ be the finite partition
$z\mapsto(t\mapsto[z\in t])$ of $Z$ with labels $\{0,1\}^T$. Since $(e^{-1}y)(1)=y(e)$, the $E$-code of
$\lift{\cpart(T)}$ is $\scode ET$, the maps $E\to\{0,1\}^T$ being identified with $\{0,1\}^{E\times T}$.

\begin{proposition}\label{prop:kerr-le}
Let $H$ act measurably on a measurable space $Z$, let $\mu$ be a probability measure on $Z$ preserved
by the action, let $c$ be a residual chain of $G$ with $\bigcap_{j\in\N}(H\vee c_j)=H$, and let
$[G:H]=\infty$. Then $\hK(\CoSp(\mu);\alongG)\le\hK(\mu;\alongGH)$.
\end{proposition}

\begin{proof}
Write $\nu=\CoSp(\mu)$ and $\nu_\beta=\CoSp(\mu)_\beta$; $\nu$ is a probability measure on which $G$
acts measurably (\cref{lem:coinduced-space}(a),(b)).

Step 1 (lifted partitions). For finite partitions $\xi,\alpha$ of $Z$ and every
$f\colon I_\alpha\to I_\xi$, $h(\nu_{\lift\alpha};f;\alongG)=h(\mu;\xi,\alpha,f;\alongGH)$: $\mu_\alpha$
is a shift-invariant probability measure on $I_\alpha^H$ with $I_\alpha\ne\emptyset$
(\cref{sec:kerr-names}), so this follows from $\nu_{\lift\alpha}=\CoInd(\mu_\alpha)$
(\cref{lem:coinduced-space}(c)), \cref{prop:kerr-bowen}(c) and
\cref{prop:measure-upper,prop:measure-lower} with the alphabet $I_\alpha$ and $q=f$.

Step 2 (approximation by codes). For every finite partition $\gamma$ of $\CoSp(Z)$ and every
$\varrho>0$ there are $E$, $T$ as above and a map $\sigma\colon\{0,1\}^{E\times T}\to I_\gamma$ with
$\nu(\{y : \gamma(y)\ne\sigma(\scode ET(y))\})\le\varrho$. Indeed, the sets $\scode ET^{-1}(S)$ for
all $E$, $T$ and $S\subseteq\{0,1\}^{E\times T}$ form a ring of measurable sets
(\cref{lem:coinduced-space}(a)) that contains $\CoSp(Z)$ and generates its $\sigma$-algebra, so each
cell $\gamma^{-1}(i)$ has such a set $t_i$ with $\nu(t_i\mathbin\triangle\gamma^{-1}(i))<\varrho/(\card{I_\gamma}+1)$;
with $E$, $T$ the unions of those used, let $\sigma(u)$ be a label $i$ with $u\in\scode ET(t_i)$ if
there is one and any label otherwise. Off the union of the sets $t_i\mathbin\triangle\gamma^{-1}(i)$, $\sigma(\scode ET(y))=\gamma(y)$.

Step 3 (the inequality). Fix a finite partition $\gamma$ of $\CoSp(Z)$ and a real $\eta>0$, choose
$\kappa$ with $0<\kappa\le1/2$ and $\Hb(\kappa)+\kappa\log\card{I_\gamma}\le\eta$, take $E$, $T$,
$\sigma$ by Step 2 with $\varrho=\kappa/2$, and let $\xi=\cpart(T)$, so that $\pcode{\lift\xi}E=\scode ET$.
For a finite partition $\alpha$ of $Z$ and $f$ with $\xi=f\circ\alpha$ let $\beta=\gamma\vee\lift\alpha$,
so that $\gamma$, $\lift\alpha$ and $\lift\xi$ are $\mathrm{pr}_1\circ\beta$, $\mathrm{pr}_2\circ\beta$
and $f\circ\lift\alpha$. By \cref{prop:kerr-bowen}(c), \cref{lem:coding}(a) (with $\lift\xi$,
$\lift\alpha$, $\beta$, $\gamma$ and $K_0=E$) and Step 1, the term of $\hK(\nu;\alongG)$ at $\gamma$ is
at most $h(\nu_\beta;\mathrm{pr}_1;\alongG)\le\eta+h(\mu;\xi,\alpha,f;\alongGH)$; the infimum over
$(\alpha,f)$ gives the claim, $\eta$ being arbitrary.
\end{proof}

\begin{proposition}\label{prop:kerr-ge}
Let $H$ act measurably on a measurable space $Z$, let $\mu$ be a probability measure on $Z$ preserved
by the action, let $c$ be a residual chain of $G$ with $\bigcap_{j\in\N}(H\vee c_j)=H$, and let
$[G:H]=\infty$. Then $\hK(\mu;\alongGH)\le\hK(\CoSp(\mu);\alongG)$.
\end{proposition}

\begin{proof}
Write $\nu=\CoSp(\mu)$; $G$ acts measurably on $\CoSp(Z)$ and preserves $\nu$
(\cref{lem:coinduced-space}(a),(d)). For a finite partition $\xi$ of $Z$, by \cref{prop:kerr-bowen}(c)
it suffices to bound the term of $\hK(\mu;\alongGH)$ at $\xi$ by $\eta+\limsup_jL_j$ for every finite
partition $\beta$ of $\CoSp(Z)$ and $f_\beta$ with $\lift\xi=f_\beta\circ\beta$, real $\eta>0$, finite
$W'\subseteq G$ and real $\varepsilon'>0$, $L_j$ being the normalised $\Log$ of
$\#\{f_\beta\circ\varphi:\varphi\in\Mic_{G/c_j}(\nu_\beta,W',\varepsilon')\}$. Choose $\kappa$ with
$0<\kappa\le1/2$ and $\Hb(\kappa)+\kappa\log\card{I_\xi}\le\eta$, let
$\varrho=\min(\kappa/2,\varepsilon'/(2(\card{W'}+1)))$, take $E$, $T$, $\sigma$ by Step 2 of the proof
of \cref{prop:kerr-le} for $\beta$, and let $\alpha=\xi\vee\cpart(T)$ and
$\tau(u)=\sigma((e,t)\mapsto u(e)_2(t))$, so that $\lift\xi=\mathrm{pr}_1\circ\lift\alpha$ and
$\tau(\pcode{\lift\alpha}E(y))=\sigma(\scode ET(y))$. \Cref{lem:coding}(b) with $\lift\xi$, $\beta$,
$\lift\alpha$, $f_\beta$, $\mathrm{pr}_1$ and $\tau$ bounds
$h(\nu_{\lift\alpha};\mathrm{pr}_1;\alongG)=h(\mu;\xi,\alpha,\mathrm{pr}_1;\alongGH)$ (Step 1 of the
proof of \cref{prop:kerr-le}) by $\eta+\limsup_jL_j$, and the left side is at least the term at $\xi$.
\end{proof}

\Cref{prop:kerr-le,prop:kerr-ge} prove \cref{thm:partition}.

\begin{corollary}\label{cor:kerr-restricted}
Let $G$ be a group, $H\le G$ a subgroup and $c$ a residual chain of $G$. Let $H$ act measurably on a
measurable space $Z$ and let $\mu$ be a probability measure on $Z$ preserved by the action.
\begin{enumerate}[label=(\alph*)]
\item If $[G:H]=\infty$ and $\bigcap_{j\in\N}(H\vee c_j)=H$, then
$\hK(\mu;\alongH)\le\hK(\CoSp(\mu);\alongG)$.
\item If $[G:H]=\infty$, $\bigcap_{j\in\N}(H\vee c_j)=H$, $G$ is countable and every measurable set
$E\subseteq Z$ with $\{z\in Z : hz\in E\}=E$ for every $h\in H$ has $\mu(E)=0$ or $\mu(E)=1$, then
$\hK(\CoSp(\mu);\alongG)=\hK(\mu;\alongH)$.
\item If $G$ is countable and the action is ergodic for $\mu$, then
$\hK(\mu;\alongH)=\hK(\mu;\alongGH)$.
\end{enumerate}
\end{corollary}

\begin{proof}
The sets $G/c_j$ and $D_j$ are finite and nonempty (\cref{lem:orbit-decomposition}(b)). For finite
partitions $\xi$, $\alpha$ of $Z$ and $f\colon I_\alpha\to I_\xi$, $\mu_\alpha$ is a shift-invariant
probability measure on $I_\alpha^H$ with $I_\alpha\ne\emptyset$ (\cref{sec:kerr-names}), and
\cref{prop:kerr-bowen}(c) turns the counts of \cref{def:kerr} along $\alongH$ and $\alongGH$ into
$h(\mu_\alpha;f;\alongH)\le h(\mu_\alpha;f;\alongGH)$ (\cref{prop:measure-restricted}(b)); so
$\hK(\mu;\alongH)\le\hK(\mu;\alongGH)$. If $G$ is countable and the condition of (b) holds, then
$\mu_\alpha$ is shift-ergodic, as $\pname\alpha^{-1}(E)$ is strictly invariant for a strictly
shift-invariant measurable $E$, and \cref{prop:ergodic-upper} gives the reverse inequality. An
ergodic action satisfies the condition of (b) (for $E$ as there, $h^{-1}E\mathbin\triangle E=\emptyset$),
and neither comparison uses $[G:H]=\infty$ or $\bigcap_j(H\vee c_j)=H$; this proves (c). With \cref{prop:kerr-ge} the first
comparison gives (a), and with \cref{prop:kerr-le} both give (b).
\end{proof}

%% file: sections/obstructions.tex
This section proves \cref{thm:obstructions}. Under \textup{(E)} a map with few defects to a finite
$H$-set on which $N_j$ acts trivially is repaired to an exactly equivariant map (\cref{lem:repair}).
The microstates of a lifted finite factor have few defects, and an element of $\Jc\setminus H$, or for
finite index the family of all cosets of $H$, gives a relation that the repaired map satisfies and
the coinduced measure violates (\cref{lem:lifted-test}). \Cref{rem:expansion-tests} gives two tests
for \textup{(E)}.

For a map $\varphi\colon V\to L$ from a $\Gamma$-set $V$ to a $\Gamma$-set $L$ and $s\in\Gamma$,
the \emph{defect} of $\varphi$ at $s$ is
$e_s(\varphi)=\#\{v\in V:\varphi(sv)\ne s\varphi(v)\}$.

\subsection{Repair on subgroup orbits}\label{sec:obstructions-repair}

\begin{lemma}\label{lem:repair}
\begin{enumerate}[label=(\alph*)]
\item Let a group $\Gamma$ act on a finite set $D$, let $S\subseteq\Gamma$ be finite and
$\kappa>0$ a real number such that
$\kappa\,\#A\,\#(D\setminus A)\le\card D\sum_{s\in S}\#(sA\mathbin{\triangle}A)$ for every
$A\subseteq D$, and let $L$ be a nonempty set. For every map $b\colon D\to L$ there is $a\in L$
with
\[
\kappa\,\#\{x\in D:b(x)\ne a\}\le2\sum_{s\in S}\#\{x\in D:b(sx)\ne b(x)\}.
\]
\item Let $N$ be a normal subgroup of $G$ of finite index, $D=H/(H\cap N)$, and let
$S\subseteq H$ be finite and $\kappa>0$ a real number such that
$\kappa\,\#A\,\#(D\setminus A)\le\card D\sum_{s\in S}\#(sA\mathbin{\triangle}A)$ for every
$A\subseteq D$. Let $L$ be a nonempty $H$-set such that $hl=l$ for all $h\in H\cap N$ and
$l\in L$. For every map $\varphi\colon G/N\to L$ there is a map $\psi\colon G/N\to L$ with
$\psi(hv)=h\psi(v)$ for all $h\in H$ and $v\in G/N$ and
\[
\kappa\,\#\{v\in G/N:\varphi(v)\ne\psi(v)\}\le2\sum_{s\in S}e_s(\varphi).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $D$ is empty, every $a\in L$ will do. Otherwise let $n=\card D>0$, let $T=b(D)$ and
$A_a=b^{-1}(a)$ for $a\in T$, and choose $a_0\in T$ with $\#A_{a_0}=M$ largest. The sets
$A_a$, $a\in T$, partition $D$, so $\sum_{a\in T}\#A_a=n$ and $n-M=\#\{x:b(x)\ne a_0\}$. For
$s\in\Gamma$ and $A\subseteq D$, translation by $s$ maps $s^{-1}A\mathbin{\triangle}A$ onto
$A\mathbin{\triangle}sA$, and $\#s^{-1}A=\#A$; hence
$\#(sA\mathbin{\triangle}A)=\#(s^{-1}A\mathbin{\triangle}A)=2\#(A\setminus s^{-1}A)$. For
$A=A_a$ the set $A_a\setminus s^{-1}A_a$ consists of the $x$ with $b(x)=a$ and $b(sx)\ne b(x)$,
and summing over $a\in T$ gives
\[
\sum_{a\in T}\#(sA_a\mathbin{\triangle}A_a)=2\#\{x:b(sx)\ne b(x)\}.
\]
Since $\#(D\setminus A_a)=n-\#A_a\ge n-M$, the hypothesis for the sets $A_a$ gives
\[
\kappa\,n(n-M)=\sum_{a\in T}\kappa\,\#A_a(n-M)\le\sum_{a\in T}\kappa\,\#A_a\,\#(D\setminus A_a)
\le n\sum_{a\in T}\sum_{s\in S}\#(sA_a\mathbin{\triangle}A_a)
=2n\sum_{s\in S}\#\{x:b(sx)\ne b(x)\},
\]
and dividing by $n$ gives the assertion for $a=a_0$.

(b) The sets $D$ and $\Orb N$ are finite (\cref{lem:orbit-decomposition}(b)). For $x\in D$ the
representative $\out(x)\in H$ satisfies $\out(x)(H\cap N)=x$ (\cref{sec:conventions}); hence for
$h\in H$ there is $t\in H\cap N$ with $\out(hx)=h\out(x)t$. We remove the group coordinate: for
$O\in\Orb N$ let $b_O\colon D\to L$ be $b_O(x)=\out(x)^{-1}\varphi(\pt(O,x))$. For $s\in S$ and
$x\in D$ write $\out(sx)=s\out(x)t$ with $t\in H\cap N$. Since $t^{-1}$ fixes every point of $L$
and $\pt(O,sx)=s\pt(O,x)$ (\cref{lem:orbit-decomposition}(a)),
\[
b_O(sx)=t^{-1}\out(x)^{-1}s^{-1}\varphi(s\pt(O,x))=\out(x)^{-1}s^{-1}\varphi(s\pt(O,x)),
\]
so $b_O(sx)\ne b_O(x)$ if and only if $\varphi(sv)\ne s\varphi(v)$ for $v=\pt(O,x)$. By (a),
applied to the action of $H$ on $D$ by left multiplication, there is $a_O\in L$ with
$\kappa\#\{x:b_O(x)\ne a_O\}\le2\sum_{s\in S}\#\{x:b_O(sx)\ne b_O(x)\}$. Since $\pt$ is a
bijection, $\psi(\pt(O,x))=\out(x)a_O$ defines a map $\psi\colon G/N\to L$. For $h\in H$, with
$\out(hx)=h\out(x)t$ and $t\in H\cap N$,
$\psi(h\pt(O,x))=\psi(\pt(O,hx))=h\out(x)ta_O=h\out(x)a_O=h\psi(\pt(O,x))$, so $\psi$ is
equivariant. Moreover $\varphi(\pt(O,x))\ne\psi(\pt(O,x))$ if and only if $b_O(x)\ne a_O$.
Counting the sets on $G/N$ orbit by orbit through the bijection $\pt$
(\cref{lem:orbit-decomposition}(a)) and summing the inequalities of the orbits gives
\[
\kappa\,\#\{v:\varphi(v)\ne\psi(v)\}=\sum_{O\in\Orb N}\kappa\,\#\{x:b_O(x)\ne a_O\}
\le2\sum_{s\in S}\sum_{O\in\Orb N}\#\{x:b_O(sx)\ne b_O(x)\}=2\sum_{s\in S}e_s(\varphi).
\qedhere
\]
\end{proof}

The factor $2$ in (b) is attained. Let $G=H$ be the group $\{1,s\}$ of order two, $N=\{1\}$,
$S=\{s\}$ and $L=G$ with the action by left multiplication, and let $\varphi\colon G/N\to L$ be the
constant map with value $1$. Then $H\cap N$ acts trivially on $L$, the hypothesis of (b) holds with
$\kappa=4$, and every $\psi\colon G/N\to L$ with $\psi(hv)=h\psi(v)$ for all $h$ and $v$ satisfies
$4\,\#\{v:\varphi(v)\ne\psi(v)\}=2e_s(\varphi)$.

\subsection{Lifted finite factors}\label{sec:obstructions-lifted}

For $Z$, $\mu$, a finite set $L$ and a map $p$ as in \cref{lem:lifted-test}, $p$ with labels $L$ is a finite
partition $\zeta_p$ of $Z$, with lift $y\mapsto p(y(1))$ and $\pname{\lift{\zeta_p}}(y)(g)=p(y(g))$
(\cref{lem:coinduced-space}(c)); we write $m_p=\CoSp(\mu)_{\lift{\zeta_p}}$, a measure on $L^G$
whose microstates on a $G$-set $V$ are maps $V\to L$.

\begin{lemma}\label{lem:lifted-test}
Let $H$ act on a measurable space $Z$, let $\mu$ be a probability measure on $Z$, $L$ a set and
$p\colon Z\to L$ a map such that $p^{-1}(\{a\})$ is measurable for every $a\in L$, and write
$\nu_a=\mu(p^{-1}(\{a\}))$. In (a), (b) and (d) the action of $H$ on $Z$ is measurable, and in
(a), (c) and (f) the set $L$ is finite.
\begin{enumerate}[label=(\alph*)]
\item Let $L$ be an $H$-set with $p(hz)=hp(z)$ for all $h\in H$ and $z\in Z$. For $g\in
G\setminus H$ and $h'\in H$, with the bijection $\sigma(a)=\off(g)h'\off(1)^{-1}a$ of $L$,
\[
\CoSp(\mu)\bigl(\{y\in\CoSp(Z):p(y(g))=h'p(y(1))\}\bigr)=\sum_{a\in L}\nu_a\nu_{\sigma(a)}\le\sum_{a\in L}\nu_a^2,
\]
with equality on the right if $\nu_{ha}=\nu_a$ for all $h\in H$ and $a\in L$.
\item If $G/H$ is finite, then for every map $r\colon G/H\to L$,
\[
\CoSp(\mu)\bigl(\{y\in\CoSp(Z):p(y(\out(C)))=r(C)\text{ for every }C\in G/H\}\bigr)
=\prod_{C\in G/H}\nu_{r(C)}.
\]
\item If $\nu_a\ne1$ for every $a\in L$, then $\sum_{a\in L}\nu_a^2<1$.
\item Let $c=(c_j)_{j\in\N}$ be a sequence of subgroups of $G$ of finite index, $\zeta$ a finite
partition of $Z$, $W\subseteq G$ finite and $\varepsilon>0$ a real number such that
$\Mic_{G/c_j}(\CoSp(\mu)_{\lift\zeta},W,\varepsilon)=\emptyset$ for all large $j$. Then
$\hK(\CoSp(\mu);\alongG)=-\infty$.
\item Let $\Gamma$ be a group, $V$ a finite nonempty $\Gamma$-set, $A$ a finite set with a
$\sigma$-algebra in which every singleton is measurable, $m$ a probability measure on $A^\Gamma$,
$W\subseteq\Gamma$ finite, $\varepsilon\in\R$ and $\varphi\in\Mic_V(m,W,\varepsilon)$. For every
set $P$ of patterns $W\to A$,
\[
\#\{v\in V:\restr{\name\varphi(v)}W\in P\}\le\Bigl(m(\{x:\restr xW\in P\})+\frac{\card A^{\card W}
\varepsilon}2\Bigr)\card V.
\]
\item For every finite $W\subseteq G$ and every set $P$ of patterns $W\to L$,
$m_p(\{x\in L^G:\restr xW\in P\})=\CoSp(\mu)\bigl(\{y\in\CoSp(Z):(w\mapsto p(y(w)))\in P\}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $M=\bigotimes_{C\in G/H}\mu$. For a measurable action, $\CoSp(\mu)$ is a probability measure and
$\CoSp(\mu)(E)=M(\lambda^{-1}(E))$ for measurable $E$ (\cref{lem:coinduced-space}(b)), and the sets of
(a) and (b) are measurable, being finite unions of finite intersections of sets
$\{y:y(x)\in p^{-1}(\{a\})\}$ (\cref{lem:coinduced-space}(a)).

(a) By equivariance, $p(\lambda(z)(x))=\off(x)^{-1}p(z(xH))$. With $\sigma$ as in (a),
$p(\lambda(z)(g))=h'p(\lambda(z)(1))$ if and only if
$p(z(gH))=\sigma(p(z(H)))$. As $gH\ne H$, the preimage under $\lambda$ of the set of (a) is the disjoint
union over $a\in L$ of the sets $\{z:z(H)\in p^{-1}(\{a\}),\ z(gH)\in p^{-1}(\{\sigma a\})\}$, of
$M$-measure $\nu_a\nu_{\sigma a}$, and $\sum_a\nu_a\nu_{\sigma a}\le\frac12\sum_a(\nu_a^2+\nu_{\sigma a}^2)=\sum_a\nu_a^2$,
with equality if $\nu_{\sigma a}=\nu_a$ for every $a$, as for invariant $\nu$.

(b) As $\off(\out(C))=1$ (\cref{lem:coinduced-cylinders}(a)), $\lambda(z)(\out(C))=z(C)$, so the
preimage under $\lambda$ of the set of (b) is $\{z:z(C)\in p^{-1}(\{r(C)\})\text{ for all }C\}$.

(c) and (f) are immediate: $\sum_a\nu_a=1$ and $\nu_a^2<\nu_a$ where $0<\nu_a<1$; and
$\pname{\lift{\zeta_p}}(y)(w)=p(y(w))$.

(e) For a pattern $a$ on $W$ let $d_a$ be the frequency of $a$ in $\varphi$ minus $m(\cyl aW)$; then
$\abs{d_a}<\varepsilon$ for each of the at most $\card A^{\card W}$ patterns, and $\sum_ad_a=0$, as
the frequencies and the measures both sum to $1$. So
$\sum_{a\in P}d_a=\frac12\bigl(\sum_{a\in P}d_a-\sum_{a\notin P}d_a\bigr)\le\frac12\sum_a\abs{d_a}$.

(d) The action of $G$ on $\CoSp(Z)$ is measurable (\cref{lem:coinduced-space}(a)). For a finite
partition $\xi$ of $\CoSp(Z)$ let $\beta=\xi\vee\lift\zeta$, $K=\card{I_\beta}^{\card W}$ and
$\varepsilon'=\varepsilon/(2(K+1))$. By \cref{prop:kerr-bowen}(c) the term of
$\hK(\CoSp(\mu);\alongG)$ at $\xi$ is at most the upper limit of the normalised $\Log$ of
$\#\{\mathrm{pr}_1\circ\varphi:\varphi\in\Mic_{G/c_j}(\CoSp(\mu)_\beta,W,\varepsilon')\}$, and, as the
image of $\CoSp(\mu)_\beta$ under $x\mapsto\mathrm{pr}_2\circ x$ is $\CoSp(\mu)_{\lift\zeta}$ and at
most $K$ patterns lie over each pattern on $W$, $\varphi\mapsto\mathrm{pr}_2\circ\varphi$ maps this
microstate set into $\Mic_{G/c_j}(\CoSp(\mu)_{\lift\zeta},W,\varepsilon)$, which is empty for large
$j$; so the term is $-\infty$.
\end{proof}

\subsection{Proof of the finite-factor obstructions}\label{sec:obstructions-proof}

\begin{proof}[Proof of \cref{thm:obstructions}]
Let $S\subseteq H$ and $\kappa>0$ be given by \textup{(E)}, with $j_1\in\N$ such that the
inequality of \textup{(E)} holds on $D_j$ for every $j\ge j_1$ and every subset of $D_j$. Write
$S^{-1}=\{s^{-1}:s\in S\}$. Since $\mu$ is a probability measure, $Z$ is nonempty and so is $L$.
Let $\zeta_p$ and $m_p$ be as in \cref{sec:obstructions-lifted} and
$\nu_a=\mu(p^{-1}(\{a\}))$. The subgroups $c_j$ have finite index, so by \cref{lem:lifted-test}(d) it suffices in both cases to find a finite
$W\subseteq G$ and a real $\varepsilon>0$ with $\Mic_{V_j}(m_p,W,\varepsilon)=\emptyset$ for all
large $j$.

The tests. In case (a), $H\le H\vee c_j$
for every $j$, so $H\le\Jc$ and there is $g\in\Jc\setminus H$; let $k$ be as in (a), and put
\[
W=\{1,g\}\cup S^{-1},\quad K=\card L^{\card W},\quad q_0=\sum_{a\in L}\nu_a^2,\quad\delta=1-q_0,
\]
and take a real $\varepsilon>0$ with $K\varepsilon/2<\kappa\delta/(\kappa+4\card S)$; here $\delta>0$
by \cref{lem:lifted-test}(c). In case (b), $H$ contains the subgroup $c_k$ of
finite index, so $r=[G:H]$ is finite; put $d=\card L\ge1$ and $a_k=[G:c_k]$, let
$T_0=\{\out(C):C\in G/H\}$, and put
\[
W=\{1\}\cup T_0\cup S^{-1},\quad K=\card L^{\card W},\quad\theta=1-\frac{a_k}{d^r},
\]
and take a real $\varepsilon>0$ with $K\varepsilon/2<\kappa\theta/(\kappa+2r\card S)$; here
$\theta>0$ by the hypothesis $a_k<d^r$. In both cases put $\tau=K\varepsilon/2$.

Let $j\ge\max(j_1,k)$, let $n=\card{V_j}\ge1$ and suppose that
$\varphi\in\Mic_{V_j}(m_p,W,\varepsilon)$; we derive a contradiction.

(i) The measure $m_p$ is a probability measure (\cref{lem:coinduced-space}(b)), so by
\cref{lem:lifted-test}(e), for every set $P$ of patterns $W\to L$,
$\#\{v:\restr{\name\varphi(v)}W\in P\}\le(m_p(\{x:\restr xW\in P\})+\tau)n$.

(ii) Let $s\in S$. Every $y\in\CoSp(Z)$ has $y(s^{-1})=sy(1)$, so $p(y(s^{-1}))=sp(y(1))$, and by
\cref{lem:lifted-test}(f) the set of patterns $a$ on $W$ with $a(s^{-1})\ne sa(1)$ has
$m_p$-measure $0$. As $\name\varphi(v)(s^{-1})=\varphi(sv)$, these patterns occur exactly at the
points counted by $e_s(\varphi)$, and (i) gives $e_s(\varphi)\le\tau n$.

(iii) Since $j\ge k$, $H\cap c_j\le H\cap c_k$ fixes every point of $L$; in case (b),
$H\cap c_k=c_k$. Since $j\ge j_1$, \cref{lem:repair}(b) applies with $N=c_j$ and gives a map
$\psi\colon V_j\to L$ with $\psi(hv)=h\psi(v)$ for all $h\in H$ and $v\in V_j$ such that the set
$B=\{v:\varphi(v)\ne\psi(v)\}$ and $b=\#B$ satisfy, by (ii),
\[
\kappa b\le2\sum_{s\in S}e_s(\varphi)\le2\card S\,\tau n.
\]

The gap in case (a). Since $g^{-1}\in\Jc\le H\vee c_j=Hc_j$, we have $g^{-1}=h't$ with $h'\in H$
and $t\in c_j$, and for $v=xc_j$ normality gives $g^{-1}v=h'x(x^{-1}tx)c_j=h'v$. Thus one element
$h'$ of $H$ acts as $g^{-1}$ on all of $V_j$, and $\psi(g^{-1}v)=h'\psi(v)$ for every $v$. Let
$E=\{v:\varphi(g^{-1}v)=h'\varphi(v)\}$. If neither $v$ nor $g^{-1}v$ lies in $B$, then
$\varphi(g^{-1}v)=\psi(g^{-1}v)=h'\psi(v)=h'\varphi(v)$; so the complement of $E$ lies in the union
of the two translated errors $B$ and $gB$, and $\#E\ge n-2b$. On the other hand
$\name\varphi(v)(g)=\varphi(g^{-1}v)$, so $E$ is the set of $v$ whose name restricted to $W$
lies in the set $P$ of patterns $a$ with $a(g)=h'a(1)$. By (i), \cref{lem:lifted-test}(f) and
\cref{lem:lifted-test}(a), which holds for every $h'\in H$, so that the dependence of $h'$ on $j$
does not matter,
\[
\#E\le\bigl(\CoSp(\mu)(\{y:p(y(g))=h'p(y(1))\})+\tau\bigr)n\le(q_0+\tau)n.
\]
Hence $n-2b\le(q_0+\tau)n$, that is $\delta n\le\tau n+2b$, and with (iii)
\[
\kappa\delta n\le\kappa\tau n+2\kappa b\le\tau(\kappa+4\card S)\,n<\kappa\delta n,
\]
which is impossible.

The gap in case (b). Let $R\subseteq L^{G/H}$ be the set of the representative patterns
$(\psi(\out(C)^{-1}v))_{C\in G/H}$, $v\in V_j$. For $x\in G$, $t\in c_k$ and $C\in G/H$ put
$u=\out(C)^{-1}x$; then $\out(C)^{-1}xtc_j=(utu^{-1})\,uc_j$ with $utu^{-1}\in c_k\le H$ by
normality, and since $\psi$ is equivariant and $c_k$ fixes every point of $L$,
$\psi(\out(C)^{-1}xtc_j)=\psi(\out(C)^{-1}xc_j)$. So the whole pattern of $xc_j$ depends only on
$xc_k$, $R$ is the image of a map defined on $G/c_k$, and $\#R\le a_k$. Let $E$ be the set of
$v\in V_j$ with $(\varphi(\out(C)^{-1}v))_C\in R$. If $v\notin\out(C)B$ for every $C$, the
patterns of $\varphi$ and $\psi$ at $v$ agree, and $v\in E$; by the union bound over the $r$
coordinates, $\#E\ge n-rb$. On the other hand $\name\varphi(v)(\out(C))=\varphi(\out(C)^{-1}v)$,
so $E$ is the set of $v$ whose name restricted to $W$ lies in the set of patterns $a$ on $W$
with $(a(\out(C)))_C\in R$. The set $\{y:(p(y(\out(C))))_C\in R\}$ is the disjoint union over
$\omega\in R$ of the sets of \cref{lem:lifted-test}(b) for the maps $\omega\colon G/H\to L$, each of measure $d^{-r}$ since every
$\nu_a=1/d$; so its measure is $\#R\,d^{-r}\le a_k/d^r=1-\theta$, and by
(i) and \cref{lem:lifted-test}(f), $\#E\le(1-\theta+\tau)n$. Hence $\theta n\le\tau n+rb$, and
with (iii)
\[
\kappa\theta n\le\kappa\tau n+r\kappa b\le\tau(\kappa+2r\card S)\,n<\kappa\theta n,
\]
which is impossible.

In both cases $\Mic_{V_j}(m_p,W,\varepsilon)=\emptyset$ for every $j\ge\max(j_1,k)$, and
\cref{lem:lifted-test}(d) gives $\hK(\CoSp(\mu);\alongG)=-\infty$.
\end{proof}

\subsection{Two tests for expansion}

\begin{remark}\label{rem:expansion-tests}
Let $c$ be a residual chain of $G$; then every $D_j$ is a finite group, as $N_j$ is normal in $H$, and
$sx=(sN_j)x$ for $s\in H$ and $x\in D_j$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that there are a finite set $S\subseteq H$ with $s^{-1}\in S$ for every $s\in S$ and
a real $\eta>0$ such that for all large $j$ and every $f\colon D_j\to\mathbb C$
\[
\eta\sum_{x\in D_j}\Bigl\lvert f(x)-\frac{\sum_{y\in D_j}f(y)}{\card{D_j}}\Bigr\rvert^2
\le\sum_{s\in S}\sum_{x\in D_j}\abs{f(s^{-1}x)-f(x)}^2.
\]
Then $c$ satisfies \textup{(E)} for $H$, with the same $S$ and $\kappa=\eta$.
\item Suppose that there are a finite set $S\subseteq H$ with $s^{-1}\in S$ for every $s\in S$
that generates $H$, and a real $h_0>0$, such that for all large $j$ and every nonempty
$A\subseteq D_j$ with $2\#A\le\card{D_j}$
\[
h_0\#A\le\#\bigl\{(x,s)\in D_j\times S : x\in A,\ \out(x)sN_j\notin A\bigr\}.
\]
Then $c$ satisfies \textup{(E)} for $H$, with the same $S$ and $\kappa=2h_0$.
\item If $G$ is countable, $H$ is infinite and the hypothesis of (a) holds, then $\Pcond$ holds if
and only if $\Ccond$ holds.
\item If $G$ is countable, $H$ is infinite, $[G:H]=\infty$ and the hypothesis of (b) holds, then
$\Pcond$ holds if and only if $\Jc=H$.
\end{enumerate}
\end{remark}

\begin{proof}
Let $j$ be a level at which the hypothesis holds, $d=\card{D_j}$ and $A\subseteq D_j$. (a) For
$f=\ind A$, $\sum_x\abs{f(x)-\#A/d}^2=\#A\,\#(D_j\setminus A)/d$, and $\abs{f(s^{-1}x)-f(x)}^2$ is the
indicator of $sA\mathbin{\triangle}A$; multiply by $d$. (b) For $s\in S$ and $B\subseteq D_j$,
$\#(sB\mathbin{\triangle}B)=2\#(B\setminus sB)$, and, as $\out(x)sN_j=x(sN_j)$, the map $x\mapsto x^{-1}$
sends the pairs counted in the hypothesis for $B^{-1}$ to the pairs $(y,s)$ with $y\in B\setminus sB$.
So $\sum_{s\in S}\#(sB\mathbin{\triangle}B)\ge2h_0\#B$ for nonempty $B$ with $2\#B\le d$. Apply this to
the smaller of $A$ and $D_j\setminus A$, which have the same sets $sB\mathbin{\triangle}B$, and use
$\#A\,\#(D_j\setminus A)\le d\min(\#A,\#(D_j\setminus A))$; for $A=\emptyset$ or $A=D_j$ the left side of
\textup{(E)} is $0$. (c), (d) By (a) and (b), $c$ satisfies \textup{(E)} for $H$ and \cref{thm:criterion}
applies; in (d), $H\ne G$ as $[G:G]=1$, so $\Ccond$ holds if and only if $\Jc=H$.
\end{proof}

%% file: sections/criterion.tex
This subsection proves \cref{thm:criterion}. \Cref{lem:level} chooses a level $k$ at which the
finite quotient $D_k$ is a finite factor to which \cref{thm:obstructions} applies, and
\cref{prop:finite-actions} shows that the uniform probability on $D_k$ has entropy $0$ along
$\alongGH$. In this subsection $G$ is a group, $H\le G$ a subgroup and $c$ a residual chain of $G$,
and $N_j$, $D_j$, $V_j$ and $\Jc$ are as in \cref{sec:intro}.

\subsubsection{The choice of the level}\label{sec:criterion-level}

Let $\Gamma$ be a group and $(A_j)_{j\in\N}$ a sequence of subgroups of finite index with
$A_{j'}\le A_j$ for $j\le j'$ and $[\Gamma:A_j]\le B$ for some $B\in\N$ and all $j$. Choosing $j_*$ with $[\Gamma:A_{j_*}]$
maximal, $[A_{j_*}:A_j]\,[\Gamma:A_{j_*}]=[\Gamma:A_j]\le[\Gamma:A_{j_*}]$ gives $A_j=A_{j_*}$ for
$j\ge j_*$; we call this the stabilisation.

For every finite $W_0\subseteq H$, for all large $j$ and every $v\in V_j$ the map $w\mapsto wv$ is
injective on $W_0$: every $x\ne1$ in the finite set $E=\{w^{-1}w':w,w'\in W_0\}$ lies outside $c_j$
for all $j\ge j_x$, as $\bigcap_jc_j=\{1\}$, and for $j\ge\max(\{0\}\cup\{j_x:x\in E\})$ an equality
$wv=w'v$ puts $w^{-1}w'$ into the stabiliser $H\cap c_j$ of $v$ in $H$, $c_j$ being normal, so $w=w'$.
If $H$ is infinite, then for every $M\in\N$ one has $M<\card{D_j}$ and $M\le\card{V_j}$ for all large
$j$: the indices $\card{D_j}$ of the decreasing subgroups $N_j$ of $H$ increase with $j$, so otherwise
they would be bounded by $M$, the stabilisation would give $N_j=N_K$ for $j\ge K$, and
$N_K\subseteq\bigcap_jc_j=\{1\}$ would have finite index in the infinite group $H$; moreover
$\card{V_j}=\card{\Orb{c_j}}\,\card{D_j}$ (\cref{lem:orbit-decomposition}(b)).

\begin{lemma}\label{lem:level}
\begin{enumerate}[label=(\alph*)]
\item If $\Jc=H$ and $[G:H]<\infty$, then $c_{j_0}\le H$ for some $j_0\in\N$.
\item Suppose that $H$ is infinite, that $c$ satisfies \textup{(E)} for $H$ and that $\Ccond$
fails. Then for all large $k$: $\card{D_k}\ge2$; $\hK(\CoSp(\mu);\alongG)=-\infty$ for every
\begin{enumerate}[label=(\roman*)]
\item measurable space $Z$ with a measurable action of $H$,
\item invariant probability measure $\mu$ on $Z$, and
\item map $p\colon Z\to D_k$ with $p^{-1}(\{x\})$ measurable and $\mu(p^{-1}(\{x\}))=1/\card{D_k}$
for every $x\in D_k$, and $p(hz)=hp(z)$ for all $h\in H$ and $z\in Z$;
\end{enumerate}
and, for the action of $H$ on $D_k$ by left multiplication and a $\sigma$-algebra on $D_k$ in which
every singleton is measurable,
\[
\hK(\unif{D_k};\alongGH)=0,\qquad\hK\bigl(\CoSp(\unif{D_k});\alongG\bigr)=-\infty.
\]
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \cref{lem:level}(a)]
Let $r=[G:H]$. The subgroups $H\vee c_j$ decrease with $j$ and have index at most $r$, as
$[H\vee c_j:H]\,[G:H\vee c_j]=r$. By the stabilisation there is $j_0$ with $H\vee c_j=H\vee c_{j_0}$
for $j\ge j_0$, and then $c_{j_0}\le H\vee c_{j_0}\le\bigcap_j(H\vee c_j)=\Jc=H$.
\end{proof}

Part~(b) is proved after \cref{prop:finite-actions}.

\subsubsection{Finite actions}\label{sec:criterion-models}

For a normal subgroup $N$ of $G$, an $H$-set $L$ and $a\in L$ let $\varphi_a\colon G/N\to L$ be
the map with $\varphi_a(\pt(O,x))=\out(x)\,a$ for $O\in\Orb N$ and $x\in H/(H\cap N)$, where $\out(x)\in H$
is the representative of $x$ fixed in \cref{sec:conventions} and $\pt$ is the bijection of
\cref{lem:orbit-decomposition}(a). For a finite set $L$ with a $\sigma$-algebra in which every singleton
is measurable, the \emph{point partition} $\varpi_L$ of $L$ has the labels $L$ and $\varpi_L(\ell)=\ell$;
if a group acts on $L$, the image $\nu_{\varpi_L}$ of a probability measure $\nu$ on $L$ under the name
map $\pname{\varpi_L}$ is defined (\cref{sec:kerr-names}).

\needspace{8\baselineskip}
\begin{proposition}\label{prop:finite-actions}
Let $N$ be a normal subgroup of $G$ and $L$ a set with an action of $H$.
\begin{enumerate}[label=(\alph*)]
\item If every element of $H\cap N$ fixes every point of $L$, then $\varphi_a(hv)=h\varphi_a(v)$
for all $a\in L$, $h\in H$ and $v\in G/N$.
\item If moreover $N$ has finite index, $L$ is finite and the action of $H$ on $L$ is transitive,
then $\#\{v\in G/N : \varphi_a(v)\in Q\}=\card{G/N}\,\#Q/\card L$ for all $a\in L$ and
$Q\subseteq L$.
\item Let $L$ be finite with a $\sigma$-algebra in which every singleton is measurable, let the
action of $H$ on $L$ be transitive and let $\nu$ be a probability measure on $L$ whose image under
$\ell\mapsto h\ell$ is $\nu$ for every $h\in H$. Then $\nu(\{\ell\})=1/\card L$ for every
$\ell\in L$. If moreover $N$ has finite index and every element of $H\cap N$ fixes every point of
$L$, then $\PHom_{G/N}(\nu,\alpha,F,\delta)$ is nonempty for every finite partition $\alpha$ of
$L$, every finite $F\subseteq H$ and every real $\delta>0$.
\item Let $L$ and $\nu$ be as in the first sentence of (c) and let $k\in\N$ be such that every
element of $N_k$ fixes every point of $L$. Then $\hK(\nu;\alongGH)\ge0$.
\item Let $\Omega$ be a finite set with a $\sigma$-algebra in which every singleton is measurable,
and let $\unif\Omega(A)=\#A/\card\Omega$ for $A\subseteq\Omega$, the zero measure being used when
$\Omega=\emptyset$. The uniform measure $\unif\Omega$ is preserved by every bijection of $\Omega$. For
$x\in\Omega$ its singleton mass is $1/\card\Omega$. If a group acts transitively on $\Omega$, then
$\unif\Omega$ is ergodic.
\item Let $\Gamma$ be an infinite group and $\mathcal U=(U_j)_{j\in\N}$ a sequence of finite
nonempty $\Gamma$-sets such that for every finite $W_0\subseteq\Gamma$, for all large $j$ and
every $v\in U_j$ the map $w\mapsto wv$ is injective on $W_0$. Let $L$ be a finite $\Gamma$-set
with a $\sigma$-algebra in which every singleton is measurable and $\nu$ a probability measure on
$L$. Then $h(\nu_{\varpi_L};\mathrm{id};\mathcal U)\le0$ and $\hK(\nu;\mathcal U)\le0$.
\item Let $H$ be infinite and let $L$ and $\nu$ be as in (f) with $\Gamma=H$. Then
$\hK(\nu;\alongGH)\le0$. If moreover the image of $\nu$ under $\ell\mapsto h\ell$ is $\nu$ for every
$h\in H$, the action of $H$ on $L$ is transitive and every element of some $N_k$ fixes every point
of $L$, then $\hK(\nu;\alongGH)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $v=\pt(O,x)$, $hv=\pt(O,hx)$, and $\out(hx)=h\out(x)n$ with $n\in H\cap N$, so
$\varphi_a(hv)=h\out(x)na=h\varphi_a(v)$.

(b) Let $D=H/(H\cap N)$ and $f(x)=\out(x)a$. As in (a), $f(hx)=hf(x)$, so by transitivity all fibres of
$f$ have the same number $m=\card D/\card L$ of elements, and counting orbit by orbit through $\pt$,
$\#\{v:\varphi_a(v)\in Q\}=\card{\Orb N}\,\#Q\,m=\card{G/N}\,\#Q/\card L$
(\cref{lem:orbit-decomposition}(b)).

(c) Invariance gives $\nu(\{h\ell\})=\nu(\{\ell\})$, and by transitivity all singletons have the same
mass. For the second assertion fix $a\in L$, let $W=\{1\}\cup F$ and
$\theta(v)=\pcode\alpha W(\varphi_a(v))$. By (a), $\theta(w)(s)=\alpha(s^{-1}\varphi_a(w))=\theta(s^{-1}w)(1)$,
so the sets in (H1) of \cref{def:kerr}(b) are empty; by (b) and the first assertion, the proportion of
$v$ with $\theta(v)=\omega$ equals the $\nu$-measure of $\{\ell:\pcode\alpha W(\ell)=\omega\}$, so the sum
in (H2) is $0$.

(d) Let $\xi$ be the partition of $L$ with one label. For $j\ge k$, $N_j\le N_k$ fixes $L$, and by (c)
with $N=c_j$ the set counted in \cref{def:kerr}(c) is nonempty for all $(\alpha,f)$, $F$ and $\delta$; so
all normalised counts for $j\ge k$, their upper limits and the infima are at least $0$.

(e) For a bijection $f$, $\unif\Omega(f^{-1}(A))=\#A/\card\Omega$. If a
measurable $E$ has $\unif\Omega(g^{-1}E\mathbin{\triangle}E)=0$ for every $g$, then $g^{-1}E=E$ as
points have positive mass, so $E$ is $\emptyset$ or $\Omega$ by transitivity.

(f) The set $L$ is nonempty. Fix a real $\eta>0$, choose $\kappa$ with $0<\kappa\le1/2$ and
$\Hb(\kappa)+\kappa\log\card L\le\eta/2$, an integer $r\ge1$ with $(\log\card L)/r\le\eta/2$ and a
finite $W_0\subseteq\Gamma$ with $1\in W_0$ and $\card{W_0}=r$, and let
$E=\{w^{-1}w':w,w'\in W_0\}$, $W=\{1\}\cup\{e^{-1}:e\in E\}$, $K=\card L^{\card W}$,
$\varepsilon=\kappa/(\card E(K+1))$ and $M_j=\Mic_{U_j}(\nu_{\varpi_L},W,\varepsilon)$. For large $j$
the map $w\mapsto wv$ is injective on $W_0$ for every $v$; choose $C\subseteq U_j$ maximal such that
the sets $W_0x$, $x\in C$, are pairwise disjoint. Then $\card C\,r\le\card{U_j}$, and by maximality
every $v$ is $g(v)x_v$ with $g(v)\in E$ and $x_v\in C$. For $\varphi\in M_j$ and $e\in E$ the set
$\Delta_e=\{u:\varphi(eu)\ne e\varphi(u)\}$ is the set of $u$ whose name restricted to $W$ lies in a set
of patterns of $\nu_{\varpi_L}$-measure $0$, since $\pname{\varpi_L}(\ell)(e^{-1})=e\ell$; so
$\#\Delta_e\le K\varepsilon\card{U_j}\le\kappa\card{U_j}/\card E$ by the observation at the end of
\cref{sec:kerr-names}. If $\varphi(v)\ne g(v)\varphi(x_v)$, then $v\in g(v)\Delta_{g(v)}$; hence
$\varphi$ differs on at most $\kappa\card{U_j}$ points from $v\mapsto g(v)\varphi(x_v)$, one of at most
$\card L^{\card C}$ maps. By \cref{lem:hamming}(a),
$\Log\#M_j/\card{U_j}\le\eta/2+\card C\log\card L/\card{U_j}\le\eta$, which bounds the term
$(W,\varepsilon)$ of $h(\nu_{\varpi_L};\mathrm{id};\mathcal U)$. For a finite partition $\xi$ of $L$,
$\xi=\xi\circ\varpi_L$, and by \cref{prop:kerr-bowen}(c)
$h(\nu;\xi,\varpi_L,\xi;\mathcal U)=h(\nu_{\varpi_L};\xi;\mathcal U)\le h(\nu_{\varpi_L};\mathrm{id};\mathcal U)\le0$;
the middle inequality holds because for every finite set $M$ of maps one has
$\#\{\xi\circ\varphi:\varphi\in M\}\le\#M$, and all microstate sets under consideration are finite.

(g) The sets $V_j$ are finite and nonempty and satisfy the injectivity hypothesis of (f)
(\cref{sec:criterion-level}); so (f) gives $\hK(\nu;\alongGH)\le0$, and (d) the reverse inequality
under the further hypotheses.
\end{proof}

\begin{proof}[Proof of \cref{lem:level}(b)]
Since $\Ccond$ fails, $H\ne G$, and by \cref{sec:criterion-level} $\card{D_k}\ge2$ for all large $k$.
For such $k$ the normal subgroup $N_k$ of $H$ fixes every point of $D_k$, and the fibres of $p$ have
mass $1/\card{D_k}\ne1$. If $\Jc\ne H$, \cref{thm:obstructions}(a) with $L=D_k$ gives
$\hK(\CoSp(\mu);\alongG)=-\infty$. If $\Jc=H$, then $r=[G:H]$ is finite, as $\Ccond$ fails, and
$r\ge2$. By (a) there is $j_0$ with $c_{j_0}\le H$, and by \cref{sec:criterion-level} there is $k_2$
with $\card{D_k}>r$ for $k\ge k_2$. For $k\ge\max(j_0,k_2)$ and $d=\card{D_k}$ one has $c_k\le H$,
so $N_k=c_k$ fixes every point of $D_k$ and $[G:c_k]=rd$; the condition $[G:c_k]<\card{D_k}^{[G:H]}$
of \cref{thm:obstructions}(b) is the threshold $d^{r-1}>r$, which holds as $d^{r-1}\ge d>r$. So
\cref{thm:obstructions}(b) with $L=D_k$ gives $\hK(\CoSp(\mu);\alongG)=-\infty$.

For the last assertion, left multiplication is transitive on $D_k$, and $\unif{D_k}$ is invariant with
singleton masses $1/\card{D_k}$ (\cref{prop:finite-actions}(e)); so $Z=D_k$, on which every map is
measurable as $D_k$ is finite with measurable singletons, with $\mu=\unif{D_k}$ and the identity as
$p$ satisfies the hypotheses above, and $\hK(\CoSp(\unif{D_k});\alongG)=-\infty$, while
\cref{prop:finite-actions}(g) gives $\hK(\unif{D_k};\alongGH)=0$.
\end{proof}

\subsubsection{The criterion}\label{sec:criterion-proof}

\begin{proposition}\label{prop:criterion-forward}
Let $G$ be a countable group, $H\le G$ a subgroup and $c$ a residual chain of $G$. If $\Ccond$
holds, then $\Pcond$ holds.
\end{proposition}

\begin{proof}
Let $Z$, the action of $H$ and $\mu$ be as in $\Pcond$. If $[G:H]=\infty$ and $\Jc=H$,
\cref{prop:kerr-le,prop:kerr-ge} give the equality. Let $H=G$. The map $i\colon Z\to\CoSp(Z)$,
$i(z)(g)=g^{-1}z$, is measurable, its coordinates being so, $i(z)(1)=z$, and $i(y(1))=y$ since
$y(g)=y(1\cdot g)=g^{-1}y(1)$; as $g^{-1}i(z)=i(g^{-1}z)$, the map $y\mapsto y(1)$ is a measurable
conjugacy with inverse $i$. By \cref{lem:coinduced-space}(b)
the image of $\CoSp(\mu)$ under $y\mapsto y(1)$ is the image of $\mu$ under $z\mapsto\off(1)^{-1}z$,
which is $\mu$; hence $\CoSp(\mu)$ is the image of $\mu$ under $i$. For a finite partition $\beta$ of
$\CoSp(Z)$, $\beta\circ i$ is a finite partition of $Z$ with $\pname\beta\circ i=\pname{\beta\circ i}$,
names being taken under $G$ and under $H=G$; so $\CoSp(\mu)_\beta=\mu_{\beta\circ i}$, and by
\cref{prop:kerr-bowen}(c), $h(\CoSp(\mu);\xi,\beta,f;\alongG)=h(\mu;\xi',\beta\circ i,f;\alongGH)$ for
all finite partitions $\xi$ of $\CoSp(Z)$, $\xi'$ of $Z$ with $I_{\xi'}=I_\xi$ and maps $f$. Given $\xi$,
every pair $(\alpha,f)$ with $\xi\circ i=f\circ\alpha$ gives the pair $(\lift\alpha,f)$ for $\xi$, as
$\lift\alpha\circ i=\alpha$, with the same term; so the infimum of \cref{def:kerr}(d) for $\xi$ is at
most that for $\xi\circ i$. Given $\xi'$, every pair $(\beta,f)$ with $\lift{\xi'}=f\circ\beta$ gives
the pair $(\beta\circ i,f)$ for $\xi'$ with the same term. This gives the two inequalities.
\end{proof}

\begin{proof}[Proof of \cref{thm:criterion}]
\Cref{prop:criterion-forward} gives that $\Ccond$ implies $\Pcond$. Suppose that $\Pcond$ holds
and $\Ccond$ fails. Take $k$ as in \cref{lem:level}(b) and give $D_k$ the $\sigma$-algebra of all
subsets. The action of $H$ on $D_k$ is measurable and preserves $\unif{D_k}$
(\cref{prop:finite-actions}(e)), so $\Pcond$ gives
$\hK(\CoSp(\unif{D_k});\alongG)=\hK(\unif{D_k};\alongGH)$, while \cref{lem:level}(b) gives the
values $-\infty$ and $0$.
\end{proof}

%% file: sections/witnesses.tex
This subsection proves \cref{thm:witnesses} and
\cref{cor:test-families,cor:one-copy,cor:symbolic-witness}. A finite
partition whose codes generate the $\sigma$-algebra computes the partition entropy
(\cref{lem:generator}); for a product with a Bernoulli shift the partition that reads the point of
$L$ and the label at $1$ is such a partition, and its entropy is $\log\card B$
(\cref{prop:product-entropy}).

Throughout, for a group $\Gamma$, a finite nonempty $\Gamma$-set $L$ and a finite nonempty set $B$,
both with the $\sigma$-algebra of all subsets, $\Gamma$ acts on $L\times B^\Gamma$ by
$\gamma(\ell,b)=(\gamma\ell,s_\gamma b)$, with the shift $s_\gamma$ of \cref{def:shift}, and
$\mu_B=\unif L\otimes\unif B^{\otimes\Gamma}$ on the product $\sigma$-algebra; for $\Gamma=H$ these
are the action and the measure of \cref{thm:witnesses}. Essential freeness and ergodicity of an
action of $\Gamma$ are defined as in \cref{sec:intro}, with $\Gamma$ in place of $H$. The finite partition
$\alpha_B(\ell,b)=(\ell,b(1))$ has the labels $L\times B$.

\begin{lemma}\label{lem:generator}
Let a group $\Gamma$ act measurably on a measurable space $X$, let $\mu$ be a probability measure on
$X$ preserved by the action, and let $\alpha$ be a finite partition of $X$ such that the
$\sigma$-algebra of $X$ is generated by the sets $\{x\in X:\pcode\alpha K(x)\in P\}$ with
$K\subseteq\Gamma$ finite and $P\subseteq I_\alpha^K$. Then
$\hK(\mu;\mathcal U)=h(\mu_\alpha;\mathrm{id};\mathcal U)$ for every sequence
$\mathcal U=(U_j)_{j\in\N}$ of finite nonempty $\Gamma$-sets, where $\mathrm{id}$ is the identity of
$I_\alpha$.
\end{lemma}

\begin{proof}
Approximation. For every finite partition $\gamma$ of $X$ and every real $\varrho>0$ there are a
finite $K_0\subseteq\Gamma$ and a map $\sigma\colon I_\alpha^{K_0}\to I_\gamma$ with
$\mu(\{x:\gamma(x)\ne\sigma(\pcode\alpha{K_0}(x))\})\le\varrho$. Indeed, the sets of the statement
form a ring of sets, two of them being read through the code on the union of their windows, which
generates the $\sigma$-algebra; so each cell of $\gamma$ is within measure
$\varrho/(\card{I_\gamma}+1)$ of one of them, and $\sigma$ reads these sets on the union $K_0$ of their
windows. This approximation is
available for every finite partition, including refinements of the generator, and the coding
window may depend on the target partition, the tolerance and the target test window.

The inequality $\hK(\mu;\mathcal U)\le h(\mu_\alpha;\mathrm{id};\mathcal U)$. Fix a finite
partition $\gamma$ of $X$ and a real $\eta>0$, choose $\kappa$ with $0<\kappa\le1/2$ and
$\Hb(\kappa)+\kappa\log\card{I_\gamma}\le\eta$, which exists since $\Hb(\kappa)+\kappa\log\card{I_\gamma}\to0$
as $\kappa\to0$, and take $K_0$ and $\sigma$ as above for $\varrho=\kappa/2$. The join
$\beta=\gamma\vee\alpha$ (\cref{lem:coinduced-space}(c)) satisfies $\gamma=\mathrm{pr}_1\circ\beta$ and $\alpha=\mathrm{pr}_2\circ\beta$,
so the term of $\hK(\mu;\mathcal U)$ at $\gamma$ is at most
$h(\mu;\gamma,\beta,\mathrm{pr}_1;\mathcal U)=h(\mu_\beta;\mathrm{pr}_1;\mathcal U)$
(\cref{prop:kerr-bowen}(c)). \Cref{lem:coding}(a), with $\alpha$ in place of both $\xi$ and
$\alpha$, the identity as $f_\xi$, $\gamma\vee\alpha$ as $\beta$, $g=\mathrm{pr}_2$ and
$f_\gamma=\mathrm{pr}_1$, bounds this by $\eta+h(\mu_\alpha;\mathrm{id};\mathcal U)$. As $\eta$ is
arbitrary, the supremum over $\gamma$ gives the inequality.

The inequality $h(\mu_\alpha;\mathrm{id};\mathcal U)\le\hK(\mu;\mathcal U)$. The right side is at
least its term at $\alpha$, the infimum of $h(\mu_\beta;f_\beta;\mathcal U)$ over the finite
partitions $\beta$ and maps $f_\beta$ with $\alpha=f_\beta\circ\beta$ (\cref{prop:kerr-bowen}(c)).
Fix such $\beta$ and $f_\beta$, a real $\eta>0$, a finite $W'\subseteq\Gamma$ and a real
$\varepsilon'>0$; choose $\kappa$ as before with $\log\card{I_\alpha}$ in place of
$\log\card{I_\gamma}$, put $\varrho=\min\bigl(\kappa/2,\varepsilon'/(2(\card{W'}+1))\bigr)$, and
take by the approximation a finite $E\subseteq\Gamma$ and $\tau\colon I_\alpha^E\to I_\beta$ with
$\mu(\{x:\beta(x)\ne\tau(\pcode\alpha E(x))\})\le\varrho$. \Cref{lem:coding}(b), with $\alpha$,
$\beta$, $\alpha$ in place of its $\xi$, $\alpha$, $\beta$ and with $f_\beta$ and the identity in
place of its $f_\alpha$ and $f_\beta$, gives
\[
h(\mu_\alpha;\mathrm{id};\mathcal U)\le\eta+\limsup_{j}\frac{\Log\#\{f_\beta\circ\varphi:
\varphi\in\Mic_{U_j}(\mu_\beta,W',\varepsilon')\}}{\card{U_j}}.
\]
The infimum over $W'$ and $\varepsilon'$ of the right side is $\eta+h(\mu_\beta;f_\beta;\mathcal U)$,
since a real number added to an entropy moves inside its infima (\cref{sec:conventions}), and $\eta$
is arbitrary.
\end{proof}

\begin{lemma}\label{lem:product-action}
Let $\Gamma$ be a group, $L$ a finite nonempty $\Gamma$-set and $B$ a finite nonempty set, with
the action of $\Gamma$ on $L\times B^\Gamma$ and the measure $\mu_B$ defined above.
\begin{enumerate}[label=(\alph*)]
\item For every $\gamma\in\Gamma$ the map $z\mapsto\gamma z$ is measurable, and the image of $\mu_B$
under it is $\mu_B$.
\item If $\Gamma$ is infinite and $\card B\ge2$, the action is essentially free for $\mu_B$.
\item If the action of $\Gamma$ on $L$ is transitive and some infinite subgroup $\Gamma'\le\Gamma$
fixes every point of $L$, the action is ergodic for $\mu_B$.
\end{enumerate}
\end{lemma}

\begin{proposition}\label{prop:product-entropy}
Let $H\le G$ be an infinite subgroup, $c$ a residual chain of $G$, $L$ a finite nonempty set with a
transitive action of $H$ such that $N_k$ fixes every point of $L$ for some $k\in\N$, and $B$ a finite
nonempty set, both with the $\sigma$-algebra of all subsets. Then $\hK(\mu_B;\alongGH)=\log\card B$.
\end{proposition}

\begin{proof}
Write $m=(\mu_B)_{\alpha_B}$ and $n_j=\card{G/c_j}$. The name of $\alpha_B$ at $(\ell,b)$ is
$s\mapsto(s^{-1}\ell,b(s))$, so $\ell$ and every coordinate $b(s)$ are read from codes of $\alpha_B$,
and the sets $\{z:\pcode{\alpha_B}K(z)\in P\}$ generate the product $\sigma$-algebra;
\cref{lem:generator}, with \cref{lem:product-action}(a), gives $\hK(\mu_B;\alongGH)=h(m;\mathrm{id};\alongGH)$.
By \cref{sec:criterion-level}, for every finite $W_0\subseteq H$, for all large $j$, $w\mapsto wv$
and $w\mapsto w^{-1}v$ are injective on $W_0$ for every $v\in G/c_j$, and $n_j\to\infty$.

Upper bound. Let $\varpi_L$ be the point partition of $L$. Fix a finite $W\subseteq H$, a real
$\varepsilon>0$ and $P=\card{(L\times B)^W}$. If $\varphi\in\Mic_{G/c_j}(m,W,\varepsilon/(P+1))$, then
$\mathrm{pr}_1\circ\varphi\in\Mic_{G/c_j}((\unif L)_{\varpi_L},W,\varepsilon)$ by the observation
at the end of \cref{sec:kerr-names}, a cylinder of $(\unif L)_{\varpi_L}$ on $W$ being read from at
most $P$ patterns of $m$ on $W$, as the name of $\varpi_L$ at $\ell$ is the first component of the
name of $\alpha_B$ at $(\ell,b)$. As $\varphi\mapsto(\mathrm{pr}_1\circ\varphi,\mathrm{pr}_2\circ\varphi)$
is injective, $\#\Mic_{G/c_j}(m,W,\varepsilon/(P+1))\le\card B^{n_j}\,\#\Mic_{G/c_j}((\unif L)_{\varpi_L},W,\varepsilon)$,
so $h(m;\mathrm{id};\alongGH)\le\log\card B+h((\unif L)_{\varpi_L};\mathrm{id};\alongGH)\le\log\card B$
by the first assertion of \cref{prop:finite-actions}(f).

Lower bound. Fix a finite $W\subseteq H$ and reals $\varepsilon,\eta>0$, and let
$p_0=\card B^{-\card W}$. Take $j\ge k$ so large that $w\mapsto w^{-1}v$ is injective on $W$ for
every $v$, $n=n_j\ge2\card{WW^{-1}}(1-p_0)/\varepsilon^2$ and $(\log2)/n\le\eta$, where
$WW^{-1}=\{ww'^{-1}:w,w'\in W\}$. As $N_j\le N_k$ fixes every
point of $L$, \cref{prop:finite-actions}(a), (b) give $\varphi\colon G/c_j\to L$ with
$\varphi(hv)=h\varphi(v)$ and $\#\varphi^{-1}(Q)=n\,\unif L(Q)$ for $Q\subseteq L$. For a pattern
$a=(a_1,a_2)\colon W\to L\times B$ let $Q_a=\{\ell:w^{-1}\ell=a_1(w)\text{ for }w\in W\}$ and
$U_a=\varphi^{-1}(Q_a)$; then $m(\cyl aW)=\unif L(Q_a)\,p_0$ and $\#U_a=n\,\unif L(Q_a)$. For
$\chi\colon G/c_j\to B$ let $\psi_\chi=(\varphi,\chi)$ and let $X_v(\chi)$ be $1$ if
$\chi(w^{-1}v)=a_2(w)$ for every $w\in W$ and $0$ otherwise; then
\[
\freq_{\psi_\chi}(W,a)-m(\cyl aW)=\frac1n\sum_{v\in U_a}\bigl(X_v(\chi)-p_0\bigr).
\]
For uniform random $\chi$, $X_v$ has mean $p_0$, and $X_v$, $X_{v'}$ are independent unless
$v'\in WW^{-1}v$, a set of at most $\card{WW^{-1}}$ points, since otherwise the points $w^{-1}v$,
$w'^{-1}v'$ with $w,w'\in W$ are pairwise distinct; in every case the covariance of $X_v$ and
$X_{v'}$ is at most $p_0-p_0^2$, as $X_vX_{v'}\le X_v$. Hence
$\sum_\chi\bigl(\sum_{v\in U}(X_v(\chi)-p_0)\bigr)^2\le\#U\card{WW^{-1}}p_0(1-p_0)\card B^{n}$ for
$U\subseteq G/c_j$, and at most $\#U_a\card{WW^{-1}}p_0(1-p_0)\card B^n/(n\varepsilon)^2$ maps $\chi$ have
$\abs{\freq_{\psi_\chi}(W,a)-m(\cyl aW)}\ge\varepsilon$. As $\sum_a\#U_a=n\card B^{\card W}$ and
$p_0\card B^{\card W}=1$, summing over the patterns $a$ shows that at most
$\card{WW^{-1}}(1-p_0)\card B^n/(n\varepsilon^2)\le\card B^n/2$ maps $\chi$ have
$\psi_\chi\notin\Mic_{G/c_j}(m,W,\varepsilon)$. Since
$\chi\mapsto\psi_\chi$ is injective, $\card B^n\le2\#\Mic_{G/c_j}(m,W,\varepsilon)$, and
$\Log\#\Mic_{G/c_j}(m,W,\varepsilon)/n\ge\log\card B-(\log2)/n\ge\log\card B-\eta$. So every term of
$h(m;\mathrm{id};\alongGH)$ is at least $\log\card B-\eta$ for every $\eta>0$.
\end{proof}

For a partition of finite Shannon entropy of an arbitrary action and the canonical partition of a
Bernoulli shift over a base of finite Shannon entropy, Bowen proves that the entropy of their product
partition is the sum of the two and states that, for actions with a generating partition of finite
Shannon entropy, the product with a Bernoulli shift adds the Shannon entropy of the base
\cite[Theorem~8.1, p.~27]{Bowen2010JAMS}.

\begin{proof}[Proof of \cref{thm:witnesses}]
Fix $k$ as in \cref{lem:level}(b) and let $L=D_k$, with left multiplication by $H$ and the
$\sigma$-algebra of all subsets. Then $\card L\ge2$, the action is transitive, the normal subgroup $N_k$ of
$H$ fixes every point of $L$, and \cref{lem:level}(b) gives
$\hK(\unif L;\alongGH)=0$ and $\hK(\CoSp(\unif L);\alongG)=-\infty$. Let $B$ be a finite set with
$\card B\ge2$. The group $N_k$ is infinite, since it has finite index $\card{D_k}$ in the infinite
group $H$ (\cref{lem:orbit-decomposition}(b)). \Cref{lem:product-action}(b), (c), with $\Gamma=H$ and
$\Gamma'=N_k$, show that the action on $L\times B^H$ is essentially free and ergodic for $\mu_B$, and
\cref{prop:product-entropy} gives $\hK(\mu_B;\alongGH)=\log\card B$. The first projection
$p\colon L\times B^H\to D_k$ satisfies $p(hz)=hp(z)$ and has the measurable fibres
$\{x\}\times B^H$ of mass $1/\card{D_k}$, and the action is measurable and preserves $\mu_B$
(\cref{lem:product-action}(a)); by \cref{lem:level}(b), $\hK(\CoSp(\mu_B);\alongG)=-\infty$.
\end{proof}

The equality can therefore be tested on each of the following families of actions.

\begin{corollary}\label{cor:test-families}
Let $G$, $H$ and $c$ be as in \cref{thm:criterion}. Each of the following is equivalent to $\Ccond$:
\begin{enumerate}[label=(\alph*)]
\item the equality $\hK(\CoSp(\mu);\alongG)=\hK(\mu;\alongGH)$ for every standard Borel space $Z$
with an action of $H$ by measurable maps and every invariant probability measure $\mu$ on $Z$;
\item the equality $\hK(\CoSp(\unif L);\alongG)=\hK(\unif L;\alongGH)$ for every finite nonempty set
$L$ with the $\sigma$-algebra of all subsets and every transitive action of $H$ on $L$ such that some
$N_k$ fixes every point of $L$;
\item the equality $\hK(\CoSp(\unif{D_k});\alongG)=\hK(\unif{D_k};\alongGH)$ for every $k\in\N$, with
$H$ acting on $D_k$ by left multiplication and the $\sigma$-algebra of all subsets;
\item for a given integer $b\ge2$: the equality $\hK(\CoSp(\mu);\alongG)=\hK(\mu;\alongGH)$ for every
measurable space $Z$ with an essentially free and ergodic action of $H$ by measurable maps preserving
a probability measure $\mu$ with $\hK(\mu;\alongGH)=\log b$.
\end{enumerate}
\end{corollary}

\begin{proof}
If $\Ccond$ holds, \cref{prop:criterion-forward} gives the equality for every measure-preserving
action, in particular for those of (a) to (d), a map of a finite set with all subsets measurable
being measurable and the uniform probability being preserved by every bijection. If $\Ccond$ fails,
let $k$ be as in \cref{lem:level}(b); then
$\hK(\unif{D_k};\alongGH)=0\ne-\infty=\hK(\CoSp(\unif{D_k});\alongG)$. This violates (c), (b),
since $D_k$ is transitive and its points are fixed by the normal subgroup $N_k$ of $H$, and (a),
since a finite set with all subsets measurable is a standard Borel space. For (d), \cref{thm:witnesses}
with $B=\{1,\dots,b\}$ gives an essentially free and ergodic measure-preserving action with
$\hK(\mu_B;\alongGH)=\log b$ and $\hK(\CoSp(\mu_B);\alongG)=-\infty$.
\end{proof}

\begin{corollary}\label{cor:one-copy}
Let $G$, $H$ and $c$ be as in \cref{thm:criterion}, and suppose that $\Ccond$ fails. There are
a finite set $L$ with $\card L\ge2$ and the $\sigma$-algebra of all subsets and a transitive action of
$H$ on $L$ such that $N_k$ fixes every point of $L$ for some $k\in\N$, $\hK(\unif L;\alongH)=0$ and
$\hK(\CoSp(\unif L);\alongG)=-\infty$, and such that for every finite set $B$ with $\card B\ge2$ and
the $\sigma$-algebra of all subsets the action of $H$ on $L\times B^H$ of \cref{thm:witnesses} is
essentially free and ergodic for $\mu_B$, $\hK(\mu_B;\alongH)=\log\card B$ and
$\hK(\CoSp(\mu_B);\alongG)=-\infty$.
\end{corollary}

\begin{proof}
For the set $L$ of \cref{thm:witnesses}, the actions on $L$ and on $L\times B^H$ are measurable,
preserve $\unif L$ and $\mu_B$ and are ergodic for them (\cref{prop:finite-actions}(e),
\cref{lem:product-action}(a), \cref{thm:witnesses}), so by \cref{cor:kerr-restricted}(c) their values
along $\alongGH$ in \cref{thm:witnesses} are their values along $\alongH$.
\end{proof}

\begin{corollary}\label{cor:symbolic-witness}
Let $G$ be a group, $H\le G$ an infinite subgroup and $c$ a residual chain of $G$ that satisfies
\textup{(E)} for $H$.
\begin{enumerate}[label=(\alph*)]
\item If $\Ccond$ fails, there are a finite set $A$ with the $\sigma$-algebra of all subsets and a
shift-invariant and shift-ergodic probability measure $m_0$ on $A^H$ such that
$h(m_0;\mathrm{id}_A;\alongGH)=0$ and $h(\CoInd(m_0);q;\alongG)=-\infty$ for every set $A'$ and every
map $q\colon A\to A'$.
\item If $H\ne G$, then $\Ccond$ holds if and only if
$h(\CoInd(\mu);q;\alongG)=h(\mu;q;\alongGH)$ for every finite nonempty set $A$ with the
$\sigma$-algebra of all subsets, every shift-invariant probability measure $\mu$ on $A^H$, every set
$A'$ and every map $q\colon A\to A'$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Choose the level $k$ of the proof of \cref{lem:level}(b): if $\Jc\ne H$, any $k$ with
$\card{D_k}\ge2$; if $\Jc=H$, then $r=[G:H]$ is finite and at least $2$, as $\Ccond$ fails, and $k$ is such that
$c_k\le H$ and $\card{D_k}>r$, so that $[G:c_k]=r\card{D_k}<\card{D_k}^r$. Let $A=D_k$, with left
multiplication by $H$, $u=\unif{D_k}$, $\zeta$ the point partition of $D_k$ and $m_0=u_\zeta$. For
the identity of $D_k$, equivariant with fibres of mass $1/\card{D_k}\ne1$, the normal subgroup $N_k$
of $H$ fixing every point of $D_k$, the fixed-window
obstruction in the proof of \cref{thm:obstructions}(a) if $\Jc\ne H$, and of
\cref{thm:obstructions}(b) if $\Jc=H$, gives a finite $W\subseteq G$ and a real $\varepsilon>0$
with $\Mic_{G/c_j}(\CoSp(u)_{\lift\zeta},W,\varepsilon)=\emptyset$ for all large $j$. As
$\CoSp(u)_{\lift\zeta}=\CoInd(m_0)$ (\cref{lem:coinduced-space}(c)), for every $q$ the sets counted in
the term of $h(\CoInd(m_0);q;\alongG)$ at $(W,\varepsilon)$ are empty for all large $j$, and the
term is $-\infty$. The measure $m_0$ is shift-invariant
(\cref{sec:kerr-names}) and shift-ergodic: for measurable $E\subseteq A^H$ with $s_h^{-1}(E)=E$ for
every $h$, the set $\pname\zeta^{-1}(E)$ is invariant under the action of $H$, as
$\pname\zeta(hz)=s_h\pname\zeta(z)$, and $u$ is ergodic (\cref{prop:finite-actions}(e)). Every subset
of $D_k$ is read from the code of $\zeta$ at $1$, so \cref{lem:generator} and
\cref{prop:finite-actions}(g) give $h(m_0;\mathrm{id}_A;\alongGH)=\hK(u;\alongGH)=0$.

(b) If $\Ccond$ holds, then $[G:H]=\infty$ and $\Jc=H$, and \cref{prop:measure-upper,prop:measure-lower}
give the two inequalities. If $\Ccond$ fails, $A$ and $m_0$ of (a), with $A'=A$ and
$q=\mathrm{id}_A$, give the values $-\infty$ and $0$; $A$ is nonempty, as $A^H$ carries a probability
measure.
\end{proof}

%% file: sections/arithmetic.tex
This subsection states and proves \cref{thm:congruence,thm:away}. In both, \textup{(E)} comes from a
Kazhdan pair of $\mathrm{SL}_3(\mathbb Z)$ through one transfer
(\cref{lem:kazhdan-transfer,prop:integral-group}), and the value $-\infty$ from
\cref{thm:obstructions}(a); the examples differ in the joins $H\vee c_j$ and in the lift from the prime
field.

For a commutative ring $R$, indices $a\ne b$ in $\{1,2,3\}$ and $t\in R$, let
$e_{ab}(t)=I+tE_{ab}\in\mathrm{SL}_3(R)$, where $E_{ab}$ is the matrix with entry $1$ at $(a,b)$ and
$0$ elsewhere; these are the \emph{elementary matrices}. One has $e_{ab}(s)e_{ab}(t)=e_{ab}(s+t)$, and
a ring homomorphism $R\to R'$ maps $e_{ab}(t)$ to $e_{ab}$ of the image of $t$.

\subsubsection{Kazhdan pairs and uniform expansion}\label{sec:arithmetic-kazhdan}

A \emph{real Hilbert space} is a complete real inner product space whose underlying set is a type of
the universe \texttt{Type}, and a \emph{representation} of a group $\Gamma$ on it is a homomorphism
$\rho$ from $\Gamma$ to its group of linear isometric bijections. For a finite set $Q\subseteq\Gamma$
and a real number $\epsilon$, $(Q,\epsilon)$ is a \emph{Kazhdan pair} of $\Gamma$ if $\epsilon>0$ and
for every real Hilbert space $E$, every representation $\rho$ of $\Gamma$ on $E$ and every $x\in E$
with $\nrm x=1$ and $\nrm{\rho(q)x-x}<\epsilon$ for every $q\in Q$ there is $y\ne0$ in $E$ with
$\rho(g)y=y$ for every $g\in\Gamma$.

\begin{lemma}\label{lem:kazhdan-transfer}
Let $K_0$ be a group.
\begin{enumerate}[label=(\alph*)]
\item Let $(Q,\epsilon)$ be a Kazhdan pair of $K_0$ with $Q$ nonempty. For every finite set $X$
with a transitive action of $K_0$ and every $B\subseteq X$ there is $q\in Q$ with
\[
\epsilon^2\,\#B\,\#(X\setminus B)\le\card X\cdot\#(qB\mathbin{\triangle}B).
\]
\item Let $H$ be a group, $P\le K_0$ a subgroup of finite index and $\iota\colon H\to K_0$ a
homomorphism with $\iota(H)=P$. For $C\in K_0/P$ and $q\in K_0$ the element
$\out(C)^{-1}q\out(q^{-1}C)$ lies in $P$. Fix a section $\sigma\colon P\to H$ of $\iota$ over its
image, the choice used in \texttt{rangePreimage}, so that $\iota(\sigma(z))=z$ for $z\in P$; let
$s_{q,C}=\sigma\bigl(\out(C)^{-1}q\out(q^{-1}C)\bigr)$, and for a finite set $Q'\subseteq K_0$ let
$S_{Q'}=\{s_{q,C} : q\in Q',\ C\in K_0/P\}$. Let $X$ be a finite $K_0$-set, $D$ a finite nonempty
$H$-set, $\pi\colon X\to K_0/P$ a map with $\pi(kx)=k\pi(x)$ for $k\in K_0$ and $x\in X$, and
$e\colon D\to X$ an injective map with $e(hd)=\iota(h)e(d)$ for $h\in H$ and $d\in D$, whose image is
the set of $x\in X$ with $\pi(x)=P$. If a finite set $Q'\subseteq K_0$ and a real number $\kappa$
are such that for every $B\subseteq X$ there is $q\in Q'$ with
$\kappa\,\#B\,\#(X\setminus B)\le\card X\cdot\#(qB\mathbin{\triangle}B)$, then for every $A\subseteq D$
\[
\kappa\,\#A\,\#(D\setminus A)\le\card D\sum_{s\in S_{Q'}}\#(sA\mathbin{\triangle}A).
\]
\item Let $(Q,\epsilon)$ be a Kazhdan pair of $K_0$, $G$ a group, $H\le G$,
$c=(c_j)_{j\in\N}$ a sequence of subgroups of $G$,
$\iota\colon H\to K_0$ a homomorphism such that $\iota(H)$ has finite index in $K_0$, and
$(M_j)_{j\in\N}$ a sequence of subgroups of finite index of $K_0$ such that
$H\cap c_j=\iota^{-1}(M_j)$ for all large $j$. Let $S_Q$ be the set of (b) for $P=\iota(H)$ and
$Q'=Q$. Then for all large $j$ and every $A\subseteq D_j=H/(H\cap c_j)$
\[
\epsilon^2\,\#A\,\#(D_j\setminus A)\le\card{D_j}\sum_{s\in S_Q}\#(sA\mathbin{\triangle}A);
\]
in particular, if $c$ is a residual chain, then $c$ satisfies \textup{(E)} for $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $n=\card X$; for $n=0$ both sides vanish. The formula $(\rho(k)f)(x)=f(k^{-1}x)$ defines a
representation of $K_0$ on $\R^X$ which preserves the subspace $E_0$ of the $f$ with
$\sum_xf(x)=0$; as the action is transitive, an invariant vector of $E_0$ is constant, hence $0$. Let
$b=\#B$ and $v=\ind B-(b/n)\ind X\in E_0$. Then $\nrm v^2=b(n-b)/n$ and
$\nrm{\rho(q)v-v}^2=\#(qB\mathbin{\triangle}B)$. If $v\ne0$, the Kazhdan pair applied to $v/\nrm v$
in $E_0$ gives $q\in Q$ with $\epsilon\nrm v\le\nrm{\rho(q)v-v}$, so
$\epsilon^2b(n-b)\le n\,\#(qB\mathbin{\triangle}B)$; if $v=0$, then $b(n-b)=0$ and every $q\in Q$
will do.

(b) First, $q\out(q^{-1}C)\in C=\out(C)P$, so the element lies in $P$. Let $m=\card{K_0/P}$. The map
$F(C,d)=\out(C)e(d)$ is a bijection $(K_0/P)\times D\to X$: $\pi(F(C,d))=C$, $e$ is injective, and
every $x$ equals $F(\pi(x),d)$ for the $d$ with $e(d)=\out(\pi(x))^{-1}x$. For $A\subseteq D$ let
$B=F((K_0/P)\times A)$, so that $\#B=m\#A$ and $\#(X\setminus B)=m\#(D\setminus A)$. Since
$q^{-1}F(C,d)=\out(q^{-1}C)\,\iota(s_{q,C})^{-1}e(d)=F(q^{-1}C,s_{q,C}^{-1}d)$, one has
$F(C,d)\in qB$ if and only if $d\in s_{q,C}A$, and
$\#(qB\mathbin{\triangle}B)=\sum_C\#(s_{q,C}A\mathbin{\triangle}A)\le m\sum_{s\in S_{Q'}}\#(sA\mathbin{\triangle}A)$.
The hypothesis for $B$ gives $q\in Q'$ with, as $\card X=m\card D$,
$\kappa m^2\#A\,\#(D\setminus A)\le m\card D\,\#(qB\mathbin{\triangle}B)\le m^2\card D\sum_{s\in S_{Q'}}\#(sA\mathbin{\triangle}A)$;
divide by $m^2$.

(c) Let $P=\iota(H)$. For large $j$ let $M=M_j\cap P$, $X=K_0/M$, $\pi(kM)=kP$ and
$e(h(H\cap c_j))=\iota(h)M$. As $\iota(h)^{-1}\iota(h')\in P$, one has $h^{-1}h'\in H\cap c_j$ if and
only if $\iota(h)^{-1}\iota(h')\in M$, so $e$ is well defined and injective and $D_j$ is finite;
$e$ is equivariant and its image is $\pi^{-1}(P)$. If $Q\ne\emptyset$, by (a) the hypothesis of (b)
holds with $Q'=Q$ and $\kappa=\epsilon^2$, and (b) gives the inequality. If $Q=\emptyset$, the
Kazhdan property, applied to unit vectors of the space $E_0$ of the proof of (a) for the transitive
$K_0$-set $X$, gives invariant vectors $y\ne0$ in $E_0$, which do not exist; so $E_0=\{0\}$,
$\card X\le1$, $\card{D_j}\le1$, and both sides vanish. The set $S_Q$ is finite and $\epsilon^2>0$,
which gives the last assertion.
\end{proof}

Both examples use the following Kazhdan pair.

\begin{proposition}\label{prop:integral-group}
The group $T=\mathrm{SL}_3(\mathbb Z)$ is generated by the elementary matrices $e_{ab}(t)$ with
$a\ne b$ in $\{1,2,3\}$ and $t\in\mathbb Z$, and $T$ has a Kazhdan pair.
\end{proposition}

For $n\ge3$ and every finitely generated associative ring $R$ with identity, the subgroup of
$\mathrm{GL}_n(R)$ generated by the elementary matrices has property (T)
\cite[Theorem~1.1, p.~1]{ErshovJaikinZapirain2010}; this theorem is proved in Lean in
\cite{GroupApproximation}, and \cref{prop:integral-group} applies it to $R=\mathbb Z$ and $n=3$
together with the generation of $\mathrm{SL}_3(\mathbb Z)$ by elementary matrices. In
\cite{GroupApproximation} property (T) is the existence of a Kazhdan pair in the sense above, and it
passes to $T$ through the surjection onto $T$ that sends an element of the group generated by the
elementary matrices to its underlying matrix. The generation reduces the first column by elementary row
operations and the remaining block by the generators of $\mathrm{SL}_2(\mathbb Z)$ given in Mathlib
(\texttt{SpecialLinearGroup.SL2Z\_generators}, \texttt{LinearAlgebra/Matrix/FixedDetMatrices.lean},
line~265).

\subsubsection{The congruence chain of \texorpdfstring{$\mathrm{SL}_3(\mathbb Z)\times\mathrm{SL}_3(\mathbb Z)$}{SL3(Z) x SL3(Z)}}\label{sec:arithmetic-congruence}

\begin{theorem}\label{thm:congruence}
Let $T=\mathrm{SL}_3(\mathbb Z)$ and, for $m\in\N$, let $\Gamma(m)$ be the kernel of the reduction
homomorphism $T\to\mathrm{SL}_3(\mathbb Z/m\mathbb Z)$. Let $G=T\times T$, $H=\Gamma(2)\times\{1\}$
and $c_j=\Gamma(3^{j+1})\times\Gamma(3^{j+1})$ for $j\in\N$. Let $H$ act on
$\mathrm{SL}_3(\mathbb F_3)$, with the $\sigma$-algebra of all subsets, by $(h_1,1)x=\bar h_1x$, where
$\bar h_1$ is the reduction of $h_1$ modulo $3$, and let $u=\unif{\mathrm{SL}_3(\mathbb F_3)}$. Then:
\begin{enumerate}[label=(\alph*)]
\item $c$ is a residual chain of $G$, $[G:H]=\infty$, $H\vee c_j=T\times\Gamma(3^{j+1})$ for every
$j\in\N$, $\Jc=T\times\{1\}$, $T\times\{1\}\ne H$, and $c$ satisfies \textup{(E)} for $H$;
\item the action on $\mathrm{SL}_3(\mathbb F_3)$ is transitive and ergodic for $u$, and
$\hK(u;\alongGH)=0$ and $\hK(\CoSp(u);\alongG)=-\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
An element $g\in T$ lies in $\Gamma(m)$ if and only if $m$ divides every entry of $g-I$. Hence
$\Gamma(m')\le\Gamma(m)$ for $m\mid m'$, $e_{ab}(t)\in\Gamma(m)$ for $m\mid t$, $\Gamma(m)$ is normal
of finite index for $m\ge1$, and $\bigcap_j\Gamma(3^{j+1})=\{1\}$, an integer divisible by every
$3^{j+1}$ being $0$; so $c$ is a residual chain. The map $t\mapsto(e_{12}(2t),1)$ is injective, so $H$
is infinite, and $[G:H]=\infty$ since $H\le T\times\{1\}$, which has infinitely many cosets in $G$.

Let $m=3^{j+1}$. For $a\ne b$ and $t\in\mathbb Z$, $e_{ab}(t)=e_{ab}(t(1+m))\,e_{ab}(-tm)$, where
$1+m$ is even, so the first factor lies in $\Gamma(2)$ and the second in $\Gamma(m)$; by
\cref{prop:integral-group} and the normality of $\Gamma(m)$, $T=\Gamma(2)\Gamma(m)$. Hence
$H\vee c_j=T\times\Gamma(m)$: it lies in $T\times\Gamma(m)$, and $(x,x')=(y,1)(z,x')$ for $x=yz$ with
$y\in\Gamma(2)$, $z\in\Gamma(m)$. So $\Jc=T\times\{1\}$, which differs from $H$ since
$(e_{12}(1),1)\notin H$. For \textup{(E)} apply \cref{lem:kazhdan-transfer}(c) with $K_0=T$, the
Kazhdan pair of \cref{prop:integral-group}, $\iota(h_1,1)=h_1$ and $M_j=\Gamma(3^{j+1})$: the image
$\iota(H)=\Gamma(2)$ has finite index, and $H\cap c_j=\iota^{-1}(M_j)$.

Let $L=\mathrm{SL}_3(\mathbb F_3)$. Every element of $\mathrm{SL}_3$ of a field is a product of at
most ten elementary matrices, which is proved in batch B0174 of \cite{clarelab2026math}; for
$t\in\mathbb F_3$ with representative $\operatorname{val}(t)\in\{0,1,2\}$, the matrix
$e_{ab}(4\operatorname{val}(t))\in\Gamma(2)$ reduces to $e_{ab}(t)$. So every $y\in L$ is the
reduction of some $g\in\Gamma(2)$, and taking $g$ for $yx^{-1}$ gives $(g,1)x=y$: the action is
transitive. The subgroup $N_0=H\cap c_0\le\Gamma(3)\times\{1\}$ fixes every point of $L$, and
$\card L\ge2$. So $u$ is invariant and ergodic and $\hK(u;\alongGH)=0$
(\cref{prop:finite-actions}(e), (g)). \Cref{thm:obstructions}(a) with $Z=L$,
$\mu=u$ and $p$ the identity, equivariant with fibres of mass $1/\card L\ne1$, and $\Jc\ne H$ give
$\hK(\CoSp(u);\alongG)=-\infty$.

For every finite set $B$ with $\card B\ge2$ and the $\sigma$-algebra of all subsets, the same
argument with the first projection $L\times B^H\to L$ in place of $p$, \cref{lem:product-action} with
$\Gamma=H$ and the infinite subgroup $\Gamma'=N_0$ of finite index, and \cref{prop:product-entropy}
shows that the action $h(x,b)=(hx,s_hb)$ of $H$ on $L\times B^H$ is essentially free and ergodic for
$\mu_B=\unif L\otimes\unif B^{\otimes H}$, with $\hK(\mu_B;\alongGH)=\log\card B$ and
$\hK(\CoSp(\mu_B);\alongG)=-\infty$.
\end{proof}

\subsubsection{A chain in \texorpdfstring{$\mathrm{SL}_3(\mathbb Z[1/3])\times\mathbb Z$}{SL3(Z[1/3]) x Z}}\label{sec:arithmetic-away}

\needspace{12\baselineskip}
\begin{theorem}\label{thm:away}
Let $R=\mathbb Z[1/3]$, let $T\le\mathrm{SL}_3(R)$ be the image of $\mathrm{SL}_3(\mathbb Z)$ under the
inclusion $\mathbb Z\to R$, let $u=I+\tfrac23E_{12}\in\mathrm{SL}_3(R)$ and let $K\le\mathrm{SL}_3(R)$
be the subgroup generated by $T$ and $u$. For $n\ge1$ let $K_n$ be the kernel of the reduction
homomorphism $K\to\mathrm{SL}_3(\mathbb Z/2^n\mathbb Z)$, which sends $1/3$ to the inverse of $3$. Let
$G=K\times\mathbb Z$, $H=T\times\{0\}$ and $c_j=K_{j+1}\times2^{j+1}\mathbb Z$ for $j\in\N$. Let $H$
act on $\mathrm{SL}_3(\mathbb F_2)$, with the $\sigma$-algebra of all subsets, by $(h,0)x=\bar hx$,
where $\bar h$ is the reduction of $h$ modulo $2$, and let $u'=\unif{\mathrm{SL}_3(\mathbb F_2)}$. Then:
\begin{enumerate}[label=(\alph*)]
\item $c$ is a residual chain of $G$, $[G:H]=\infty$, $[G:H\vee c_j]=2^{j+1}$ for every $j\in\N$,
$\Jc=K\times\{0\}$, $K\times\{0\}\ne H$, and $c$ satisfies \textup{(E)} for $H$;
\item the action on $\mathrm{SL}_3(\mathbb F_2)$ is transitive and ergodic for $u'$, and
$\hK(u';\alongGH)=0$ and $\hK(\CoSp(u');\alongG)=-\infty$.
\end{enumerate}
\end{theorem}

In this subsection the group $\mathbb Z$ is written additively. For $m\ge1$ prime to $3$ let
$r\mapsto\bar r$ be the ring homomorphism $R\to\mathbb Z/m\mathbb Z$ that extends the reduction of
$\mathbb Z$ and $\rho_m\colon K\to\mathrm{SL}_3(\mathbb Z/m\mathbb Z)$ the entrywise reduction, so that
$K_n=\ker\rho_{2^n}$, and let $\lambda\colon\mathrm{SL}_3(\mathbb Z)\to\mathrm{SL}_3(R)$ be the entrywise
inclusion.

\begin{proof}[Proof of \cref{thm:away}]
The map $\mathbb Z\to R$ is injective, hence so is $\lambda$, and a ring homomorphism
$R\to\mathbb Z/m\mathbb Z$ is determined by its values on $\mathbb Z$, as $R$ is the localisation of
$\mathbb Z$ at the powers of $3$; so the reductions are compatible for $m\mid m'$, and
$\rho_m\circ\lambda$ is the entrywise reduction of integer matrices. If $r\in R$ has image $0$ modulo
every $2^{j+1}$, then $r=0$: clearing denominators, $3^tr=x\in\mathbb Z$ with $2^{j+1}\mid x$ for every
$j$, so $x=0$.

Each $K_n$ is the kernel of a homomorphism to a finite group, $K_{j'+1}\le K_{j+1}$ and
$2^{j'+1}\mathbb Z\le2^{j+1}\mathbb Z$ for $j\le j'$, and an element $(g,x)$ of every $c_j$ has $x=0$
and $g=I$ by the previous paragraph: $c$ is a residual chain. As $H\le K\times\{0\}$, which has
infinitely many cosets, $[G:H]=\infty$. For $m=2^{j+1}$ choose $b\in\mathbb Z$ with
$\bar b=\overline{2/3}$; then $v=e_{12}(b)\in T$ and $\rho_m(v)=\rho_m(u)$, so $u\in TK_{j+1}$ and, as
$K_{j+1}$ is normal, $K=TK_{j+1}$. As in the proof of \cref{thm:congruence},
$H\vee c_j=K\times2^{j+1}\mathbb Z$, so $[G:H\vee c_j]=2^{j+1}$ and $\Jc=K\times\{0\}$, which differs
from $H$: $(u,0)\in H$ would give $u=\lambda(g)$ with $3g_{12}=2$ in $\mathbb Z$.

Every $h\in H$ is $(\lambda(g),0)$ for a unique $g\in\mathrm{SL}_3(\mathbb Z)$, and $\iota(h)=g$ is a
surjective homomorphism, so $H$ is infinite; with $\Gamma(m)$ as in \cref{thm:congruence},
$H\cap c_j=\iota^{-1}(\Gamma(2^{j+1}))$, and \cref{lem:kazhdan-transfer}(c) with
$K_0=\mathrm{SL}_3(\mathbb Z)$, the Kazhdan pair of \cref{prop:integral-group} and
$M_j=\Gamma(2^{j+1})$ gives \textup{(E)}.

Let $L=\mathrm{SL}_3(\mathbb F_2)$, on which $(\lambda(g),0)$ acts by the reduction of $g$ modulo $2$.
Lifting each elementary factor of $y\in L$ (proof of \cref{thm:congruence}) by the representative
of its entry in $\{0,1\}$ gives $g\in\mathrm{SL}_3(\mathbb Z)$ reducing to $y$, so the action is
transitive; $N_0=H\cap c_0$ fixes every point of $L$, its elements reducing to $I$ modulo $2$; and
$\card L\ge2$. The last two paragraphs of the proof of \cref{thm:congruence}, with $\Jc=K\times\{0\}\ne H$,
show that $u'$ is invariant and ergodic with $\hK(u';\alongGH)=0$ and
$\hK(\CoSp(u');\alongG)=-\infty$, and that for every finite set $B$ with
$\card B\ge2$ and the $\sigma$-algebra of all subsets the action of $H$ on $L\times B^H$ by
$h(x,b)=(hx,s_hb)$ is essentially free and ergodic for $\mu_B=\unif L\otimes\unif B^{\otimes H}$,
with $\hK(\mu_B;\alongGH)=\log\card B$ and $\hK(\CoSp(\mu_B);\alongG)=-\infty$. Finally, sending the
$H$-orbit of $xc_j$ to $x^{-1}(H\vee c_j)$ is well defined and bijective, since $c_j$ is normal and
$H\vee c_j=Hc_j$; so the number of $H$-orbits in $G/c_j$ is $[G:H\vee c_j]=2^{j+1}$, which tends to
infinity.
\end{proof}

\begin{corollary}\label{cor:away-ambient}
In the setting of \cref{thm:away}, $c$ does not satisfy \textup{(E)} for the subgroup $G$ of $G$ in
place of $H$: there are no finite set $S\subseteq G$ and real number $\kappa>0$ such that
$\kappa\,\#A\,\#(E_j\setminus A)\le\card{E_j}\sum_{s\in S}\#(sA\mathbin{\triangle}A)$ for all
sufficiently large $j$ and every $A\subseteq E_j=G/(G\cap c_j)$.
\end{corollary}

\begin{proof}
Suppose that $S$ and $\kappa$ exist, let $t_s\in\mathbb Z$ be the second coordinate of $s\in S$, fix
$j$ with the inequality at $j$ and $2^j>4\kappa^{-1}\sum_{s\in S}\abs{t_s}$, and let $m=2^{j+1}$, so
that $E_j=V_j$. The map $f\colon V_j\to\mathbb Z/m\mathbb Z$, $(x,n)c_j\mapsto n\bmod m$, is well
defined and satisfies $f(sv)=f(v)+t_s$; translation by $(I,r)$ maps $f^{-1}(0)$ onto $f^{-1}(r)$, so
all fibres have the same size $a\ge1$. Let $J$ be the set of $r$ with representative in
$\{0,\dots,2^j-1\}$ and $A=f^{-1}(J)$, so that $\#A=\#(V_j\setminus A)=2^ja$. For $t\in\mathbb Z$ the
set $\Delta_t$ of $r$ such that exactly one of $r-t$ and $r$ lies in $J$ has at most $2\abs t$
elements: $\Delta_0=\emptyset$; for $t\ge0$, if $r\in\Delta_{t+1}$ and $r-1\notin\Delta_t$, exactly
one of $r-1$ and $r$ lies in $J$, so $r\in\{0,2^j\}$ and $\Delta_{t+1}\subseteq(\Delta_t+1)\cup\{0,2^j\}$;
and $\Delta_{-t}=\Delta_t-t$. As $sA\mathbin{\triangle}A=f^{-1}(\Delta_{t_s})$ has at most $2\abs{t_s}a$
elements, the inequality becomes
$\kappa(2^ja)^2\le2^{j+1}a\sum_{s\in S}2\abs{t_s}a$, that is, $\kappa2^j\le4\sum_{s\in S}\abs{t_s}$,
contrary to the choice of $j$.
\end{proof}

%% file: sections/cycles.tex
This subsection proves the following statement on the integer chain, with $\mathbb Z$ written
additively.

\begin{proposition*}
Let $G=\mathbb Z$, $H=2\mathbb Z$ and $c_j=3^j\mathbb Z$ for $j\in\N$. Then $c$ is a residual chain of
$G$, $[G:H]=2$, and $c$ does not satisfy \textup{(E)} for $H$. For every finite set $L$ with a
$\sigma$-algebra in which every singleton is measurable, every action of $H$ on $L$ and every
probability measure $\nu$ on $L$ whose image under $\ell\mapsto h\ell$ is $\nu$ for every $h\in H$,
\[
\hK(\nu;\alongGH)=0,\qquad\hK\bigl(\CoSp(\nu);\alongG\bigr)=0.
\]
\end{proposition*}

\begin{proof}
An integer divisible by every $3^j$ is $0$, so $c$ is a residual chain, and as $[G:H]=2$, neither
$H=G$ nor $[G:H]=\infty$ holds, so $\Ccond$ fails. Since $2$ is prime to $3^j$, the points $2t$ of
$V_j=\mathbb Z/3^j\mathbb Z$ with $0\le t<3^j$ are pairwise distinct, and so are the points $t$; so
the generator $2$ of $H$ and the generator $1$ of $G$ each move a point of $V_j$ around a single cycle
of length $3^j\to\infty$, and by \cref{sec:criterion-level}, applied to the subgroups $H$ and $G$ of
$G$, for every finite $W_0$ in $H$ or in $G$,
$w\mapsto w+v$ is injective on $W_0$ for all large $j$ and every $v\in V_j$. For an infinite cyclic
group $\Gamma$ with generator $\gamma$ acting in this way on a sequence $\mathcal U=(U_j)_{j\in\N}$ of
finite sets, every invariant probability measure $\nu$ on a finite $\Gamma$-set $L$ with measurable
singletons has $\hK(\nu;\mathcal U)=0$: \cref{prop:finite-actions}(f) gives $\hK\le0$, and
following around the cycle the orbit of one label after another for whole periods, in numbers
proportional to $\nu$, gives maps $U_j\to L$ whose defects at a power $\gamma^t$ of the generator and
whose distribution error are bounded by $\abs t(C+1)$ and $C/\card{U_j}$ for a constant $C$, so that
all sets $\PHom$ of \cref{def:kerr} are eventually nonempty and $\hK\ge0$. This applies to $H$, $\nu$
and $\alongGH$, and to $G$, $\CoSp(\nu)$ and $\alongG$: every $y\in\CoSp(L)$ satisfies
$y(r+2k)=(-2k)\cdot y(r)$, so $y\mapsto(y(0),y(1))$ is injective and $\CoSp(L)$ is a finite set whose
singletons are measurable, $\mathbb Z$ being countable, and $\CoSp(\nu)$ is an invariant probability measure
(\cref{lem:coinduced-space}(b), (d)). If \textup{(E)} held, \cref{lem:level}(b) would give $k$ with
$\hK(\CoSp(\unif{D_k});\alongG)=-\infty$, contrary to this for the invariant probability measure
$\unif{D_k}$ on the finite set $D_k$.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:criterion}] \path{CoinductionEntropyCriterion}, \path{UniformExpansion}, \path{CoinductionCondition}, \path{PreservesAllActions}, \path{R0531}, \path{coinduction_entropy_criterion}, \path{thm_criterion}, in \path{B0195/Statements/Main.lean}, \path{B0195/Verify.lean}, \path{B0195/Criterion/Main.lean}, \path{P0046Expansion/Theorems.lean}
\item[\cref{thm:partition}] \path{thm_partition_general}, \path{thm_partition}, \path{partitionEntropy_coinducedSpaceMeasure_le}, \path{partitionEntropy_le_coinducedSpaceMeasure}, \path{coinduction_partition_entropy}, \path{Statements.CoinductionEntropy}, \path{R0331}, in \path{P0046/Theorems.lean}, \path{B0135/PartitionEntropy/CoinducedEquality.lean}, \path{B0135/Statements/Main.lean}, \path{B0135/Verify.lean}
\item[\cref{thm:symbolic}] \path{thm_symbolic_top}, \path{thm_projected}, \path{thm_main}, \path{thm_symbolic}, \path{Statements.CoinductionEntropy}, \path{coinduction_entropy}, \path{coinduction_sofic_entropy}, \path{R0331}, \path{measureEntropyOn}, \path{measureEntropyOn_eq_relMeasureEntropyOn}, \path{cor_bowen}, in \path{P0046/Theorems.lean}, \path{B0135/Statements/Main.lean}, \path{B0135/Coinduction/Main.lean}, \path{B0135/Main.lean}, \path{B0135/Verify.lean}, \path{P0046/Symbolic.lean}
\item[\cref{thm:obstructions}] \path{CoinducedEntropyObstruction}, \path{UniformExpansion}, \path{R0533}, \path{coinduced_entropy_obstruction}, \path{thm_obstructions}, in \path{B0195/Statements/Main.lean}, \path{B0195/Verify.lean}, \path{B0195/Obstruction/Main.lean}, \path{P0046Expansion/Theorems.lean}
\item[\cref{thm:witnesses}] \path{CoinductionEntropyWitnesses}, \path{IsEssentiallyFree}, \path{BernoulliProduct}, \path{bernoulliProductMeasure}, \path{R0532}, \path{coinduction_entropy_witnesses}, \path{thm_witnesses}, in \path{B0195/Statements/Main.lean}, \path{B0195/Verify.lean}, \path{B0195/Criterion/Witnesses.lean}, \path{P0046Expansion/Theorems.lean}
\item[\cref{def:residual}] \path{IsResidualChain}, in \path{B0135/Statements/Main.lean}
\item[\cref{def:logcard}] \path{logCard}, in \path{B0135/Statements/Main.lean}
\item[\cref{def:shift}] \path{shift}, \path{cylinder}, \path{nameOn}, \path{restrictPattern}, \path{cylinderIndicator}, in \path{B0135/Statements/Main.lean}, \path{B0135/Entropy/Patterns.lean}, \path{B0135/Entropy/CylinderFunctions.lean}
\item[\cref{def:microstates}] \path{frequencyOn}, \path{measureMicrostatesOn}, \path{forbiddenPoints}, \path{topMicrostatesOn}, \path{topMicrostates}, in \path{B0135/Statements/Main.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{def:topentropy}] \path{topEntropyOn}, \path{topEntropyOn_eq}, in \path{B0135/Statements/Main.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{def:measentropy}] \path{relMeasureEntropyOn}, \path{relMeasureEntropyOn_eq}, in \path{B0135/Statements/Main.lean}, \path{B0135/Entropy/Measure.lean}
\item[\cref{def:along}] \path{topEntropy}, \path{topEntropyOn}, \path{relMeasureEntropyOn}, in \path{B0135/Statements/Main.lean}
\item[\cref{def:invariant}] \path{IsShiftInvariant}, \path{IsShiftErgodic}, in \path{B0135/Statements/Main.lean}
\item[\cref{def:equivariant}] \path{equivariantPerms}, \path{DistinctOrbits}, in \path{B0135/Coinduction/Automorphisms.lean}
\item[\cref{lem:hamming}] \path{ncard_le_of_hammingClose}, \path{logCard_div_le_add_of_hammingClose}, \path{ncard_agreeOutside_le}, \path{exists_small_parameter}, \path{ncard_image_le_of_few_bad}, \path{pow_ncard_le_ncard_image}, \path{card_filter_powerset_le_exp}, \path{logCard_div_le_of_pow_le}, \path{logCard_div_le_add_of_le_two_mul}, \path{logCard_div_eq}, \path{logCard_zero_div}, \path{ncard_agreeOutside_differInside_le}, \path{ncard_le_of_hammingClose_sub_one}, \path{logCard_div_le_add_of_hammingClose_sub_one}, \path{ncard_le_ncard_of_card_eq_one}, \path{logCard_div_le_of_card_eq_one}, \path{sum_powerset_filter_card_le}, \path{ncard_image_le_sum_choose}, in \path{B0135/Entropy/HammingBalls.lean}, \path{B0135/Entropy/Counting.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Comparison.lean}, \path{B0135/Entropy/Basic.lean}, \path{P0046/Constants.lean}
\item[\cref{def:coinduced-shift}] \path{cosetOffset}, \path{coinducedShift}, \path{coinducedShiftMeasure}, \path{measurable_coinducedShiftMap}, in \path{B0135/Statements/Main.lean}, \path{B0135/Coinduction/MeasureUpper.lean}
\item[\cref{def:coset-data}] \path{cosetIndex}, \path{offsetWindow}, \path{cosetPatternSet}, \path{consistentPatterns}, \path{basePoint}, in \path{B0135/Coinduction/CosetPatterns.lean}
\item[\cref{lem:orbit-decomposition}] \path{smul_eq_self_iff_mem}, \path{orbitPoint}, \path{orbitPoint_mk}, \path{orbitPoint_smul}, \path{orbitPoint_bijective}, \path{orbitEquiv}, \path{orbitEquiv_apply}, \path{nameOn_orbitPoint}, \path{finite_orbits}, \path{finite_quotient_subgroupOf}, \path{card_quotient_eq_mul}, \path{ncard_setOf_prod}, \path{smul_orbitEquiv}, \path{orbitCurry}, \path{orbitUncurry}, \path{orbitCurry_uncurry}, \path{orbitCurry_injective}, \path{nameOn_orbitEquiv}, \path{preimage_forbiddenPoints}, \path{ncard_forbiddenPoints_eq}, \path{image_orbitCurry_topMicrostatesOn}, \path{ncard_topMicrostatesOn_eq}, \path{pow_ncard_topMicrostatesOn_le}, \path{ncard_nameOn_mem_eq}, \path{frequencyOn_eq_average}, in \path{B0135/Coinduction/Orbits.lean}, \path{B0135/Coinduction/Automorphisms.lean}, \path{B0135/Coinduction/Restriction.lean}, \path{B0135/Coinduction/MeasureProduct.lean}
\item[\cref{prop:transitivity}] \path{equivariantPerms}, \path{mem_equivariantPerms}, \path{DistinctOrbits}, \path{distinctOrbits_perm_iff}, \path{sum_smul_mul_card}, \path{exists_smul_orbitEquiv_iff}, \path{quotient_smul_mul}, \path{orbit_injective_of_distinctOrbits}, \path{exists_equivariantPerm}, \path{tuplesTransitive_quotient}, \path{distinctTuples}, \path{TuplesTransitive}, \path{mem_distinctTuples}, \path{card_compl_distinctTuples}, in \path{B0135/Coinduction/Automorphisms.lean}, \path{B0135/Coinduction/CosetPatterns.lean}, \path{B0135/Coinduction/SecondMoment.lean}
\item[\cref{lem:coinduced-cylinders}] \path{coe_cosetOffset}, \path{mk_mul_of_mem}, \path{cosetOffset_mul}, \path{cosetOffset_out}, \path{measurable_coinducedShiftMap}, \path{mem_cylinder_map}, \path{coinducedShiftMeasure_cylinder_map}, \path{measurable_shift}, \path{measurableSet_cylinder}, \path{measurableSet_cosetPatternSet}, \path{coinducedShiftMeasure_cylinder_eq_prod}, \path{cosetOffset_mem_offsetWindow}, \path{mk_mem_cosetIndex}, \path{basePoint}, \path{nameOn_comp_mem_cylinder_iff}, \path{frequencyOn_comp_eq}, in \path{B0135/Coinduction/Topological.lean}, \path{B0135/PartitionEntropy/CoinducedSpace.lean}, \path{B0135/Coinduction/MeasureUpper.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Coinduction/CosetPatterns.lean}, \path{B0135/Coinduction/MeasureLower.lean}
\item[\cref{prop:measure-upper}] \path{relMeasureEntropyOn_coinducedShiftMeasure_le}, \path{exists_restrict_eq}, \path{frequencyOn_map_subtype}, \path{relMeasureEntropyOn_le_relMeasureEntropyOn}, \path{logCard_div_mono}, in \path{B0135/Coinduction/MeasureUpper.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{lem:collisions}] \path{smul_ne_of_not_mem_sup}, \path{distinctOrbits_basePoint}, \path{ncard_orbit_eq}, \path{ncard_smul_preimage_orbit}, \path{ncard_sameOrbit_mul}, \path{ncard_not_distinctOrbits_le}, \path{ncard_bad_pairs_le}, \path{ncard_setOf_prod}, \path{eventually_not_mem_sup}, \path{tendsto_card_orbits}, \path{ncard_not_distinctOrbits_le_min}, \path{ncard_not_distinctOrbits_le_choose}, \path{card_lt_filter_eq_choose}, in \path{B0135/Coinduction/CosetPatterns.lean}, \path{B0135/Coinduction/Orbits.lean}, \path{B0135/Coinduction/MeasureLower.lean}, \path{P0046/Constants.lean}
\item[\cref{prop:measure-restricted}] \path{relMeasureEntropyOn_subgroupOf_le_of_normal}, \path{topEntropy_subgroupOf_le_of_normal}, \path{topEntropyOn_le_topEntropy_subgroupOf_of_normal}, \path{topEntropyOn_eq_topEntropy_subgroupOf_of_normal}, \path{orbitUncurry_mem_measureMicrostatesOn}, \path{relMeasureEntropyOn_subgroupOf_le}, \path{topEntropy_subgroupOf_le}, \path{topEntropyOn_le_topEntropy_subgroupOf}, \path{topEntropyOn_eq_topEntropy_subgroupOf}, \path{orbitCurry}, \path{orbitUncurry}, \path{orbitCurry_uncurry}, \path{orbitCurry_injective}, \path{exists_small_parameter}, \path{relMeasureEntropyOn_le_relMeasureEntropyOn}, \path{topEntropyOn_le_topEntropyOn}, \path{topEntropyOn_le_topEntropyOn_of_add}, \path{topMicrostatesOn_mono}, \path{logCard_div_eq}, \path{logCard_zero_div}, \path{logCard_topMicrostatesOn_le_subgroupOf}, in \path{P0046/Chains.lean}, \path{B0135/Coinduction/MeasureProduct.lean}, \path{B0135/Coinduction/SubgroupChain.lean}, \path{B0135/Coinduction/Restriction.lean}, \path{B0135/Entropy/HammingBalls.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Basic.lean}, \path{P0046/Constants.lean}
\item[\cref{lem:most-perms}] \path{card_bad_le_of_tv_coupling}, \path{card_bad_le_of_sum_sq_tv}, \path{sum_sq_frequencyOn_comp_sub_le_coupling}, \path{sum_sq_frequency_sub_le_coupling}, \path{coupling_arith}, \path{mul_sub_bounds}, \path{ncard_not_distinctOrbits_le_choose}, \path{abs_prod_sub_prod_le}, \path{toReal_measure_le_one}, \path{preimage_consistentPatterns}, \path{sum_equivariantPerms_mul_card}, \path{sub_card_div_le}, \path{sum_prod_indicator}, \path{ncard_eq_card_filter}, \path{abs_frequency_sub_measure_le}, in \path{P0046/Constants.lean}, \path{B0135/Coinduction/MeasureLower.lean}, \path{B0135/Coinduction/CosetPatterns.lean}, \path{B0135/Coinduction/SecondMoment.lean}, \path{B0135/Entropy/Patterns.lean}
\item[\cref{prop:measure-lower}] \path{relMeasureEntropyOn_le_coinducedShiftMeasure}, \path{ncard_le_two_mul_ncard}, \path{relMeasureEntropyOn_le_relMeasureEntropyOn_of_add}, \path{logCard_div_le_add_of_le_two_mul}, in \path{B0135/Coinduction/MeasureLower.lean}, \path{B0135/Entropy/Comparison.lean}
\item[\cref{prop:top-coinduced}] \path{topEntropy_coinducedShift_le}, \path{topEntropyOn_le_topEntropy_coinducedShift}, \path{topEntropy_coinducedShift}, \path{forbiddenPoints_subgroup_subset}, \path{forbiddenPoints_coinducedShift_subset}, \path{mem_coinducedShift_of_forall}, \path{restrict_mem_of_mem_coinducedShift}, \path{cosetOffset_mem_offsetWindow}, \path{mk_mem_cosetIndex}, \path{topEntropyOn_le_topEntropyOn}, \path{logCard_div_mono}, \path{ncard_forbiddenPoints_coinducedShift_le}, \path{forbiddenPoints_coinducedShift_subset_cosets}, \path{topMicrostatesOn_subset_coinducedShift}, in \path{B0135/Coinduction/Topological.lean}, \path{B0135/Coinduction/CosetPatterns.lean}, \path{B0135/Entropy/Basic.lean}, \path{P0046/Constants.lean}
\item[\cref{prop:mean-ergodic}] \path{exists_convex_average_close}, \path{measurePreserving_shift}, \path{integral_comp_shift}, \path{eq_of_norm_le_of_forall_norm_le}, \path{norm_sq_eq_integral_of_ae_eq}, \path{coeFn_finsetSum_smul}, \path{shift_shift}, \path{measure_eq_zero_or_one_of_ae_invariant}, \path{exists_ae_eq_const_of_invariant}, \path{measurable_shift}, in \path{B0135/Coinduction/ConvexAverages.lean}, \path{B0135/Coinduction/Invariant.lean}, \path{B0135/Entropy/Measure.lean}
\item[\cref{prop:ergodic-upper}] \path{relMeasureEntropyOn_le_subgroupOf_of_ergodic_of_normal}, \path{relMeasureEntropyOn_le_subgroupOf_of_ergodic}, \path{card_bad_orbits_mul_sq_le}, \path{measurable_cylinderIndicator}, \path{abs_cylinderIndicator_le}, \path{integral_cylinderIndicator}, \path{sum_orbitEquiv}, \path{orbitCurry}, \path{orbitCurry_injective}, \path{nameOn_orbitEquiv}, \path{exists_small_parameter}, \path{abs_average_sub_integral_le}, \path{integral_eq_sum_patterns}, \path{sum_eq_sum_patterns}, \path{extendPattern}, \path{extendPattern_restrictPattern}, \path{apply_extendPattern_restrictPattern}, \path{nameOn_smul}, \path{sum_shift_nameOn}, \path{cylinderIndicator}, \path{cylinderIndicator_apply}, \path{frequencyOn_eq_sum_div}, \path{measure_preimage_restrictPattern}, \path{measurableSet_cylinder}, \path{relMeasureEntropyOn_le_relMeasureEntropyOn}, \path{relMeasureEntropyOn_le_relMeasureEntropyOn_of_add}, \path{logCard_div_eq}, \path{logCard_zero_div}, in \path{P0046/Chains.lean}, \path{B0135/Coinduction/ErgodicUpper.lean}, \path{B0135/Coinduction/Restriction.lean}, \path{B0135/Entropy/HammingBalls.lean}, \path{B0135/Entropy/CylinderFunctions.lean}, \path{B0135/Entropy/Patterns.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Comparison.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{def:kerr}] \path{FinitePartition}, \path{partCode}, \path{partitionHom}, \path{relPartitionEntropy}, \path{partitionEntropy}, in \path{B0135/Statements/Main.lean}
\item[\cref{prop:kerr-bowen}] \path{name_mem_measureMicrostatesOn_half}, \path{exists_partitionHom_close_half}, \path{two_mul_ncard_ne_le}, \path{two_mul_abs_sub_le_sum}, \path{ncard_le_ncard_add_of_subset_union}, \path{relPartitionEntropy_le_relMeasureEntropyOn}, \path{relMeasureEntropyOn_le_relPartitionEntropy}, \path{relPartitionEntropy_eq_relMeasureEntropyOn}, \path{measureMicrostatesOn_subset}, \path{partitionName}, \path{partCode_eq}, \path{measurable_cell}, \path{measurable_partitionName}, \path{partitionName_smul}, \path{measure_partCode_preimage}, \path{measure_cylinder_eq_zero_of_not_mem_range}, \path{isShiftInvariant_map_partitionName}, \path{nonempty_of_isProbabilityMeasure}, \path{map_partitionName_apply}, \path{abs_toReal_sub_le_of_subset_union}, \path{natCast_nonneg_ereal}, \path{logCard_mono}, \path{logCard_div_mono}, \path{ereal_le_of_forall_pos_le_add}, \path{limsup_const_add_le}, \path{abs_frequency_sub_measure_le}, \path{ncard_restrictPattern_mem}, \path{measure_preimage_restrictPattern}, \path{mem_cylinder_iff}, \path{preimage_restrictPattern_eq}, \path{ncard_setOf_eq_card_filter}, \path{measurable_restrictPattern}, \path{exists_small_parameter}, in \path{P0046/Constants.lean}, \path{B0135/PartitionEntropy/PartitionVersusMicrostates.lean}, \path{B0135/PartitionEntropy/Names.lean}, \path{B0135/PartitionEntropy/Refinement.lean}, \path{B0135/Entropy/Basic.lean}, \path{B0135/Entropy/Patterns.lean}, \path{B0135/Entropy/CylinderFunctions.lean}, \path{B0135/Entropy/HammingBalls.lean}
\item[\cref{def:coinduced-space}] \path{CoinducedSpace}, \path{two}, \path{following}, \path{instances}, \path{MulAction}, \path{MeasurableSpace}, \path{coinducedSpaceMeasure}, in \path{B0135/Statements/Main.lean}
\item[\cref{lem:coinduced-space}] \path{coinducedSpace_smul_apply}, \path{cosetOffset_out}, \path{coinducedSpace_apply_eq_smul}, \path{coinducedSpaceMk}, \path{measurable_coinducedSpace_apply}, \path{coinducedSpaceEquiv}, \path{coinducedSpaceMeasure_eq_map}, \path{isProbabilityMeasure_coinducedSpaceMeasure}, \path{measurable_coinducedSpace_smul}, \path{FinitePartition.join}, \path{liftPartition}, \path{partitionName_liftPartition}, \path{map_partitionName_liftPartition}, \path{coinducedSpaceMeasure_map_smul}, \path{coe_cosetOffset}, \path{mk_mul_of_mem}, \path{cosetOffset_mul}, \path{measurable_coinducedShiftMap}, \path{measurable_cell}, \path{measurable_partitionName}, in \path{B0135/PartitionEntropy/CoinducedSpace.lean}, \path{B0135/Coinduction/Topological.lean}, \path{B0135/Coinduction/MeasureUpper.lean}, \path{B0135/PartitionEntropy/Names.lean}
\item[\cref{lem:coding}] \path{relMeasureEntropyOn_le_add_of_coding}, \path{relMeasureEntropyOn_le_add_of_blockCode}, in \path{B0135/PartitionEntropy/Refinement.lean}
\item[\cref{prop:kerr-le}] \path{partitionEntropy_coinducedSpaceMeasure_le}, \path{relMeasureEntropyOn_map_liftPartition}, \path{exists_coinducedSpaceCode_approx}, \path{measurable_decide_mem}, \path{coinducedSpaceCode}, \path{measurable_coinducedSpaceCode}, \path{coinducedSpaceCylinders}, \path{univ_mem_coinducedSpaceCylinders}, \path{isSetRing_coinducedSpaceCylinders}, \path{generateFrom_coinducedSpaceCylinders}, \path{codePartition}, \path{partCode_liftPartition_eq}, \path{relMeasureEntropyOn_le_add_of_coding}, \path{mem_measureMicrostatesOn_comp}, \path{map_partitionName_apply}, \path{ereal_coe_add_iInf}, \path{relMeasureEntropyOn_add_eq_iInf}, \path{measurable_partitionName}, \path{isShiftInvariant_map_partitionName}, \path{nonempty_of_isProbabilityMeasure}, \path{natCast_nonneg_ereal}, \path{logCard_mono}, \path{logCard_div_mono}, \path{ereal_le_of_forall_pos_le_add}, \path{limsup_const_add_le}, \path{abs_frequency_sub_measure_le}, \path{exists_small_parameter}, in \path{B0135/PartitionEntropy/CoinducedEquality.lean}, \path{B0135/PartitionEntropy/Generation.lean}, \path{B0135/PartitionEntropy/Refinement.lean}, \path{B0135/PartitionEntropy/Names.lean}, \path{B0135/Entropy/Basic.lean}, \path{B0135/Entropy/Patterns.lean}, \path{B0135/Entropy/HammingBalls.lean}
\item[\cref{prop:kerr-ge}] \path{partitionEntropy_le_coinducedSpaceMeasure}, \path{relMeasureEntropyOn_map_liftPartition}, \path{exists_coinducedSpaceCode_approx}, \path{coinducedSpaceCode}, \path{codePartition}, \path{partCode_liftPartition_eq}, \path{relMeasureEntropyOn_le_add_of_blockCode}, \path{map_partitionName_apply}, \path{abs_toReal_sub_le_of_subset_union}, \path{ereal_coe_add_iInf}, \path{relMeasureEntropyOn_add_eq_iInf}, \path{ereal_le_of_forall_pos_le_add}, \path{limsup_const_add_le}, \path{abs_frequency_sub_measure_le}, \path{exists_small_parameter}, in \path{B0135/PartitionEntropy/CoinducedEquality.lean}, \path{B0135/PartitionEntropy/Generation.lean}, \path{B0135/PartitionEntropy/Refinement.lean}, \path{B0135/Entropy/Basic.lean}, \path{B0135/Entropy/Patterns.lean}, \path{B0135/Entropy/HammingBalls.lean}
\item[\cref{cor:kerr-restricted}] \path{cor_kerr_le_of_measurableSpace}, \path{cor_kerr_ergodic_of_measurableSpace}, \path{partitionEntropy_subgroupOf_le}, \path{IsActionErgodic}, \path{isShiftErgodic_map_partitionName}, \path{partitionEntropy_le_subgroupOf_of_ergodic}, \path{cor_one_copy}, \path{isShiftErgodic_map_partitionName_of_ergodicSMul}, \path{partitionEntropy_quotient_le_restricted}, \path{partitionEntropy_restricted_le_quotient}, \path{partitionEntropy_coinducedSpaceMeasure_le}, \path{partitionEntropy_le_coinducedSpaceMeasure}, \path{relPartitionEntropy_eq_relMeasureEntropyOn}, \path{partitionName}, \path{measurable_partitionName}, \path{partitionName_smul}, \path{isShiftInvariant_map_partitionName}, \path{nonempty_of_isProbabilityMeasure}, \path{relMeasureEntropyOn_subgroupOf_le}, \path{relMeasureEntropyOn_le_subgroupOf_of_ergodic}, in \path{P0046/Corollaries.lean}, \path{P0046/Kerr.lean}, \path{P0046Expansion/Witnesses.lean}, \path{B0135/PartitionEntropy/CoinducedEquality.lean}, \path{B0135/PartitionEntropy/PartitionVersusMicrostates.lean}, \path{B0135/PartitionEntropy/Names.lean}, \path{B0135/Coinduction/MeasureProduct.lean}, \path{B0135/Coinduction/ErgodicUpper.lean}
\item[\cref{lem:repair}] \path{exists_value_near}, \path{exists_equivariant_near}, \path{ncard_symmDiff_inv_smul}, \path{ncard_fiber_sum}, \path{ncard_ne_comp_smul}, \path{orbitPoint}, \path{orbitPoint_bijective}, \path{ncard_setOf_prod}, in \path{B0195/Equivariance.lean}, \path{B0135/Coinduction/Orbits.lean}
\item[\cref{lem:lifted-test}] \path{measure_coinduced_eq_smul_eq}, \path{sum_mul_perm_le}, \path{sum_mul_perm_eq}, \path{measure_coinduced_eq_smul_eq_of_invariant}, \path{measure_coinduced_eq_smul_le}, \path{measure_coinduced_forall_eq}, \path{partitionEntropy_coinduced_eq_bot}, \path{fiberPartition}, \path{coinducedSpaceMeasure_apply}, \path{sum_sq_lt_one_of_not_dirac}, \path{map_fiber_restrict_apply}, \path{ncard_pattern_le_half}, \path{liftPartition}, \path{map_partitionName_liftPartition}, \path{cosetOffset_out}, \path{relPartitionEntropy_eq_relMeasureEntropyOn}, \path{mem_measureMicrostatesOn_comp}, \path{logCard_zero_div}, in \path{P0046Expansion/Constants.lean}, \path{B0195/Obstruction/Events.lean}, \path{B0195/Obstruction/Main.lean}, \path{B0195/Obstruction/Microstates.lean}, \path{P0046Expansion/Tolerance.lean}, \path{B0135/PartitionEntropy/CoinducedSpace.lean}, \path{B0135/PartitionEntropy/PartitionVersusMicrostates.lean}, \path{B0135/PartitionEntropy/Refinement.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{lem:level}] \path{eventually_lt_card_quotient}, \path{exists_le_of_closed_finiteIndex}, \path{coinduced_eq_bot_of_quotient}, \path{eventually_le_card_quotient}, \path{injOn_eventually}, \path{exists_eq_of_antitone_index_le}, \path{quotient_smul_eq_self}, \path{exists_finite_witness}, \path{exists_witness_index}, \path{cor_eventual_quotient_witnesses}, \path{smul_eq_self_iff_mem}, in \path{B0195/Obstruction/Main.lean}, \path{B0195/Bernoulli/Entropy.lean}, \path{B0195/Restricted/Upper.lean}, \path{B0195/Obstruction/FiniteIndex.lean}, \path{B0195/Criterion/FiniteWitness.lean}, \path{B0195/Criterion/Witnesses.lean}, \path{P0046Expansion/Witnesses.lean}, \path{B0135/Coinduction/Orbits.lean}
\item[\cref{prop:finite-actions}] \path{exactName}, \path{exactName_orbitPoint}, \path{exactName_smul}, \path{ncard_exactName_mem}, \path{measure_singleton_eq_of_transitive}, \path{partitionHom_nonempty}, \path{partitionEntropy_nonneg_of_transitive}, \path{uniformOn_map_bijective}, \path{uniformOn_singleton_univ}, \path{finite_action_entropy_le_zero}, \path{partitionEntropy_finite_action}, \path{ergodicSMul_uniformOn_of_transitive}, \path{exists_translate_cover}, \path{ncard_ne_net_le}, \path{relMeasureEntropyOn_point_le_zero}, \path{partitionEntropy_finite_le_zero}, \path{ncard_setOf_prod}, \path{exists_small_parameter}, in \path{B0195/Restricted/Lower.lean}, \path{B0195/Criterion/FiniteWitness.lean}, \path{B0195/Examples/Congruence.lean}, \path{B0195/Restricted/Upper.lean}, \path{B0135/Coinduction/Orbits.lean}, \path{B0135/Entropy/HammingBalls.lean}
\item[\cref{prop:criterion-forward}] \path{preservesAllActions_of_condition}, \path{partitionEntropy_top_coinduced}, \path{partitionEntropy_coinducedSpaceMeasure_le}, \path{partitionEntropy_le_coinducedSpaceMeasure}, \path{cor_criterion_forward}, \path{coinducedSpaceMk}, in \path{B0195/Criterion/Main.lean}, \path{B0195/Criterion/TopSubgroup.lean}, \path{B0135/PartitionEntropy/CoinducedEquality.lean}, \path{P0046Expansion/Theorems.lean}, \path{B0135/PartitionEntropy/CoinducedSpace.lean}
\item[\cref{lem:generator}] \path{codeCylinders}, \path{isSetRing_codeCylinders}, \path{exists_partCode_approx}, \path{partitionEntropy_eq_of_generator}, \path{relMeasureEntropyOn_le_add_of_coding}, \path{relMeasureEntropyOn_le_add_of_blockCode}, \path{exists_small_parameter}, in \path{B0195/Entropy/Generator.lean}, \path{B0135/PartitionEntropy/Refinement.lean}, \path{B0135/Entropy/HammingBalls.lean}
\item[\cref{lem:product-action}] \path{measurable_bernoulliProduct_smul}, \path{bernoulliProductMeasure_map_smul}, \path{isEssentiallyFree_bernoulliProduct}, \path{infinitePi_eq_zero_or_one}, \path{ergodicSMul_bernoulliProduct}, \path{BernoulliProduct}, \path{bernoulliProductMeasure}, in \path{B0195/Bernoulli/Basic.lean}, \path{B0195/Bernoulli/Ergodic.lean}, \path{B0195/Statements/Main.lean}
\item[\cref{prop:product-entropy}] \path{frequencyOn_exactName_sub}, \path{pow_le_two_mul_ncard_microstates}, \path{le_relMeasureEntropyOn_bernoulliPartition}, \path{partitionEntropy_bernoulliProduct}, \path{bernoulliPartition}, \path{firstPartition}, \path{generateFrom_codeCylinders_bernoulliPartition}, \path{map_partitionName_firstPartition}, \path{relMeasureEntropyOn_bernoulliPartition_le}, \path{sum_sq_sum_sub_le}, \path{card_large_deviation_le}, \path{sum_sq_sum_sub_le_var}, \path{card_large_deviation_le_var}, \path{sum_card_filter_fst}, \path{card_bad_le_var}, \path{pow_le_two_mul_ncard_microstates_var}, in \path{B0195/Bernoulli/Lower.lean}, \path{B0195/Bernoulli/Entropy.lean}, \path{B0195/Bernoulli/Upper.lean}, \path{B0195/Bernoulli/SecondMoment.lean}, \path{P0046Expansion/Variance.lean}
\item[\cref{cor:test-families}] \path{cor_test_families}, \path{PreservesStandardBorel}, \path{PreservesFiniteTransitive}, \path{PreservesQuotients}, \path{PreservesFreeErgodic}, \path{quotient_failure}, \path{test_standardBorel}, \path{test_finiteTransitive}, \path{test_quotients}, \path{test_freeErgodic}, \path{preservesAllActions_of_condition}, \path{exists_finite_witness}, \path{R0532}, in \path{P0046Expansion/Witnesses.lean}, \path{B0195/Criterion/Main.lean}, \path{B0195/Criterion/FiniteWitness.lean}, \path{B0195/Verify.lean}
\item[\cref{cor:one-copy}] \path{cor_witnesses_one_copy}, \path{thm_witnesses}, \path{uniformOn_map_bijective}, \path{ergodicSMul_uniformOn_of_transitive}, \path{measurable_bernoulliProduct_smul}, \path{bernoulliProductMeasure_map_smul}, in \path{P0046Expansion/Witnesses.lean}, \path{P0046Expansion/Theorems.lean}, \path{B0195/Criterion/FiniteWitness.lean}, \path{B0195/Examples/Congruence.lean}, \path{B0195/Bernoulli/Basic.lean}
\item[\cref{cor:symbolic-witness}] \path{cor_symbolic_witness}, \path{exists_symbolic_level}, \path{cor_symbolic_criterion}, \path{isShiftErgodic_map_partitionName_of_ergodicSMul}, \path{relMeasureEntropyOn_coinducedShiftMeasure_le}, \path{relMeasureEntropyOn_le_coinducedShiftMeasure}, \path{partitionEntropy_eq_of_generator}, \path{partitionEntropy_finite_action}, \path{ergodicSMul_uniformOn_of_transitive}, \path{microstates_empty_of_not_closed}, \path{microstates_empty_of_finiteIndex}, \path{fiberPartition}, \path{isShiftInvariant_map_partitionName}, \path{map_partitionName_liftPartition}, \path{relMeasureEntropyOn_eq}, \path{logCard_zero_div}, in \path{P0046Expansion/Symbolic.lean}, \path{P0046Expansion/Witnesses.lean}, \path{B0135/Coinduction/MeasureUpper.lean}, \path{B0135/Coinduction/MeasureLower.lean}, \path{B0195/Entropy/Generator.lean}, \path{B0195/Criterion/FiniteWitness.lean}, \path{B0195/Examples/Congruence.lean}, \path{B0195/Obstruction/ClosureFails.lean}, \path{B0195/Obstruction/FiniteIndex.lean}, \path{B0195/Obstruction/Events.lean}, \path{B0135/PartitionEntropy/Names.lean}, \path{B0135/PartitionEntropy/CoinducedSpace.lean}, \path{B0135/Entropy/Measure.lean}, \path{B0135/Entropy/Basic.lean}
\item[\cref{lem:kazhdan-transfer}] \path{permutationRepresentation}, \path{sumZeroRepresentation}, \path{sumZeroRepresentation_noInvariant}, \path{kazhdan_expansion}, \path{transferElement}, \path{transferElement_mem}, \path{rangePreimage}, \path{map_rangePreimage}, \path{transferSet}, \path{transfer_expansion}, \path{kazhdan_uniform_expansion}, \path{kazhdan_expansion_single}, \path{transfer_expansion_single}, \path{kazhdan_uniform_expansion_sq}, \path{IsKazhdanPair}, in \path{B0195/Kazhdan/Representation.lean}, \path{B0195/Kazhdan/Transfer.lean}, \path{B0195/Kazhdan/Main.lean}, \path{P0046Expansion/Constants.lean}, \path{GroupApproximation/Kazhdan/Kazhdan.lean}
\item[\cref{prop:integral-group}] \path{elementarySubgroup}, \path{exists_column_reduction}, \path{elementarySubgroup_int_eq_top}, \path{elementaryToSpecialLinear_surjective}, \path{specialLinear_hasKazhdanPropertyT}, \path{elementarySL}, \path{isElementaryProduct_ten}, \path{IntegralColumnPlaneClosure.finitelyGeneratedRingGeneralRankElementaryPropertyT}, \path{HasKazhdanPropertyT.of_surjective}, in \path{B0195/Linear/IntegerGeneration.lean}, \path{B0195/Examples/CongruenceBasic.lean}, \path{B0174/Gap/Generation.lean}, \path{GroupApproximation/PropertyT/IntegralColumnPlaneClosure.lean}, \path{GroupApproximation/Kazhdan/Kazhdan.lean}
\item[\cref{thm:congruence}] \path{CongruenceChainCounterexample}, \path{principalCongruenceSubgroup}, \path{congruenceLevelTwo}, \path{congruenceChain}, \path{SpecialLinearModular}, \path{R0534}, \path{congruence_chain_counterexample}, \path{congruence_trivial_action}, \path{infinite_congruenceLevelTwo}, \path{thm_congruence}, \path{cor_congruence_products}, \path{product_witness}, \path{nontrivial_specialLinearModular}, \path{isEssentiallyFree_bernoulliProduct}, \path{ergodicSMul_bernoulliProduct}, \path{partitionEntropy_bernoulliProduct}, \path{infinite_subgroupOf}, in \path{B0195/Statements/Main.lean}, \path{B0195/Verify.lean}, \path{B0195/Examples/Congruence.lean}, \path{P0046Expansion/Theorems.lean}, \path{P0046Expansion/Witnesses.lean}, \path{B0195/Bernoulli/Basic.lean}, \path{B0195/Bernoulli/Ergodic.lean}, \path{B0195/Bernoulli/Entropy.lean}, \path{B0195/Criterion/Witnesses.lean}
\item[\cref{thm:away}] \path{AwayThreeCounterexample}, \path{awayThreeReduction}, \path{awayThreeTransvection}, \path{awayThreeGroup}, \path{awayThreeSubgroup}, \path{awayThreeGroupReduction}, \path{awayThreeChain}, \path{SpecialLinearModular}, \path{R0535}, \path{away_three_counterexample}, \path{eq_zero_of_forall_reduction}, \path{awayThreeChain_residual}, \path{awayThreeSubgroup_index}, \path{sup_awayThreeChain}, \path{awayThree_top_prod_bot_ne}, \path{awayThree_trivial_action}, \path{integerElement}, \path{awayThreeEmbedding_integerElement}, \path{thm_away}, \path{cor_away_products}, \path{product_witness}, \path{nontrivial_specialLinearModular}, \path{isEssentiallyFree_bernoulliProduct}, \path{ergodicSMul_bernoulliProduct}, \path{partitionEntropy_bernoulliProduct}, \path{infinite_subgroupOf}, \path{cor_away_orbits}, \path{card_orbits_eq_index}, \path{card_quotient_eq_mul}, in \path{B0195/Statements/Main.lean}, \path{B0195/Verify.lean}, \path{B0195/Examples/AwayThree.lean}, \path{P0046Expansion/Theorems.lean}, \path{P0046Expansion/Witnesses.lean}, \path{B0195/Bernoulli/Basic.lean}, \path{B0195/Bernoulli/Ergodic.lean}, \path{B0195/Bernoulli/Entropy.lean}, \path{B0195/Criterion/Witnesses.lean}, \path{P0046Expansion/Away.lean}, \path{B0135/Coinduction/Orbits.lean}
\item[\cref{cor:away-ambient}] \path{cor_away_ambient_not_expanding}, \path{half_interval_bound}, \path{fiber_ncard}, \path{preimage_ncard}, \path{ncard_interval_defect}, \path{ncard_interval_defect_nat}, \path{zmod_step}, \path{mem_zpowers_ofAdd_iff}, \path{UniformExpansion}, in \path{P0046Expansion/Away.lean}, \path{B0195/Examples/AwayThree.lean}, \path{B0195/Statements/Main.lean}
\end{itemize}
\end{small}